\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\setlist{leftmargin=*,itemsep=2pt}

\title{\bfseries Fr\"oberg's Conjecture in Large Degree\\[4pt]
\large Beyond the First Koszul Relations and\\
Orthogonal Identifiability of Sums of Squares}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdftitle={Fröberg's Conjecture in Large Degree: Beyond the First Koszul Relations and Orthogonal Identifiability of Sums of Squares},pdfauthor={David Ganz},pdfsubject={Generic ideals and secant varieties of squares}}
\begin{document}
\maketitle
\begin{abstract}
Fix $n\ge5$ variables. For general forms of common degree $d$
sufficiently large, we prove Fr\"oberg's Hilbert series prediction
through degree $\lfloor(2+\delta_n)d\rfloor$ for some $\delta_n>0$,
uniformly in the number $r$ of forms, in characteristic zero or
greater than $2d$. We obtain the entire series for $r\ge2^{n-1}$.
At equality the first zero occurs in degree $2d-\lceil n/2\rceil+1$.
We prove the two adjacent rank statements by deforming powers
indexed by signs. The difficult direction uses an incidence estimate
for a matrix of differential operators at every projective direction.

For $1\le r<2^{n-1}$ the interval theorem holds in every characteristic
and for unequal degrees with minimum $d$. Additive growth of marked
sets of exponents gives a starting degree, and power substitution
extends it to an interval. A three-element Koszul argument then
recovers the generating space from its multiples using a bounded
number of monomials. In characteristic different from two, a general
sum of $r$ squares in this range has a unique Gram matrix of rank at
most $r$, and its scheme of ordered presentations is an orthogonal
group after choosing one presentation over the algebraic closure.
\end{abstract}
\clearpage\tableofcontents
\section{The transition at twice the generating degree}
\label{intro}
Let $R=k[x_1,\ldots,x_n]$, graded by total degree. Given $r$ general
forms of degree $d$, how many independent conditions do their
multiples impose in degree $t$? The first difficulty occurs even
when there is no relation forced by commutativity. The rectangular
matrix whose columns are the multiples has many repeated entries.
Near a square matrix, even a small loss in a rank estimate can
change the answer.

Write $N_j=\dim R_j$, with $N_j=0$ for $j<0$. Up to degree $2d-1$
the expected answer for the quotient is $\max(0,N_t-rN_{t-d})$.
At degree $2d$ the expected dimension, if the series has survived
that far, involves a third term before truncation:
\[
                    N_{2d}-rN_d+\binom r2 .
\]
The correction counts the pairwise relations $f_i f_j-f_j f_i=0$.
These relations have multiples of their own. Predicting the answer
a positive fraction of $d$ degrees later requires controlling whole
spaces of relations of growing dimension.

\begin{mainthm}[Uniform interval and complete series]\label{main:uniform}
For every $n\ge5$ there exist $\delta_n>0$ and an integer $d_n$
with the following property. Take $d\ge d_n$, any $r\ge1$ and an
infinite field of characteristic zero or prime characteristic $p>2d$.
If $I$ is generated by $r$ general degree-$d$ forms in $R$, then
\[
 \sum_{t\ge0}\dim(R/I)_t\,z^t
       \equiv\left[\frac{(1-z^d)^r}{(1-z)^n}\right]_+
                 \pmod{z^{\lfloor(2+\delta_n)d\rfloor+1}}.
\]
The brackets discard the first nonpositive coefficient and all
subsequent coefficients. For $r\ge2^{n-1}$ there is equality of
series. For $r=2^{n-1}$ the first zero is at $2d-\lceil n/2\rceil+1$.
\end{mainthm}

Neither constant depends on $r$, so $r$ can vary with $d$ without
any growth restriction. Also the constants work over all the
indicated fields. The tuples themselves are chosen in a nonempty
open set for each list of degrees.

\subsection{Three cases and three mechanisms}
Put $m=n-1$. The number $2^m$ comes from comparing two simplices:
\[
             \frac{N_{2d}}{N_d}=\prod_{i=1}^{m}
                              \frac{2d+i}{d+i}\longrightarrow 2^m .
\]
This leading comparison gives the right partition of the proof,
but the statements in the three parts have different strengths.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lXX@{}}
\toprule
Count & What must be proved & Main ingredient\\
\midrule
$r>2^m$ & The multiples span before the first pair relation. &
Parity classes of exponents and dimensions of rank strata.\\[3pt]
$r=2^m$ & Injection and surjection in two consecutive degrees. &
Taylor expansion on a sign configuration and a uniform symbol estimate.\\[3pt]
$r<2^m$ & All relations are generated freely by the pairs in an interval. &
Growth of products, differentiation in coefficients and power substitution.\\
\bottomrule
\end{tabularx}
\end{center}

Above the critical count we can work in every characteristic and
the proof allows additional generators of higher degrees.
Theorem~\ref{par:main} treats all lists of degrees of minimum $d$
through $2d-n+1$. Its conclusion for a list stops being useful
only if the quotient survives this initial interval. For example,
when there are already $2^m+1$ forms of least degree it cannot
survive for large $d$. The hyperplane version of the argument gives
a corresponding result for multiplication by a linear form.

At equality, the expected quotient in degree $2d-\lceil n/2\rceil$
has positive dimension. In the next degree the predicted quotient
is zero. Even the assertion about positivity can require looking
past the first two terms in an asymptotic expansion. We prove the
following effective version separately from the asymptotic theorem.

\begin{mainthm}[The critical count]\label{main:critical}
For $m=n-1\ge4$, $r=2^m$, and $d$ at least the bound in
\eqref{grid:threshold}, the map
\[
                R_{T-d}^{\,r}\longrightarrow R_T,\qquad
                    (a_i)\longmapsto\sum_i a_i f_i
\]
for general forms of common degree $d$ is injective up to
$T=2d-\lceil n/2\rceil$ and surjective from the next degree on.
The field may be any infinite field of characteristic zero or
$p>2d-\lfloor m/2\rfloor$. In five and six variables the theorem
holds for every $d\ge3$.
\end{mainthm}

The proof starts with powers of linear forms indexed by the vertices
of a cube. They are useful precisely because the defects of both
maps at this special point are accessible. We must still remove the
defects. The first variation induces a map between two spaces of
jets. Keeping suitable orders in an auxiliary parameter produces a
matrix of constant coefficient operators. One direction reduces to
separate chains of homogeneous polynomials. In the other direction
we must show that the matrix of symbols has full column rank
\emph{simultaneously} at all nonzero directions. A bound at a
general direction would leave room for a nonzero cokernel in
arbitrarily high degrees. Sections~\ref{grid:start}--\ref{grid:bound}
give the deformation, the simultaneous estimate, and the degree
bound that makes it usable.

Below the critical count the quotient has room left at degree
$2d$. To see the difficulty, try to find $r$ monomials of degree
$d$ without any relations below degree $2d$. Any two must be
relatively prime, so this method stops at $n$. We will instead use
monomials to control products of \emph{subspaces} measuring a
possible defect for a general tuple.

\begin{mainthm}[Relations and recovery]\label{main:rec}
Fix $n\ge3$. There exist $\eta>0$, $C$ and $d_0$, depending only
on $n$, with the following properties. Let $1\le r<2^{n-1}$ and let
$f_i$ be general forms over an infinite field of any characteristic,
of prescribed degrees $d_i$ with $d=\min d_i\ge d_0$. Write $I=(f_i)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every homogeneous relation in total degree $t\le(2+\eta)d$
is uniquely a sum of polynomial multiples of the elementary skew
relations indexed by pairs $i<j$.
\item For each $0\le t<2d$ one can choose at most $C$ monomials
of degree $2d-t$ in three variables, independently of the coefficients
of the forms, such that $a\in R_t$ lies in $I_t$ if and only if all
its products with the selected monomials lie in $I_{2d}$.
\end{enumerate}
\end{mainthm}

The first assertion uses one fixed auxiliary degree $D$ for each
$n$. We establish the desired independence at $2D$ by finding
$2^{n-1}-1$ marked exponents with suitable additive expansion.
Then we replace variables by high powers and split relations by
their residues. The separation between $2D$ and $2D+1$ becomes
an interval of length proportional to the new degree. For the
second assertion we compare the two Koszul complexes on the forms
and on three powers of independent variables. The extra length
in the first assertion gives a bound on the number of tests in the
second one. A test consists of one product and membership in a
vector space. Its cost in scalar operations need not be bounded.

\subsection{A geometric consequence}
Work over an algebraically closed field of characteristic different
from two. Put $U=R_d$. The map $\mu:\operatorname{Sym}^2 U\to R_{2d}$
is multiplication. A Gram tensor of $F$ is a symmetric tensor mapping
to $F$. Its rank is the rank of the associated linear map
$U^*\to U$. Although $F=\sum_{i=1}^r f_i^2$ suggests the Gram tensor
$\sum_i f_i\otimes f_i$, the kernel of $\mu$ is usually large.
It is therefore significant that this tensor can be recovered.

\begin{mainthm}[General sums of squares]\label{main:sq}
Fix $n\ge3$ and let $d$ be sufficiently large depending only on $n$.
For $1\le r<2^{n-1}$ the closure $X_r\subset R_{2d}$ of the sums of
$r$ squares has dimension $rN_d-\binom r2$. For a general $F\in X_r$
the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is exactly one Gram tensor of rank at most $r$ over $F$.
It has rank $r$ and is a reduced point of the fiber on that rank locus.
\item The scheme of ordered presentations of $F$ as a sum of $r$
squares is isomorphic to the orthogonal group $\mathrm O_r$ after
a presentation is chosen.
\item The tangent space to $X_r$ recovers the span $W$ of the
summands by the tests of Theorem~\ref{main:rec}. The fiber of the
affine tangent-space map on the smooth locus through $F$ is the
smooth-locus part of $\mu(\operatorname{Sym}^2 W)$.
\end{enumerate}
\end{mainthm}

Here and below the span of the summands means the span of the
forms being squared. In the setting of Theorem~\ref{main:uniform}
the critical count already fills $R_{2d}$ over the algebraic
closure. Thus every count below the generic length is covered by
the uniqueness result there. No uniqueness is asserted at the
filling count.

The proofs of Theorems~\ref{main:uniform} and \ref{main:critical}
are assembled in Section~\ref{assemble}. Theorem~\ref{main:rec}
combines Theorems~\ref{grow:margin} and \ref{rec:bounded}.
Sections~\ref{sq:sec} and \ref{sq:gauss} prove
Theorem~\ref{main:sq} and describe the inverse construction.

\section{Comparison with earlier results}\label{literature}

\subsection{The range of the Hilbert series}
Fr\"oberg's inequality and prediction \cite{Fro} give a single
expression for all the degrees of a generic ideal. In comparing
results one must keep track of which of the number of variables,
the number of forms and the degrees is allowed to increase. For
example, increasing the number of forms can make the full prediction
easier by bringing the first zero closer to the first nontrivial
degree. Increasing $d$ with the other parameters fixed can have
the opposite effect. The surveys and discussions in
\cite{FH,FL,One} give background on this problem and the meaning
of generic coefficients. Approaches using initial ideals include
\cite{Trung}. We use leading terms of several auxiliary spaces
without prescribing the generic initial ideal of the quotient.

For $r\le n$ one uses a regular sequence. In characteristic zero the
strong Lefschetz theorem for monomial complete intersections gives
the case $r=n+1$ by specialization
\cite{Stan,GWStanley,Wat}. Anick \cite{Anick} treats three
variables. Vojdanovski \cite[Theorem~1.1]{Voj} reports the entire
conjecture in four variables in characteristic zero for arbitrary
degrees. The main interval theorem here is stated starting at five
variables. It does not require the four-variable theorem. The
relations and recovery results also apply in smaller dimension,
in particular in positive characteristic where a specialization
involving large powers of one linear form may lose rank.

The classical independence result of Hochster and Laksov \cite{HL}
concerns multiples by linear forms. For the subsequent degrees
see Aubry \cite{Aubry} and the work of Boij, Dannetun and Lundqvist
\cite{BDL}. In the latter, Theorem~1.1 gives the prediction through
$d+2$ for $d>2$ in characteristic zero. A useful comparison for
equal degrees is Nenashev's Theorem~1 \cite{Nen}. In degree $d+j$,
the independence and spanning ranges there are separated by a
window around $N_{d+j}/N_j$ of half-width $N_j$. When $j$ is fixed
these estimates are strong. When $j=d-O(1)$ the center stays
bounded while the width grows. At such a degree the count $2^{n-1}$
calls for a different estimate. Nicklasson \cite{Nick} gives results
when the number of generators is large enough to force very early
vanishing. For instance the spanning threshold in degree $d+1$
is of size $N_{d+1}/n$. Our threshold for the full series stays
bounded as $d$ grows, with a correspondingly later first zero.

Another direction fixes $d$ and increases $n$. Boij, Dannetun and
Lundqvist \cite[Theorem~1.2]{BDL} reach $2d-1$ for sufficiently many
variables. Vojdanovski \cite[Theorem~1.1]{VV} reaches $2d$ in
that regime over any infinite field. The order of quantifiers is
important. A bound $n\ge n_0(d)$ by itself gives no interval of
degrees $d\ge d_0(n)$ in a given ring. In our growing-degree problem
the first Koszul correction must be handled even with $n$ fixed.
The result for fewer than $2^{n-1}$ forms is also a statement of
bounded exactness in the spirit of Diem \cite{Diem}. Its application
to recovering generators uses the exactness itself.

\subsection{Which parts of the method are inherited?}
The use of an incidence of linear functionals with forms is classical
\cite{HL,Aubry,BDL}. In particular the parity argument of
Vojdanovski \cite[Appendix~A, Proposition~A.1]{Voj} already proves
the four-variable case through $2d-3$. The division of a monomial
exponent into twice an exponent and a binary vector, the leading
term of a square in a product of kernels, and the simultaneous
use of complementary ranks for several degrees occur there. We
extend that argument to $n$ variables and include the counting
proof of the normalized Hilbert function inequality used in this
setting, cf.\ Boij and Smith \cite[Theorem~2.1]{BS}. The new
boundary for this argument follows from the maximum possible
weight of a parity vector of the required parity. We use it also
for flags and for the case of more than $2^{n-1}$ forms.

Vojdanovski's four-variable proof also highlights the utility of
deforming systems with known relations. Our critical system has a
different source. Fr\"oberg, Ottaviani and Shapiro \cite{FOS} use
powers of linear forms at roots of unity in the power-sum problem.
For squares the grid is a sign configuration. The degree required
for the Hilbert series here is \emph{lower} than the degree needed
to span the tangent space to the space of sums of squares. The
same powers need not give the required ranks in the lower degrees.
For another illustration of the distinction between powers and
general forms, Wang \cite{Wang} studies split products, including
the failure of six pure powers in four variables for $d\ge4$. We
deform the sign configuration in the full space of degree-$d$ forms.
Our first variation can leave the locus of powers.

The passage from products of polynomials to sumsets in
Section~\ref{grow:chapter} uses the dimension threshold in the
Freiman--Bilu theory \cite{GWBilu,GWGT,GWvH}. We give the reduction
to the stated additive result because merely knowing that a set
spans the exponent lattice does not imply doubling by the volume
factor of that lattice. An arbitrarily long progression with a few
points off its line illustrates the issue. We need marks that
force an inequality for every larger set, including sets with no
density assumption. We also separate the existence of a starting
degree, which uses additive structure, from the enlargement of the
degree, which is elementary once a witness is available.

\subsection{Sums of powers and sums of squares}

If $k=\mathbb C$, the generic upper bound $2^{n-1}$ on length for
squares is already part of the general result of Fr\"oberg, Ottaviani
and Shapiro \cite{FOS}. More recently Brosch and Shapiro
\cite[Theorem~1]{Brosch} give the bound $a^{n-1}$ for
\emph{every} complex form of degree $ad$ written as a sum of
$a$th powers of degree-$d$ forms. They deduce equality of the
generic and maximal lengths in a range including all sufficiently
large $d$ for fixed $n,a$. These are upper bounds on the number of
terms. The question for a form general among sums of a specified
\emph{smaller} number of squares is how many different minimal
presentations it admits after orthogonal changes.

For the geometric context see Terracini \cite{Ter}, Landsberg
\cite{Lands} and Oneto \cite{One}. The orthogonal group already
accounts for a positive-dimensional family in the fibers of the
sum-of-squares map. Ferguson, Ottaviani, Safey El Din and Teixeira
Turatti \cite[Theorems~1.4 and 1.5]{FOST} study these fibers and
their degrees. Ottaviani and Teixeira Turatti \cite{OTT} study
uniqueness modulo this group. In their notation the projective
dimension of the underlying variable space is our $n-1$ and the
degree of the sum is our $2d$. Their Proposition~3.10 gives
identifiability for $r\le n$ under its degree hypothesis. Their
Theorem~3.8 uses a stacked Hessian test. In the present notation,
if $\lambda$ runs through a basis of $(W R_d)^\perp$, the bilinear
forms in this test, up to scalar, are
\[
                           (a,b)\longmapsto\lambda(ab).
\]
Their common radical is $(W R_d:R_d)_d$. The idea of recovering
the forms by a contact condition is thus already available. Our
contribution here is a sufficient syzygy condition for equality
of this radical with $W$, its verification throughout the indicated
large-degree range, and a bounded selection of tests. We keep track
of scheme structure and of the whole fiber of the tangent-space
map. For real Gram matrices and the distinction between symmetric
and positive semidefinite lifts see Chua, Plaumann, Sinn and Vinzant
\cite{CPSV}.

There is a separate reason to specify the geometric argument. A
linear projection of a Veronese variety may change the dimensions
of tangent spans. Casarotti and Postinghel \cite{CP} study higher
powers using degenerations. Le \cite{Le} gives a counterexample to
the transfer statements in Propositions~2.15 and 2.16 of that
work. We need neither statement. All the tangent dimensions in
our argument are computed after multiplication in $R$. In
particular, when we prove that a rank locus of symmetric matrices
maps with injective differential at a general point, the input is
an explicit assertion about the kernel of multiplication. We do
not infer it from the dimension of the center of projection.

\section{Conventions and rank criteria}\label{basic}

\subsection{The parameter space}

For a fixed finite list $\mathbf d=(d_1,\dots,d_r)$ of positive
integers put
\[
       \mathcal P_{\mathbf d}=\prod_{i=1}^r R_{d_i},\qquad
       H_{R/I}(z)=\sum_{t\ge0}\dim_k(R/I)_t\,z^t .
\]
The generality assertion for a list means an assertion on a
nonempty Zariski open subset of this affine space. When a separate
choice of linear form or subspace is made, generality can be
imposed jointly. Over an infinite field the rational points of
affine space meet every open defined by a finite set of nonvanishing
conditions on nonzero polynomials over that field. Indeed a
nonzero polynomial in one variable has only finitely many roots,
and successive specialization proves the assertion in higher
dimension. Conditions on projective space or a Grassmannian can
be treated on an affine chart. We distinguish this argument from
a finite-field estimate in Section~\ref{par:finite}.

Ranks are unchanged by extension of the ground field. For a matrix
with polynomial entries over $k$, the assertion that some minor of
a prescribed size is nonzero at a point over \emph{any} extension
shows that this minor is a nonzero polynomial over $k$. This
justifies the use of independent transcendental parameters, and
also lets us work over an algebraic closure for projective incidence
estimates, even if the original field is imperfect. When the
characteristic varies the nonvanishing must be established in
each permitted characteristic. An arbitrary integral witness in
characteristic zero would not give the uniform range of primes
in Theorem~\ref{main:critical}.

For clarity, we record the two ways in which finite intersections
of rank conditions will be used. Let
\[
 \begin{split}
 C_1(t)&=\bigoplus_i R_{t-d_i},\\
 C_2(t)&=\bigoplus_{i<j}R_{t-d_i-d_j},\\
 M_t(a)&=\sum_i a_i f_i,\qquad
 B_t(u e_{ij})=u(f_i e_j-f_j e_i).
 \end{split}
\]
Thus $B_t:C_2(t)\to C_1(t)$ and $M_t:C_1(t)\to R_t$ are the first
two maps in the Koszul complex, in reverse order of application.
The standard facts about this complex can be found in
\cite[Chapter~17]{GRcomm} and \cite{BH}.

\begin{lemma}[Open tests]\label{basic:open}
Each of the following properties, for any finite set of degrees,
is open.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M_t$ has maximal rank.
\item $B_t$ is injective and $\ker M_t=\operatorname{im} B_t$.
\end{enumerate}
A witness for each individual degree suffices to obtain a common
nonempty open set, provided the parameter space and ground field
are the same.
\end{lemma}
\begin{proof}
For (i) use the largest possible minors. For (ii) use the two
lower bounds
\[
       \operatorname{rank} B_t\ge\dim C_2(t),\qquad
       \operatorname{rank} M_t\ge\dim C_1(t)-\dim C_2(t).
\]
Since $M_tB_t=0$, these force equality in both bounds. Conversely
(ii) implies both bounds. The final assertion follows from
irreducibility of the product of affine spaces.
\end{proof}

For unequal degrees the module $C_2(t)$ may be zero even when
$t\ge2\min_i d_i$. In this case (ii) is precisely injectivity of
$M_t$. Part (ii) is generally stronger than the corresponding
Hilbert function formula in a single degree, since the latter
alone determines only the rank of $M_t$.

\subsection{Truncation and persistence}

Write $d=\min_i d_i$ and put
\[
       P_{\mathbf d}(z)=\frac{\prod_i(1-z^{d_i})}{(1-z)^n},
          \qquad p_t=[z^t]P_{\mathbf d}(z).
\]
Let $\tau=\inf\{t\ge0:p_t\le0\}$, with value $+\infty$ if the set
is empty. Then $[P_{\mathbf d}]_+=\sum_{0\le t<\tau}p_tz^t$.
Expanding the numerator gives the exact formula
\begin{equation}\label{basic:raw}
       p_t=N_t-\dim C_1(t)+\dim C_2(t)\qquad(0\le t<3d).
\end{equation}
The restriction $t<3d$ guarantees that terms supported on triples
of distinct indices are absent. For $t<2d$ the pair term also
vanishes. In these ranges one can pass from a finite calculation
to a statement about the truncated series without any hypothesis
on the signs of later coefficients.

\begin{proposition}[Stopping rules]\label{basic:stop}
The prediction $H_{R/I}=[P_{\mathbf d}]_+$ holds through $L$ under
either of the following hypotheses.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $L<2d$ and every $M_t$ through $L$ has maximal rank.
\item $L<3d$ and Lemma~\ref{basic:open}\textup{(ii)} holds through $L$.
\end{enumerate}
If the computed Hilbert function reaches zero in the indicated
interval, the prediction holds in every degree. For any list, an
injection in one degree implies injections below it, and a
surjection in one degree implies surjections above it.
\end{proposition}
\begin{proof}
In (i) we have $\dim(R/I)_t=\max(0,p_t)$ through $L$. In (ii) the
rank formula gives $\dim(R/I)_t=p_t$ there. A zero of the Hilbert
function persists because $R_{t+1}=R_1R_t$. Thus these calculations
give the positive truncation. If there is a first zero, all later
dimensions are determined by persistence, independently of the
later $p_t$. For the injection assertion a nonzero element of the
kernel remains nonzero on multiplication by a monomial of any
degree, since it belongs to a free module over a domain.
\end{proof}

\begin{example}[A sign change after truncation]
In three variables take four general quadrics. Four independent
quadrics leave dimension two in degree two. The ideal
$(x^2,y^2,z^2,xy)$ contains all cubics, so the first zero for
general quadrics is in degree three. The formal series
$(1-z^2)^4/(1-z)^3=(1-z)(1+z)^4$ has coefficient $-2$ in
degree three. A later positive coefficient is possible for other
counts. For five quadrics the polynomial is $(1-z)^2(1+z)^5$,
which has leading coefficient one and a negative coefficient in
degree three. Keeping all the positive coefficients would then
give an impossible Hilbert function.
\end{example}

\subsection{Comparison of two kinds of exactness}

In the range $t<3d$ there is a useful shortcut for checking the
independence of the elementary skew relations. It is especially
helpful when the input is a Hilbert function calculation on an
interval rather than a resolution.

\begin{lemma}\label{basic:shortcut}
Suppose $0\le L<3d$ and $M_v$ is injective for all $v\le L-d$.
Then $B_t$ is injective for all $t\le L$. Consequently equality
of the Hilbert function with the untruncated coefficients through
$L$ implies Lemma~\ref{basic:open}\textup{(ii)} through $L$.
\end{lemma}
\begin{proof}
If $B_t(u)=0$, its $i$th component is a relation among the $f_j$,
with zero coefficient at $i$, in total degree $t-d_i\le L-d$.
Its other coefficients are the signed entries $u_{ij}$ with one
index fixed. Injection gives their vanishing. Under the stated
Hilbert function hypothesis, $v\le L-d<2d$ gives injection by
\eqref{basic:raw}. Now $B_t$ has the dimension required of
$\ker M_t$ and its image lies in that kernel.
\end{proof}

For instance if all degrees are equal, to apply the recovery
argument below with $L=2d+2$ and $d\ge3$, it suffices to know the
untruncated Hilbert function through $2d+2$. A single dimension at
$2d$ would leave out precisely the two degrees used by the
three-multiplier argument. The larger linear interval is used to
reduce the number of products needed for recovery.

\section{A parity argument for unequal degrees}\label{par:sec}

The first range admits a short proof that has no restriction on the
characteristic or on the number of generators. The degree of a generator
enters the argument twice. It specifies the space from which a general
vector is chosen, and it singles out a complementary graded piece of an
ideal associated to one linear functional. The second role is what allows
one count of monomials to control the dimensions of many incidence
varieties at once.

Write $R=k[x_1,\ldots,x_n]$, with $n\ge2$, and set
\[
 N_j^{(n)}=\dim_k R_j=
 \begin{cases}
 \binom{n+j-1}{n-1} & j\ge0,\\
 0 & j<0.
 \end{cases}
\]
We suppress the superscript while the number of variables is fixed.
The list of generating degrees $d_1,\ldots,d_r$ is finite, with
$d_i\ge d\ge1$. Repetitions are allowed. Let $f=(f_1,\ldots,f_r)$,
where $f_i\in R_{d_i}$, and write $I=(f_1,\ldots,f_r)$. At a degree $T$
the relevant linear map is
\begin{equation}\label{par:map}
 M_T(f):\bigoplus_{i=1}^r R_{T-d_i}\longrightarrow R_T,\qquad
            (a_i)_i\longmapsto\sum_i f_i a_i .
\end{equation}
The same coordinates of the $f_i$ appear in many positions of this
matrix. We will handle these repetitions without requiring independent
entries.

\begin{theorem}[Unequal degrees in arbitrary characteristic]\label{par:main}
Over any infinite field, for general $f$, simultaneously for all
$0\le T\le 2d-n+1$ the map \eqref{par:map} has maximal rank. In
particular,
\begin{equation}\label{par:formula}
        \dim_k(R/I)_T=\max\left(0,N_T-\sum_i N_{T-d_i}\right).
\end{equation}
This agrees with the positive truncation in Fr\"oberg's conjecture
\cite{Fro}. If the right side is zero for any $T$ in this range, the
entire series is as predicted.
\end{theorem}

The interval can be empty. Even when it is nonempty, all of it below $d$
is automatic. Our interest is in the opposite regime from results in
which the number of variables grows with fixed degree, such as
\cite{BDL}. For fixed $n$ the interval approaches the first possible
degree $2d$ of a pair relation up to an additive constant. The proof
also yields bounds on the exceptional sets for each individual degree.

\subsection{The monomial count}

For $j\ge0$ put
\[
 \mathcal M_j=\left\{u\in\mathbb Z_{\ge0}^n:\sum_i u_i=j\right\}.
\]
Thus $|\mathcal M_j|=N_j$. We use the uniform probability on the
vectors, so that, for example, $(2,0)$ and $(1,1)$ are equally likely
in $\mathcal M_2$ for $n=2$. Sampling two independent variable names
and counting them would give a different distribution.

\begin{lemma}[Thinning]\label{par:thin}
Let $0\le e\le l$. Choose $v$ uniformly from $\mathcal M_l$. Make
a list of $l$ distinguishable positions in which $v_j$ positions
have label $j$. Choose a uniform $e$-element subset of positions and
let $u_j$ count its occurrences of label $j$. Then $u$ is uniform on
$\mathcal M_e$.
\end{lemma}
\begin{proof}
For a given $u\in\mathcal M_e$ the number of pairs consisting of a
vector $v$ and a choice of positions yielding $u$ is
\[
 \begin{aligned}
 \sum_{\substack{v\in\mathcal M_l\\v\ge u}}
       \prod_{j=1}^n\binom{v_j}{u_j}
 &= [z^{l-e}]\prod_{j=1}^n
          \left(\sum_{b\ge0}\binom{u_j+b}{u_j}z^b\right)\\
 &= [z^{l-e}](1-z)^{-e-n}
  = \binom{l+n-1}{l-e}.
 \end{aligned}
\]
The inequality is coordinatewise. Each pair has probability
$1/(N_l\binom le)$, and the count is independent of $u$.
\end{proof}

\begin{lemma}[A square divisor]\label{par:square}
Suppose $e\ge0$ and $T\ge2e+n-1$. There are jointly distributed
vectors $a\in\mathcal M_T$ and $u\in\mathcal M_e$ with uniform
marginals such that $a\ge2u$. Consequently, for any
$A\subseteq\mathcal M_e$,
\begin{equation}\label{par:shadow}
 \frac{\#\{a\in\mathcal M_T:\exists u\in A,\ a\ge2u\}}{N_T}
            \ \ge\ \frac{|A|}{N_e}.
\end{equation}
If $T\ge2e+2$ as well and $A$ is nonempty and proper, the inequality
is strict.
\end{lemma}
\begin{proof}
Choose a uniform $a$ and write $a=2v+\alpha$, where each $\alpha_i$
is zero or one. Conditional on any possible $\alpha$, the vector
$v$ is uniform of total degree
\[
                  l=\frac{T-|\alpha|}{2}\ge e .
\]
Indeed $T-|\alpha|\ge2e-1$ and this difference is even. Thinning $v$
to $e$ positions gives the asserted conditional and hence unconditional
distribution. Whenever the thinned vector is in $A$, the event on
the left of \eqref{par:shadow} occurs.

For strictness, give $\mathcal M_e$ the connected graph obtained by
moving one occurrence of one label to another. Connectivity follows
by successively decreasing the sum of the absolute coordinate
differences from a given target. Choose adjacent vectors $u\in A$
and $u'\notin A$. Their coordinatewise maximum has total degree
$e+1$. Some parity class has $l\ge e+1$, by taking $|\alpha|=0$
or $1$ according to the parity of $T$. Extend the maximum to degree
$l$ to obtain a possible $v$. The corresponding $a$ has a divisor
from $A$ but the thinning can select $u'$ with positive probability.
\end{proof}

There are two different thresholds in this argument. The existence
of a divisor of the required size for every monomial is exact for this
method. At $T=2e+n-2$, with $e\ge1$, the vector
$(2e-1,1,\ldots,1)$ has $\sum_i\lfloor a_i/2\rfloor=e-1$.
The coupling would already fail on this vector. This does not predict
that the Hilbert function changes at that degree. For instance one
generator presents no such difficulty at any degree. For the strict
version the extra assumption matters only for the binary endpoint
$n=2$, $T=2e+1$. Each vector then has a unique divisor of the indicated
size and equality always holds in \eqref{par:shadow}.

\begin{example}
Let $n=3$, $e=2$, $T=6$. The all-even parity class consists of
$10$ monomials, each giving a vector of total degree three before
thinning. There are also three classes with two odd entries, each
of size six and of total degree two after removing the parity and
halving. The $28$ original choices give a uniform final distribution
on the six quadratic monomials. For $A$ consisting of the exponent
vector of $x_1x_2$, the square multiples in degree six number six,
since they are $x_1^2x_2^2$ times a quadratic. The lower bound
$28/6$ is strictly smaller. In a vector-space application we may
round the bound up even before using strictness.
\end{example}

\subsection{Nested kernels and products of spaces}

For two vector subspaces $B,C$ of homogeneous forms write $BC$ for
the linear span of all products $bc$. We first transfer the count
without imposing any duality hypothesis.

\begin{proposition}\label{par:product}
Suppose $B\subseteq R_e$, $C\subseteq R_D$, $D-e\ge n-1$ and
$B R_{D-e}\subseteq C$. Put $T=D+e$. Then
\[
          \frac{\dim BC}{N_T}\ \ge\ \frac{\dim B}{N_e}.
\]
The inequality is strict if $D-e\ge2$ and $0\ne B\ne R_e$.
\end{proposition}
\begin{proof}
Fix a monomial order. Row reduction in the degree-$e$ monomial
basis gives a basis of $B$ with distinct leading monomials $x^u$,
$u\in A$, where $|A|=\dim B$. For the basis element $b_u$ with
leading exponent $u$, every form
\[
              b_u(x^{a-2u}b_u),\qquad a\in\mathcal M_T,\quad a\ge2u,
\]
belongs to $BC$. The factor in parentheses belongs to $C$ by the
assumed inclusion. Its product with $b_u$ has leading exponent $a$
by multiplicativity of the order. Choose one such product for each
distinct $a$. They are independent by their distinct leading terms.
Lemma~\ref{par:square} gives the bound. No polarization is used,
so even when the cross terms in a square vanish the proof is unchanged.
\end{proof}

For $0\ne\lambda\in R_T^*$ put
\[
 K_j(\lambda)=\{a\in R_j:\lambda(ab)=0\text{ for all }b\in R_{T-j}\},
 \]
\[ k_j(\lambda)=N_j-\dim K_j(\lambda)
 \qquad(0\le j\le T).
\]
The two numbers $k_j$ and $k_{T-j}$ agree, being ranks of transpose
matrices. Every such rank is positive, since every monomial of degree
$T$ factors in degrees $j,T-j$. We have
\begin{equation}\label{par:nest}
      K_j(\lambda)R_i\subseteq K_{j+i}(\lambda)
                 \qquad(0\le i\le T-j).
\end{equation}
Indeed one may multiply the testing form of degree $T-j-i$ by a
degree-$i$ form before applying the defining test. This is the
graded ideal property of the annihilator associated to $\lambda$.
It requires only the pairing by multiplication. In small characteristic
it would be unsafe to identify every linear functional with an
ordinary polynomial acting by differential operators.

Apply Proposition~\ref{par:product} to $B=K_e(\lambda)$ and
$C=K_{T-e}(\lambda)$ whenever $T\ge2e+n-1$. One obtains
\begin{equation}\label{par:ker}
       \operatorname{codim}_{R_T}
        \big(K_e(\lambda)K_{T-e}(\lambda)\big)
               \ \le\ \frac{k_e(\lambda)}{N_e}\,N_T .
\end{equation}
The right side uses the \emph{relative} rank in the smaller degree.
This normalization permits taking a minimum over many degrees before
estimating a simultaneous rank locus. The nesting \eqref{par:nest}
is essential to the proof. Two spaces specified only by their
dimensions need not contain the square multiples used above.

\subsection{Stratifying the dual space}

We recall the dimension argument in some detail. We use the elementary
dimension facts for algebraic varieties, including the bound by tangent
dimension and the fiber dimension theorem, as in \cite{PAHarr}. Work
over an algebraically closed field for this subsection. Let $E$ be a
nonempty finite set of integers $e\ge0$ with $T\ge2e+n-1$. For each
$e\in E$ prescribe a rank $k_e$, and let $Z\subseteq\mathbf P(R_T^*)$
be the locus of $[\lambda]$ on which
\[
       \phi_e(\lambda):R_e\longrightarrow R_{T-e}^*,
       \qquad a\longmapsto (b\longmapsto\lambda(ab))
\]
has precisely that rank, simultaneously for all $e$. This is a locally
closed set. We use the dimensions of its irreducible components. It is
convenient to take the reduced structure, although the tangent calculation
also applies to the equations by minors before reduction.

\begin{lemma}[Simultaneous rank bound]\label{par:stratum}
If $Z$ is nonempty, put
\[
                         h=\min_{e\in E}\frac{k_e}{N_e}.
\]
Then $0<h\le1$ and $\dim Z\le hN_T-1$. If $n\ge3$ and $h<1$,
the dimension inequality is strict.
\end{lemma}
\begin{proof}
Take a nonzero vector $\lambda$ in the punctured affine cone over
$Z$. A tangent vector $\psi\in R_T^*$ to that cone satisfies
\[
             \psi(K_e(\lambda)K_{T-e}(\lambda))=0
                         \qquad (e\in E).
\]
In fact take bases for the two spaces in the pairing so that the
matrix for $\lambda$ is zero outside a leading invertible square
of size $k_e$. Append one row from the remaining rows and one column
from the remaining columns. The coefficient of $\epsilon$ in the
determinant for $\lambda+\epsilon\psi$ on this square of size
$k_e+1$ is the determinant of the invertible block times the added
corner entry for $\psi$. It must vanish, since all minors of this
size vanish on the cone. The remaining basis elements are bases
of the two kernels. If either kernel is zero the assertion is automatic.

The tangent space thus has dimension at most the codimension of
each of the indicated products. Apply \eqref{par:ker} at an $e$
attaining the minimum. For $h<1$, $K_e$ is nonzero and proper.
If $n\ge3$ then $T-2e\ge2$, so strictness follows from the strict
part of Proposition~\ref{par:product}. The dimension of the punctured
cone is at most the bound on tangent dimensions and is one larger
than the projective dimension, proving the claim.
\end{proof}

We used a single index attaining the minimum. Taking every tangent
equation can give a smaller bound on particular simultaneous rank
loci, but the one index already suffices for all generator counts.
There is no smoothness assumption on a catalecticant rank locus in
this reasoning.

\subsection{The incidence and its exceptional fibers}

Fix $0\le T\le 2d-n+1$. Indices with $d_i>T$ impose no condition
on the degree in question. If all indices have that property the map
has zero source and the theorem is immediate. Otherwise, in the sums
that follow use only the remaining indices, put $e_i=T-d_i$ and write
\[
    \mathcal F=\prod_i R_{d_i},\qquad
    a=\dim\mathcal F,\qquad L=\sum_i N_{e_i},\qquad C=N_T-L .
\]
Here $a$ counts the coefficients and $L$ counts the columns. In
general these numbers differ greatly. Define the incidence
\[
 \mathcal Y=\{(f,[\lambda])\in\mathcal F\times\mathbf P(R_T^*):
             \lambda(f_i R_{e_i})=0\text{ for each }i\}.
\]
It is closed, by testing monomials in each $R_{e_i}$. Its fiber over
$f$ is the projectivized dual of the cokernel of $M_T(f)$. In
particular the fiber is empty if that cokernel has dimension zero.

Every $e_i$ satisfies $T-2e_i=2d_i-T\ge n-1$. Stratify the
projective factor as in Lemma~\ref{par:stratum}, using the distinct
$e_i$ for $E$. For a nonempty stratum $Z$ let $\mathcal Y_Z$ denote
the part of $\mathcal Y$ with second coordinate in $Z$. Holding this
coordinate fixed imposes $k_{e_i}$ independent linear conditions on
$f_i$, by the transpose pairing. These conditions sum over all
indices with their multiplicities. Even if $e_i=e_j$, the coefficients
in the two positions are independent parameters. On an open on which
a witnessing minor for each rank is nonzero, solving these linear
conditions gives a trivial vector bundle, so
\begin{equation}\label{par:inc}
 \begin{aligned}
   \dim\mathcal Y_Z-a
        &=\dim Z-\sum_i k_{e_i}\\
        &\le hN_T-1-hL=hC-1 .
 \end{aligned}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{par:main}]
Suppose first that $C\le0$. Since $h>0$, every stratum gives an
incidence of dimension strictly less than $a$. There are finitely
many strata, so the closure of the projection to $\mathcal F$ is
proper. Outside this closure the map is surjective.

Suppose now that $C>0$. Every stratum gives dimension at most
$a+C-1$, since $h\le1$. Every fiber over $\mathcal F$ has dimension
at least $C-1$ by the column count. A general fiber has dimension
at most $C-1$, by applying the fiber dimension theorem to each
dominant component of $\mathcal Y$ and avoiding the closures of
the images of the others. It follows that the cokernel has dimension
$C$ and the map is injective.

In both cases this proves nonemptiness of a maximal-rank open. Restore
any omitted generator spaces by taking the product with them. The
matrices have entries in the original field, and a minor that is
nonzero as a polynomial after extension was nonzero before extension.
Intersect the finitely many open conditions for all required degrees.
Over an infinite field one can satisfy them simultaneously on rational
tuples, as the product of a choice of nonzero minors is nonzero.

Since $n\ge2$ the upper endpoint is less than $2d$. In these degrees
the expansion of the untruncated series has coefficient $C$, with
no pair terms. If a coefficient is nonpositive then the quotient
vanishes there. Generation of $R$ in degree one forces all later
components of the quotient to vanish. This proves agreement with
positive truncation, including in the case of a zero reached inside
the interval.
\end{proof}

The same proof says more than maximal rank at a general point.
For example a general nonzero annihilating functional in a positive
cokernel can be chosen to have all the tested catalecticants of
full row rank. It is important here to quantify over the functional
as well as the tuple.

\begin{corollary}[Defect loci]\label{par:defect}
Use the notation of \eqref{par:inc} and let
$\mathcal D_b\subseteq\mathcal F$ be the locus where
$\dim(R/I)_T\ge b$, for $b\ge1$. Put $N_*=\max_i N_{e_i}$.
Then
\[
 \operatorname{codim}_{\mathcal F}\mathcal D_b\ \ge\
 \begin{cases}
     b-C & C\ge0,\\
     b+\lceil(-C)/N_*\rceil & C<0 .
 \end{cases}
\]
If $C>0$, for a general tuple the locus of projective annihilators
on any fixed stratum of parameter $h$ has dimension at most
$hC-1$ when nonempty. In particular a general annihilator has
$k_{e_i}=N_{e_i}$ for all $i$. When $C=1$ this holds for the unique
projective annihilator.
\end{corollary}
\begin{proof}
Above $\mathcal D_b$ all fibers of the incidence have dimension
at least $b-1$. Hence
$\dim\mathcal D_b+b-1\le\dim\mathcal Y$ when this locus is nonempty.
Use \eqref{par:inc} with $h\le1$ if $C\ge0$ and
$h\ge1/N_*$ if $C<0$. Round the codimension up. For the second
assertion apply the fiber dimension theorem directly to each
$\mathcal Y_Z$. In a general fiber of dimension $C-1$, the strata
with $h<1$ have strictly smaller dimension and their finite union
cannot be dense.
\end{proof}

\begin{example}
For five variables, degree $d=8$ and $T=12$ one has
$N_{12}=1820$ and $N_4=70$. With $26$ general octics the matrix is
square. Its nonzero determinant cuts out the exceptional hypersurface
in the affine coefficient space. At $27$ octics the column excess is
$70$, and the first codimension estimate for failure of surjectivity
is already two. The bound uses the parameter space of ordered lists.
Passing to a Grassmannian of spans requires removing linearly
dependent lists first.
\end{example}

\subsection{Full series at large generator counts}

The exact test afforded by the interval is often stronger than its
asymptotic version. Let $D=2d-n+1$ and assume $d\ge n-1$, so that
the degree-$d$ generators are visible in $R_D$. Define
\[
               R(n,d)=\left\lceil\frac{N_D^{(n)}}{N_{D-d}^{(n)}}\right\rceil.
\]
Only here the letter $R$ with numerical arguments denotes a threshold,
as distinguished from the polynomial ring.

\begin{corollary}\label{par:many}
For $n\ge2$ and $d\ge n-1$ the entire Fr\"oberg prediction holds
over every infinite field whenever
\[
                  \sum_i N_{D-d_i}^{(n)}\ge N_D^{(n)}.
\]
In particular $R(n,d)$ generators of the least degree suffice, and
further generators of arbitrary degrees at least $d$ are allowed.
For fixed $n$ and sufficiently large $d$ this sufficient count is
$2^{n-1}+1$ if $n\ge3$ and $2$ if $n=2$.
\end{corollary}
\begin{proof}
The inequality forces a zero in degree $D$, so
Theorem~\ref{par:main} applies to the entire series. To compute the
count put $m=n-1$. Cancellation gives
\begin{equation}\label{par:ratio}
 \frac{N_D^{(n)}}{N_{D-d}^{(n)}}=
      \frac{\binom{2d}{m}}{\binom d m}
       =2^m\prod_{j=0}^{m-1}\left(1+\frac{j}{2(d-j)}\right).
\end{equation}
At $m=1$ this equals two. At $m\ge2$ it exceeds $2^m$ and decreases
to it as $d$ increases. The eventual ceiling follows.
\end{proof}

One can make the threshold explicit without approximating binomial
coefficients. Since $\log(1+t)\le t$ for $t\ge0$, the logarithm of
the product in \eqref{par:ratio} is at most
$m(m-1)/(4(d-m+1))$. Thus for $m\ge2$ it suffices that
\[
               d\ge m-1+\frac{m(m-1)}{4\log(1+2^{-m})}
\]
to guarantee $R(n,d)=2^m+1$. This numerical condition is only a
sufficient one. For smaller $d$ the binomial test avoids this loss.

With exactly $2^m$ equal-degree generators the ratio in
\eqref{par:ratio} is on the wrong side of the critical value whenever
$m\ge2$. The difference in dimensions is then of smaller order than
the target space. For fixed $m\ge2$ it is
\[
 \binom{2d}{m}-2^m\binom d m
       =\frac{2^{m-2}m(m-1)}{m!}\,d^{m-1}
                        +O_m(d^{m-2}).
\]
This follows by expanding the two falling factorials and using
$\sum_{j=0}^{m-1}j=m(m-1)/2$. In particular one needs further ranks
in a short interval to settle this case. The lower-order term cannot
be discarded in a proof of the complete series. The critical argument
elsewhere in this paper addresses just these ranks.

\section{Hyperplane syzygies and weak Lefschetz maps}\label{par:hyper}

We now turn to multiplication by a linear form on a quotient.
The relation between Fr\"oberg's conjecture in one fewer variable
and the weak Lefschetz property is classical. See the work on ideals
of general forms of Migliore and Mir\'o-Roig \cite{PAUbi} and the
statement of the implication in the survey of Migliore and Nagel
\cite[Proposition~6.3(a)]{PAWeak}. Here we use the ranks in just
one degree of the hyperplane section at a time. One benefit is that
the resulting statements hold over the same fields as the input
rank theorems. Another is that the ambient Hilbert function need
not be known as far as the Hilbert function on the hyperplane.

For a standard graded algebra $A$ and a linear form $\ell$ we consider
\[
               \ell:A_{t-1}\longrightarrow A_t,\qquad
                            a\longmapsto\ell a .
\]
By maximal rank we mean rank $\min(\dim A_{t-1},\dim A_t)$. For an
Artinian graded quotient, the weak Lefschetz property means there
exists one $\ell$ of maximal rank in every degree. We state the
degreewise conclusions also when the quotient need not be Artinian.
If the initial generators include linear forms, a nonzero linear
form in the polynomial ring could have zero image in $A$. Our maps
always use the image in $A$, without requiring that image to be
nonzero.

\subsection{Lifting a relation}

Fix $0\ne\ell\in R_1$, let $S=R/(\ell)$ and denote restriction by a
bar. Set $A=R/I$ and $B=S/(\bar f_1,\ldots,\bar f_r)$. Thus
$B=A/\ell A$. Let
\[
 Z_t(f)=\ker M_t(f),\qquad
 Z_t(\bar f)=\ker\left(\bigoplus_i S_{t-d_i}
               \xrightarrow{\,\bar f\,} S_t\right).
\]
The list of restricted forms is indexed by the same $i$, even if
some restriction is zero. A relation in $Z_t(f)$ gives one in
$Z_t(\bar f)$ by reducing its coefficients. The converse can fail
even for a relation among nonzero restrictions.

\begin{lemma}[Lifting criterion]\label{par:lift}
For $t\ge1$ there is an exact sequence
\begin{equation}\label{par:seq}
 Z_t(f)\longrightarrow Z_t(\bar f)
   \xrightarrow{\ \partial\ } A_{t-1}
   \xrightarrow{\ \ell\ } A_t\longrightarrow B_t\longrightarrow0 .
\end{equation}
In particular, multiplication by $\ell$ in this degree has maximal
rank exactly when $B_t=0$ or all degree-$t$ relations among the
restrictions lift to relations in $R$.
\end{lemma}
\begin{proof}
Lift the coefficients of a relation $(\bar a_i)_i$ to homogeneous
$a_i\in R_{t-d_i}$. Then
\[
                           \sum_i a_i f_i=\ell g
\]
for a unique $g\in R_{t-1}$, since $\ell$ is a nonzero element of a
polynomial ring over a field. Changing the lifts by $\ell b_i$ changes
$g$ by $\sum_i b_i f_i$. Define $\partial$ to be the class of $g$ in
$A_{t-1}$. If the relation lifts to one over $R$, this class is zero.
Conversely, if $g=\sum_i b_i f_i$, with $b_i$ chosen in their required
homogeneous degrees, then $a_i-\ell b_i$ give a relation lifting
$(\bar a_i)_i$. This proves exactness at the second term. The same
display shows that $\operatorname{im}\partial$ consists precisely of
the classes annihilated by $\ell$. Exactness on the right follows by
definition of $B$. A map of finite-dimensional spaces has maximal
rank if and only if its kernel or its cokernel is zero.
\end{proof}

Let $\mathbf e_i$ denote the $i$th free generator in the source of the
presentation of the ideal, in internal degree $d_i$. Call the span
of the elements
\[
        b_{ij}(\bar f_j\mathbf e_i-\bar f_i\mathbf e_j),
       \qquad b_{ij}\in S_{t-d_i-d_j},\quad i<j ,
\]
the space of Koszul relations in $Z_t(\bar f)$. It is the degree-$t$
image of the second differential of the Koszul complex, with the
usual freedom in the signs of the free generators
\cite[Chapter~17]{GRcomm}. We need no exactness theorem for that
complex.

\begin{corollary}\label{par:koszul}
If every degree-$t$ relation of the restricted list is Koszul,
multiplication by $\ell$ is injective from $A_{t-1}$ to $A_t$.
If the restricted multiplication map $M_t(\bar f)$ has maximal rank,
multiplication by $\ell$ has maximal rank in that degree. If $M_t(\bar f)$
is onto then multiplication by $\ell$ is onto in this and every later
degree.
\end{corollary}
\begin{proof}
A Koszul relation lifts simply by lifting its coefficients $b_{ij}$
and using the original $f_j,f_i$ in the two slots. The equality
$f_jf_i=f_if_j$ holds in every characteristic. If $M_t(\bar f)$ is
injective there is no relation to lift. If it is surjective then
$B_t=0$, and $B_{t'}=0$ for $t'\ge t$ since $B$ is generated in
degree one. Apply Lemma~\ref{par:lift}.
\end{proof}

The first assertion does not require uniqueness of the expressions
in terms of pairs. It makes a difference when $t\ge2d$. In this
range the multiplication map for the generators may have nonzero
kernel and nonzero cokernel, while all its relations are Koszul.
In that event one still has injection by a linear form in the
ambient algebra.

\begin{example}[Failure of unrestricted lifting]
Take $R=k[x,y,z]$, $\ell=z$, $f_1=x^2$, $f_2=x^2+yz$.
In degree two the relation $(1,-1)$ on restriction yields
$\partial(1,-1)=-y$ in $A_1$, a nonzero element. The class of $y^2$
survives in $B_2$, so both kernel and cokernel in \eqref{par:seq}
are nonzero. This example also shows why a test of surjectivity on
the restriction alone would be insufficient to characterize maximal
rank.
\end{example}

\subsection{The range supplied by parity}

The following statement makes the linear form fixed before the
generators are chosen. For existence of maximal-rank maps in the
Artinian setting this is enough, and the fixed choice will be useful
over finite fields.

\begin{theorem}\label{par:wlp}
Let $n\ge3$, $k$ infinite, $d_i\ge d\ge1$, and fix a nonzero
$\ell\in R_1$. For general forms of the indicated degrees,
multiplication by $\ell$ on $A=R/(f_1,\ldots,f_r)$ has maximal
rank in every target degree
\[
                        1\le t\le 2d-n+2 .
\]
Write $D'=2d-n+2$. If $D'\ge0$ and
\begin{equation}\label{par:hypercount}
            \sum_i N_{D'-d_i}^{(n-1)}\ge N_{D'}^{(n-1)},
\end{equation}
multiplication by $\ell$ has maximal rank in all degrees. In
particular for fixed $n$ and sufficiently large $d$, at least
$2^{n-2}+1$ generators of degree $d$ suffice for this last conclusion
in every characteristic. For $n=3$ two degree-$d$ generators suffice.
If additionally $r\ge n$, the general quotient in each of these
all-degree assertions is Artinian and has the weak Lefschetz property.
\end{theorem}
\begin{proof}
Choose coordinates in which $\ell=x_n$. In each degree $d_i$ the map
$R_{d_i}\to S_{d_i}$ onto forms in the first $n-1$ variables is
surjective. The product of these maps pulls a nonempty open in the
parameter space of $S$ back to a nonempty open in that of $R$.
By Theorem~\ref{par:main} in $n-1$ variables, $M_t(\bar f)$ has
maximal rank through degree $2d-(n-1)+1=D'$. Now use
Corollary~\ref{par:koszul}. The inequality \eqref{par:hypercount}
forces surjectivity at $D'$, giving surjectivity in the remaining
degrees. The specialized counts follow from Corollary~\ref{par:many}
in $n-1$ variables.

For $r\ge n$ the general quotient is Artinian. Indeed choose the
first $n$ forms to be $x_i^{d_i}$ for $1\le i\le n$. Their ideal
contains all forms of degree $1+\sum_{i=1}^n(d_i-1)$ by counting
exponents of monomials. The corresponding surjectivity is an open
condition, which therefore holds on a nonempty open meeting the
previous one.
\end{proof}

For a fixed tuple meeting any of these conclusions, the required
maximal-rank conditions hold also for a general choice of the linear
form. In a finite range this follows from the minors for multiplication
in that fixed quotient. In the all-degree case of the theorem we need
only include the ranks through $D'$, with surjectivity there. For
general linear forms the quotient by that form is still zero at $D'$,
which gives the remaining surjections. No countable intersection of
nonempty opens is involved.

\begin{example}
In five variables the parity test for the entire Hilbert series with
equal degrees uses $17$ forms for large $d$. On a hyperplane it uses
only $9$. Thus with $9\le r\le16$ the argument gives the weak
Lefschetz property in all degrees without first computing the entire
ambient Hilbert function. Numerically, at $d=30$ the relevant
hyperplane ratio is
\[
             \frac{\binom{60}{3}}{\binom{30}{3}}
                       =\frac{34220}{4060}<9 .
\]
The count is sufficient over every infinite field even when the
characteristic is much smaller than $d$.
\end{example}

The implication can also be used in the opposite direction to get
Hilbert information from the restriction. If $M_t(\bar f)$ is
injective in every degree up to $t_0$, then $M_t(f)$ is injective
in the same interval. Indeed a nonzero relation there reduces to zero
modulo $\ell$ and can therefore be divided by $\ell$. Repeating would
produce a nonzero relation of negative total degree. More generally,
if every restricted relation is Koszul up to $t_0$, lift an expression
in the Koszul generators, subtract and divide the remaining relation
by $\ell$. Induction shows that the ambient relations are also Koszul
through $t_0$. This deduction alone does not imply independence of the
Koszul generators, which is a question about the next differential.

\subsection{Passing the pair degree on a hyperplane}

For the next application we state the precise dependence on the other
parts of the paper. It uses the subcritical Koszul assertion, and the
critical and supercritical assertions in one fewer variable. This
application can be omitted from the proof of each of those assertions.

\begin{corollary}\label{par:deep}
Let $n\ge6$ be fixed, let $d$ be sufficiently large in terms of $n$,
and choose general forms over an infinite field.
\begin{enumerate}
\item If $r<2^{n-2}$ and $d_i\ge d$ with minimum $d$, then in every
characteristic multiplication by a fixed nonzero linear form on $A$
is injective in all target degrees through $(2+\delta)d$, for some
$\delta>0$ depending only on $n$.
\item If all $d_i=d$ and the characteristic is zero or $p>2d$,
then for every $r$ the same maps have maximal rank through
$(2+\delta)d$. When $r\ge2^{n-2}$ they have maximal rank in every
degree and $A$ has the weak Lefschetz property.
\end{enumerate}
Here the constant $\delta$ is taken from the subcritical
result for $n-1$ variables.
\end{corollary}
\begin{proof}
Restrict to the fixed hyperplane as in Theorem~\ref{par:wlp}. In
the first case the subcritical assertion used for
Theorem~\ref{main:uniform}, applied to the $n-1$ variable presentation
with its prescribed degrees, says that every relation through that
target degree is Koszul. Apply Corollary~\ref{par:koszul}. This
also proves the low-count case in the second assertion.

At the critical count the restricted multiplication map is injective
up to the last positive degree and surjective at the next by the
critical-generator theorem. Above the critical count the same
alternative holds up to the first zero by Theorem~\ref{par:main}
and Corollary~\ref{par:many} in $n-1$ variables. Both first zeros
precede degree $2d$. After a zero, surjectivity persists.
Corollary~\ref{par:koszul} therefore gives the all-degree conclusion.
In this case $r\ge 2^{n-2}\ge n$, so the Artinian assertion follows
as in Theorem~\ref{par:wlp}.
\end{proof}

For the critical count in this corollary, write
$t_0=2d-\lceil(n-1)/2\rceil+1$. The hyperplane quotient first
vanishes in degree $t_0$. Thus the ambient Hilbert function strictly
increases up to degree $t_0-1$, and is nonincreasing from that point
onward. In fact the positive consecutive differences through degree
$t_0-1$ are
\[
               N_t^{(n-1)}-2^{n-2}N_{t-d}^{(n-1)}
                       \quad(1\le t<t_0).
\]
These are the cokernel dimensions in \eqref{par:seq}, since the
linear map by $\ell$ is injective in that range. A plateau at a later
map is compatible with the surjectivity assertion.

\section{Boundary minors and finite fields}\label{par:finite}

Genericity after extending scalars does not automatically furnish a
tuple over a finite field. The open condition could exclude every
rational point of the coefficient space. We give two bounds. The
first controls the probability of success when coefficients are chosen
uniformly and independently. The second gives an existence test in
terms of degrees in the coefficients of one generator at a time.
Both exploit that in the interval of Theorem~\ref{par:main} at most
two degrees of the map \eqref{par:map} require testing. This removes
a factor of order $d$ from a bound obtained by using one minor in
every degree. In the application to the weak Lefschetz property we
can dispense with the ambient minors completely.

\subsection{The degrees to be tested}

For this section specify a number of variables $j\ge2$ and an integer
$0\le U\le2d-j+1$. Write
\[
       L_t^{(j)}=\sum_i N_{t-d_i}^{(j)},\qquad
       \rho_t^{(j)}=\min\{L_t^{(j)},N_t^{(j)}\}.
\]
If it exists, let $v$ be the least index $0\le t\le U$ with
$L_t^{(j)}\ge N_t^{(j)}$. Define a set $E(j,U)$ of test degrees by
\[
 E(j,U)=
 \begin{cases}
    \{U\},&\text{if no such }v\text{ exists},\\
    \{v\},& L_v^{(j)}=N_v^{(j)},\\
    \{v-1,v\},& L_v^{(j)}>N_v^{(j)} .
 \end{cases}
\]
Since $L_0^{(j)}=0$ any $v$ in this definition is positive.
Tests with $\rho_t^{(j)}=0$ can be omitted, or interpreted as
having determinant one.

\begin{lemma}\label{par:boundary}
For any fixed list of forms in $j$ variables, maximal rank of
$M_t(f)$ for $t\in E(j,U)$ implies maximal rank in every degree
from zero to $U$. If $v$ exists then all higher maps, including those
beyond $U$, are surjective.
\end{lemma}
\begin{proof}
Injectivity at one degree forces it in every smaller degree. A
nonzero relation in a smaller degree could be multiplied by a monomial
of the difference in degrees to give a nonzero relation at the tested
degree. Surjectivity at one degree implies surjectivity at all larger
degrees by generation of the polynomial ring in degree one. If there
is no $v$, the test at $U$ gives injectivity. At a square test matrix
maximal rank gives both conditions at $v$. At a strict crossing the
two tests give injectivity at $v-1$ and surjectivity at $v$.
\end{proof}

The argument does not depend on any characteristic estimate. The
existence of nonzero minors of the required sizes is the step that
requires a theorem on general forms.

\subsection{Several prescribed restrictions}

We allow any fixed finite list $\mathcal L$ of surjective linear
restrictions of the variables over $\mathbb F_q$. A member $L$ is
specified by a surjection of degree-one spaces
\[
   L:(\mathbb F_q[x_1,\ldots,x_n])_1
                \longrightarrow(\mathbb F_q[z_1,\ldots,z_{j_L}])_1,
             \qquad 2\le j_L\le n .
\]
We also denote by $L$ the induced homomorphism of graded algebras.
It is surjective in each degree, by lifting the linear factors of
monomials in the $z_i$. The identity map, a coordinate quotient and
a change of basis followed by a quotient are allowed. The list is
fixed before choosing the coefficients. For each $L$ give a cutoff
$0\le U_L\le2d-j_L+1$. Define
\begin{equation}\label{par:samplebounds}
 \begin{aligned}
   D_{\mathcal L}&=
      \sum_{L\in\mathcal L}\ \sum_{t\in E(j_L,U_L)}
                              \rho_t^{(j_L)},\\
   D_{\mathcal L,i}&=
      \sum_{L\in\mathcal L}\ \sum_{t\in E(j_L,U_L)}
             \min\{\rho_t^{(j_L)},N_{t-d_i}^{(j_L)}\}.
 \end{aligned}
\end{equation}

\begin{theorem}[Simultaneous finite-field bounds]\label{par:sample}
Choose all coefficients of all $f_i$ independently and uniformly in
$\mathbb F_q$. With probability at least
\[
                       1-\frac{D_{\mathcal L}}{q}
\]
every list $L(f)$ satisfies \eqref{par:formula} with $j_L$ variables
in all degrees through $U_L$. If it reaches zero there, it has the
predicted series in all degrees. Independently of the probability
bound, there exists a tuple over $\mathbb F_q$ with all these
conclusions if
\begin{equation}\label{par:exist}
                      \max_i D_{\mathcal L,i}\le q .
\end{equation}
\end{theorem}
\begin{proof}
Use coefficient variables for the original list of forms in $n$
variables. For each test $(L,t)$ the map $M_t(L(f))$ has a nonzero
minor of order $\rho_t^{(j_L)}$ over the algebraic closure, by
Theorem~\ref{par:main} and surjectivity of restriction on the
parameter space. Its polynomial has coefficients in $\mathbb F_q$,
as the matrix is defined there. For each test choose one such minor.
Their product $P$ is nonzero in the polynomial ring over $\mathbb F_q$,
regardless of dependence among the restrictions. Each matrix column
is linear homogeneous in the coefficients of a single $f_i$.
Thus $P$ has total degree $D_{\mathcal L}$. More precisely it is
multihomogeneous in the coefficient blocks and has degree in the
$i$th block at most $D_{\mathcal L,i}$, since only
$N_{t-d_i}^{(j_L)}$ columns in that test can come from the $i$th
generator.

The probability that $P$ vanishes is bounded by the polynomial
zero estimate \cite{PASchwartz}. For clarity, in an induction on the
number of variables take the degree $s$ in the last one. The leading
coefficient vanishes at a random choice of the other variables with
probability at most $(D_{\mathcal L}-s)/q$ by induction. Otherwise
there are at most $s$ roots among the $q$ possible last coordinates.
The base case is the univariate root bound. When $P$ does not vanish,
Lemma~\ref{par:boundary} supplies every claimed rank.

To prove existence under \eqref{par:exist} we use the following
injectivity fact for evaluation. For a single block of variables
$X_1,\ldots,X_b$, a homogeneous polynomial of degree $a\le q$ that
vanishes everywhere on $\mathbb F_q^b$ is zero. For $a<q$ this
follows by applying the univariate root bound one variable at a time.
For $a=q$, the only monomials with an exponent at least $q$ are pure
powers $X_i^q$. Their coefficients vanish by evaluating on the
coordinate vectors. All remaining exponents are strictly less than
$q$, so the univariate argument applies again. For several blocks,
fix values of every block except the first. Identical vanishing would
force every coefficient of the first-block polynomial to vanish at
those fixed values. Repeat in the remaining blocks, using the
multihomogeneity to invoke the same argument at each step. Hence a
nonzero $P$ subject to \eqref{par:exist} has a nonzero evaluation.
\end{proof}

The allowance of equality in \eqref{par:exist} depends on homogeneous
degree in a whole block. Merely knowing that each individual exponent
is at most $q$ would allow the vanishing polynomial $X^q-X$.
Even in one homogeneous block the argument cannot allow arbitrary
degree $q+1$, as $X^qY-XY^q$ vanishes on all pairs. This concerns
the method of ensuring nonvanishing of a chosen minor product. It
does not rule out other tuples witnessing maximal rank over smaller
fields.

\subsection{Bounds independent of the generator count}

The formulas in \eqref{par:samplebounds} can be evaluated without
constructing any forms. For simpler numerical conditions use
\begin{equation}\label{par:rough}
 \begin{aligned}
     D_{\mathcal L}&\le 2\sum_{L\in\mathcal L}N_{U_L}^{(j_L)},\\
     \max_i D_{\mathcal L,i}
           &\le 2\sum_{L\in\mathcal L}N_{U_L-d}^{(j_L)} .
 \end{aligned}
\end{equation}
Indeed each inner sum has at most two terms. For fixed $n$ and
a fixed number of restrictions the right side of the first inequality
is $O_n(|\mathcal L|d^{n-1})$, compared with the $d^n$ scale obtained
by summing all degree bounds through a cutoff of order $d$ in the
ambient ring. If only proper hyperplane sections are needed, the
power drops to $d^{n-2}$.

\begin{corollary}\label{par:finiteweak}
Let $n\ge3$, $D'=2d-n+2\ge0$, and let $\ell$ be a prescribed
nonzero linear form over $\mathbb F_q$. For a uniform random list
of forms the probability that multiplication by $\ell$ fails maximal
rank in any target degree $1\le t\le D'$ is at most
\[
                         \frac{2N_{D'}^{(n-1)}}{q}.
\]
If \eqref{par:hypercount} holds this bounds the probability of failure
in any degree at all. A tuple meeting these rank requirements exists
provided $q\ge 2N_{D'-d}^{(n-1)}$.
\end{corollary}
\begin{proof}
Use just the restriction modulo $\ell$ in Theorem~\ref{par:sample},
with the two estimates in \eqref{par:rough}. Apply
Corollary~\ref{par:koszul} in the ambient ring. If the numerical
inequality in \eqref{par:hypercount} holds, the restricted quotient
vanishes from degree $D'$ on.
\end{proof}

There is a qualification when a finite-field statement about maps
is to imply the weak Lefschetz property for an \emph{Artinian}
algebra. The same tuple must give an Artinian quotient. In the
infinite-field argument we intersected two nonempty opens. Over
$\mathbb F_q$ one can add a minor explicitly. For $r\ge n$ choose
$n$ of the prescribed degrees, say the first $n$, and put
$H=1+\sum_{i=1}^n(d_i-1)$. The specialization to pure powers in
Theorem~\ref{par:wlp} supplies a nonzero surjective minor of size
$N_H^{(n)}$ for the map of those $n$ generators. Multiply $P$ by
this minor. The failure bound increases by $N_H^{(n)}/q$, and for
the existence criterion it suffices to add $N_{H-d_i}^{(n)}$ to the
first $n$ block bounds. One may instead include the identity among
the restrictions if the ambient count already gives a zero in the
parity range. That alternative needs no extra minor at $H$.

\begin{example}[A square boundary over a finite field]
In the example with $26$ octics in five variables and target degree
$12$, the column count first meets the row count at that degree.
Indeed $N_{11}^{(5)}=1365$ and $26N_3^{(5)}=910$.
The ratios $N_{t-8}^{(5)}/N_t^{(5)}$ are nondecreasing, as is seen
by writing the binomial quotient as a product of factors
$(t-8+i)/(t+i)$ for $1\le i\le4$, starting at $t=8$.
A single determinant of degree $1820$ certifies the entire Hilbert
series there. Its degree in the coefficients of each octic is exactly
$70$. Thus $q\ge70$ suffices for existence of a tuple giving the
series, even though the total-degree probability bound is uninformative
until $q>1820$. The assertion includes fields of characteristic two
as soon as the field size passes the indicated bound.
\end{example}

\subsection{A prescribed flag over the ground field}

A quotient and a sequence of its successive hyperplane sections can
be made to have the predicted series and the weak Lefschetz property
together. For this purpose one must choose \emph{one} list of
generators that works throughout the flag. Over a finite field we
give a bound on the size of the ground field that permits this choice.
Fix coordinates $x_1,\ldots,x_n$ adapted to a prescribed complete
flag, and put
\[
       A_j=\mathbb F_q[x_1,\ldots,x_j]/
              (f_i(x_1,\ldots,x_j,0,\ldots,0)\mid 1\le i\le r)
                 \qquad (1\le j\le n).
\]
For $j\ge2$ there is a canonical identification $A_j/(x_j)=A_{j-1}$.

\begin{corollary}\label{par:flag}
Suppose $d=\min_i d_i\ge n-1$, and for $2\le j\le n$ put
$U_j=2d-j+1$. Assume
\begin{equation}\label{par:flagcount}
              \sum_i N_{U_j-d_i}^{(j)}\ge N_{U_j}^{(j)}
                          \qquad (2\le j\le n).
\end{equation}
Then there are forms over $\mathbb F_q$ for which every $A_j$ is
Artinian with the predicted series and every $x_j$ has maximal rank
as a multiplier in all degrees of $A_j$, provided
\[
                       q\ge 1+2\sum_{a=1}^{n-1}\binom{d}{a}.
\]
For a uniform random tuple the probability of failure is at most
\[
                       \frac{1+2\sum_{a=1}^{n-1}\binom{2d}{a}}{q}.
\]
For fixed $n$ and large $d$, condition \eqref{par:flagcount} holds
if there are at least $2^{n-1}+1$ forms of degree $d$.
\end{corollary}
\begin{proof}
Include each restriction to $j$ variables for $2\le j\le n$ in
Theorem~\ref{par:sample}. For $j=n$ this is the identity. The last
degree in each test range gives
\[
              N_{U_j}^{(j)}=\binom{2d}{j-1},
                \qquad
              N_{U_j-d}^{(j)}=\binom{d}{j-1}.
\]
Multiply the polynomial $P$ in the proof of that theorem by the
coefficient of $x_1^d$ in one chosen generator of degree $d$.
This increases total degree by one and block degrees by at most one.
Now \eqref{par:rough} and the two nonvanishing estimates give the
stated bounds.

At a nonzero evaluation the prediction for $A_j$ with $j\ge2$
follows from the ranks through $U_j$ and vanishing there. Also
$A_1=\mathbb F_q[x_1]/(x_1^d)$ by the extra coefficient. For
$j\ge3$, use the restricted ranks in $j-1$ variables and
Corollary~\ref{par:koszul} to obtain the assertion on multiplication
by $x_j$. At $j=2$, the map by $x_2$ is injective up to target
degree $d-1$ since the source and target are polynomial pieces. It
is surjective from target degree $d$ onward since $A_1$ vanishes
there. The assertion for $A_1$ follows from its monomial basis.
Finally each ratio $\binom{2d}{j-1}/\binom{d}{j-1}$ tends to
$2^{j-1}$, and there are only finitely many ratios to consider.
\end{proof}

The flag describes successive multiplications on successively
smaller algebras. The strong Lefschetz property would instead ask
for powers of one linear form acting on a single algebra. The
argument with the flag imposes no maximal-rank condition on those
higher powers.

\section{A product inequality from marked exponents}\label{grow:chapter}

For the subcritical problem put $n=m+1$ and write
$R=k[x_0,\ldots,x_m]$. The dimension of $R_t$ is denoted by
$N_t=\binom{t+m}{m}$ for $t\ge0$, and we set $R_t=0$, $N_t=0$ for
$t<0$. The field $k$ may have arbitrary characteristic. We state
genericity results over infinite fields. All open conditions on
forms below are conditions on coefficients, and they may first be
tested after extending the field.

We begin with generators $f_1,\ldots,f_r$ of one degree $D$. In
degree $2D$ the map of interest is
\begin{equation}\label{grow:mult}
 R_D^r\longrightarrow R_{2D},\qquad
 (g_1,\ldots,g_r)\longmapsto \sum_{i=1}^r f_i g_i .
\end{equation}
The first unavoidable relations, for independent $f_i$, have one
coefficient $f_j$ in slot $i$ and one coefficient $-f_i$ in slot $j$.
The challenge is to show that there are no more. The number of
generators at which one must expect a change in this argument is
suggested by
\[
 \frac{N_{2D}}{N_D}=\prod_{j=1}^m\frac{2D+j}{D+j}
                  \ \longrightarrow\ 2^m.
\]
For $r<2^m$ the dimension in the target eventually exceeds that in
the source. This dimension comparison alone gives no information on
the excess of the kernel over its unavoidable part.

Our approach is to require a uniform estimate on the image of
\emph{all} enlarged systems of generators. For subspaces $U,V$
of a polynomial ring let $UV$ denote the linear span of the products,
and let $U^2=UU$. A sufficient estimate will be
\begin{equation}\label{grow:target}
           \dim U^2\ \ge\ r\dim U-\binom r2
   \quad\text{for every } U\subseteq R_D
          \text{ containing }f_1,\ldots,f_r .
\end{equation}
It will be important that $U$ can depend on the coefficients of
the $f_i$, even over a function field. To prove the estimate, we first
force a sumset inequality for every enlargement of a finite marked
subset of the exponent lattice. An openness argument then puts
\eqref{grow:target} at the generic point. In the next section we will
apply it to a subspace defined intrinsically by multiplication.

\subsection{A statement with no degree parameter}

For finite subsets $A,B\subset\mathbb Z^m$ let
$A+B=\{a+b:a\in A,\ b\in B\}$. We count distinct sums, irrespective
of order and multiplicity.

\begin{theorem}[Marked exponents]\label{grow:marks}
Let $m\ge1$ and $1\le r<2^m$. There exist distinct points
$p_1,\ldots,p_r\in\mathbb Z_{\ge0}^m$ such that for every finite
$A\subset\mathbb Z^m$ containing all these points,
\begin{equation}\label{grow:add}
                      |A+A|\ge r|A|-\binom r2 .
\end{equation}
One can require that the first $r'$ marks have the analogous
property for every $1\le r'\le r$, with $r'$ in place of $r$.
\end{theorem}

We use the following form of the Freiman--Bilu theorem. For the
precise statement in terms of thickness see
\cite[Theorem~1.9]{GWvH}. See also \cite{GWBilu,GWGT} for the
small-doubling structure theory. Given $m$ and $\epsilon>0$ there
is $M=M(m,\epsilon)$ such that
\[
     |A+A|\le(2^m-\epsilon)|A|
         \quad\Longrightarrow\quad
     A\text{ lies in at most }M\text{ parallel affine hyperplanes}.
\]
Here $A$ is a finite nonempty subset of $\mathbb Z^m$, and the
hyperplanes may be taken in $\mathbb R^m$. We use only
$\epsilon=1$. We may increase $M$ to be an integer at least $2^m$.
The parallelism of the cover matters, since it gives a single space
of differences of dimension less than $m$.

There are two distinct difficulties with applying this result.
The marks themselves could be covered by $M$ parallel hyperplanes,
one through each mark. Also, the directions of the covering
hyperplanes can depend on the enlarged set $A$. We will force
independence for the space of functions preserving additive relations on
the \emph{quotient} by the differences within the hyperplanes.
Although the quotient points need not be known in advance, the list
of possible pair-sum relations on them is finite.

\begin{example}[The obstruction at equality]\label{grow:box}
When $m\ge2$, no finite list of marks can force
\eqref{grow:add} with $r=2^m$. Take a translate of
$\{0,\ldots,L-1\}^m$ containing all the marks, for arbitrarily large
$L$. Its sumset has size $(2L-1)^m$ and
\[
             2^m L^m-(2L-1)^m
               =m(2L)^{m-1}+O_m(L^{m-2}) .
\]
This tends to infinity, whereas the correction in
\eqref{grow:add} is fixed. In dimension one the difference is one,
as expected from the elementary one-dimensional sumset bound.
\end{example}

\subsection{Functions preserving pair sums}

For a finite nonempty set $A$ in a rational vector space define
\[
 \mathcal F(A)=\{f:A\to\mathbb Q:
        f(a)+f(b)=f(c)+f(d)\text{ whenever }a+b=c+d\}.
\]
These are Freiman functions of order two. We allow repetitions in
a relation. Constant functions and restrictions of linear forms
belong to $\mathcal F(A)$. Its dimension can be much larger than
the affine dimension of $A$ plus one.

\begin{lemma}[Dimension bound]\label{grow:dimension}
If $|\!A\!|=a$ and $\dim_{\mathbb Q}\mathcal F(A)=h+1$, then
\[
             |A+A|\ge(h+1)a-\binom{h+1}{2}.
\]
In particular a lower bound $r$ for $\dim_{\mathbb Q}\mathcal F(A)$
implies \eqref{grow:add}.
\end{lemma}
\begin{proof}
Choose a basis $1,\phi_1,\ldots,\phi_h$. The map
$\Phi=(\phi_1,\ldots,\phi_h)$ takes $A$ to an affinely spanning
subset of $\mathbb Q^h$. Every pair-sum equality is preserved.
Conversely the original coordinate functions, taken in any basis
of the finite-dimensional span of $A$, are linear combinations
of the chosen functions. They therefore recover equalities of
two elements or two sums from the image equalities. In particular,
$\Phi$ is injective and $|\Phi(A)+\Phi(A)|=|A+A|$.

For clarity, the geometric estimate in Freiman's dimension lemma
can be seen as follows. The case $h=0$ is immediate. Triangulate
the convex hull of the image in $\mathbb R^h$ using exactly the
image points as the vertex set. Such a triangulation can be
obtained by lifting the points $u$ to heights $\|u\|^2$ and making
a small generic perturbation of these heights. Every lifted point
is exposed from below before perturbation, by the tangent plane
to the paraboloid there. Finiteness lets us preserve these strict
inequalities. The heights can also avoid all affine dependences
of lifted points over minimally dependent projected subsets, so
the projected lower faces are simplices. The lower envelope over
the convex hull gives the required triangulation.

If there is more than one top simplex, their graph of adjacency
across facets is connected. For example, join interior points by a
polygonal path in the interior of the convex hull avoiding faces of
codimension at least two and crossing facets transversely. Starting
with one simplex, traverse a spanning tree of this graph in an order
where every parent precedes its children. Whenever an additional
vertex first occurs it is joined by edges to the $h$ vertices of
a previously seen facet. No two such charges count an edge twice.
Thus there are at least
\[
   \binom{h+1}{2}+h(a-h-1)=ha-\binom{h+1}{2}
\]
edges. The midpoints of distinct edges are distinct, and none is a
vertex, by the intersection property of a triangulation. Doubling
the edge midpoints and the vertices gives distinct elements of
the sumset. This proves the estimate. Finally
$s a-\binom s2$ is nondecreasing for integral $s$ from one to $a$,
by taking successive differences, and $h+1\le a$.
\end{proof}

The proof applies to sets with interior points and collinearities,
since every specified point was retained as a vertex. The only
vector spaces in this estimate are rational or real. The coefficient
field of the forms will enter later.

\subsection{A finite collection of rank requirements}

Write $[b]=\{1,\ldots,b\}$ and use $e_i$ for the coordinate vectors
of $\mathbb Q^b$. Fix $M$ as above. For each $1\le b\le M$ let
$\mathcal L_b$ consist of the rational subspaces of $\mathbb Q^b$
spanned by some subset of
\[
                \{e_i+e_j-e_k-e_l:i,j,k,l\in[b]\}.
\]
Each such space lies in the hyperplane of coordinate sum zero.
There are at most $2^{b^4}$ possible spaces. This coarse estimate
suffices even in the quantitative version below.

For $1\le a\le r$, a map $\tau:[a]\to[b]$ and $L\in\mathcal L_b$,
define
\[
 V(a,\tau,L)=\left\{c\in\mathbb Q^r:\ c_i=0\ (i>a),\
                         \sum_{i=1}^a c_i e_{\tau(i)}\in L\right\}.
\]
The coordinates of $c$ sum to zero automatically. The map $\tau$
need not be injective or surjective. Several marks can lie on the same
hyperplane and some hyperplanes may contain no marks. With a tuple of
points $p=(p_i)$ in $\mathbb Q^m$ associate the linear map
\[
               \pi_p:\mathbb Q^r\to\mathbb Q^m,\qquad
                         c\mapsto\sum_i c_i p_i .
\]
We require simultaneously
\begin{equation}\label{grow:maximal}
       \operatorname{rank}(\pi_p|_V)=\min(m,\dim V)
                  \qquad (V=V(a,\tau,L)).
\end{equation}

\begin{lemma}[Choice of marks]\label{grow:choice}
Distinct nonnegative integral points satisfying
\eqref{grow:maximal} exist. One possible bound on each of their
coordinates is
\[
            C=\binom r2+
                 m\sum_{a=1}^r\sum_{b=1}^M b^a 2^{b^4}.
\]
\end{lemma}
\begin{proof}
Take $mr$ independent entries for the matrix of $\pi_p$. For
each $V$ choose a rational basis. At least one minor of size
$\min(m,\dim V)$ of the restricted matrix gives a polynomial
which is not identically zero. Indeed any linear map on $V$
extends to $\mathbb Q^r$, including one of that rank. Use the
minor one for the zero space. Multiply the chosen minors and
all differences between first coordinates of pairs of marks.
Each factor is a nonzero rational polynomial, and the product
has total degree at most $C$. A polynomial of this degree cannot
vanish throughout $\{0,\ldots,C\}^{mr}$ unless it is zero. This
follows by successive univariate interpolation in the entries.
Taking the matrix from this grid at a nonvanishing point proves
the assertion.
\end{proof}

The estimate on the coordinates is deliberately generous. Its
purpose is to make explicit that the choice depends only on the
thickness bound and the two fixed integers. A large prime divisor
of a nonzero rational minor after clearing denominators presents
no obstacle. We will use the columns of the integral matrix as
exponents, without reducing the rank calculation modulo the
characteristic.

\subsection{Projection and the cost in dimension}

\begin{proof}[Proof of Theorem~\ref{grow:marks}]
Take the tuple of Lemma~\ref{grow:choice}. We prove the assertion
for the full list. For the first $a$ marks the identical argument
uses the spaces $V(a,\tau,L)$ with zero padding in the last $r-a$
coordinates.

If $|A+A|\ge r|A|$, the estimate is immediate. Otherwise use the
Freiman--Bilu theorem to cover $A$ by at most $M$ parallel
hyperplanes. Define $W\subseteq\mathbb Q^m$ to be the rational span
of all differences of pairs of points of $A$ lying on the same
covering hyperplane. If the common direction is given over
$\mathbb R$, the rational rank of a matrix of such differences
still equals its real rank by the minor criterion. Consequently
$w=\dim W<m$.

Let $b_1,\ldots,b_b$ be the distinct images of $A$ in the quotient
$\mathbb Q^m/W$. There are at most $M$ such images. Take
$\tau(i)$ with $p_i+W=b_{\tau(i)}$, and let $L$ be the span of the
vectors $e_i+e_j-e_k-e_l$ from all pair-sum equalities among the
$b_i$. By construction $L$ lies in the kernel of the linear map
$e_i\mapsto b_i$. Hence
\[
                \pi_p(V(r,\tau,L))\ \subseteq\ W.
\]
The left side has dimension $\min(m,\dim V(r,\tau,L))$ and the
right side has dimension $w<m$. It follows that
$\dim V(r,\tau,L)\le w$. This is the step at which the marks
exclude an excess of relations in every possible quotient at once.

Pull the Freiman functions of the quotient set back to $A$. They
form a subspace of $\mathcal F(A)$. Their space of values on the
marks has dimension $r-\dim V(r,\tau,L)$. Indeed the function
space on the quotient set is naturally $(\mathbb Q^b/L)^*$, and
the evaluation on the marks is dual to
\[
     \mathbb Q^r\longrightarrow\mathbb Q^b/L,\qquad
                      e_i\longmapsto e_{\tau(i)}+L .
\]
The kernel is exactly $V(r,\tau,L)$. Thus the pullbacks already
give at least $r-w$ independent functions.

Choose $w$ linear forms on $\mathbb Q^m$ restricting to a basis
of $W^*$. Their restrictions to $A$ are independent modulo all
pullbacks. In fact a linear combination that is a pullback vanishes
on each difference of points within one covering hyperplane.
Those differences span $W$, so all coefficients vanish. We have
obtained at least $r$ independent Freiman functions on $A$. Apply
Lemma~\ref{grow:dimension}.
\end{proof}

For example, if no two points share a covering hyperplane then
$W=0$. All independence comes from the projected relation space.
At the opposite extreme $w=m-1$, a projection onto a line need
only supply $r-m+1$ functions. They are functions preserving
pair sums on a \emph{finite} subset of the line and can have
dimension greater than two. Replacing them by affine functions
on the whole line would lose the argument.

\subsection{From lattice points to all larger spaces}

\begin{theorem}[Growth of products]\label{grow:space}
Fix $m\ge1$ and $r<2^m$ positive. For all sufficiently large $D$
depending only on $m$, a general list of $r$ forms in $R_D$
satisfies \eqref{grow:target}. The estimate holds also after
arbitrary extensions of the coefficient field. One may use the
same bound on $D$ for every characteristic and every such $r$.
\end{theorem}
\begin{proof}
Choose the marks of Theorem~\ref{grow:marks} for the list of
length $2^m-1$ and use its first $r$ members. It suffices for the
moment to take $D$ at least the maximum of their coordinate sums.
Homogenize each marked exponent to obtain the monomial
\[
                  x_0^{D-|p_i|}x_1^{p_{i1}}\cdots x_m^{p_{im}},
               \qquad |p_i|=\sum_{j=1}^m p_{ij}.
\]
Let $U$ contain all these monomials. In a fixed monomial order
the set of leading monomials of nonzero elements of $U$ consists
of the pivot monomials in an echelon basis. In particular it has
size $\dim U$ and contains all the indicated monomials. Drop the
$x_0$ exponent, which is determined by the total degree, and write
$A$ for the resulting exponent set. For each distinct element of
$A+A$ take one product realizing its leading exponent. Products
so chosen are independent, since their leading monomials are
distinct. Thus
\[
             \dim U^2\ge |A+A|\ge r\dim U-\binom r2 .
\]
This is valid for any coefficient field, including any field
extension of the original one.

To pass to general forms let $V=R_D$. For each integer
$0\le a\le\dim V$, consider the locus in
$V^r\times\operatorname{Gr}(a,V)$ of tuples $(f_1,\ldots,f_r,U)$
such that
\[
      f_i\in U\text{ for every }i,\qquad
                  \dim U^2<ra-\binom r2.
\]
It is closed. The first equations set the images in the universal
quotient to zero. The second condition imposes vanishing of minors
of the multiplication map on the tensor square of the universal
subbundle, with the empty locus understood when the bound is
nonpositive. The projection to $V^r$ is closed since the
Grassmannian is projective. Removing the union of the finitely
many such images gives an open containing our tuple of monomials.
The projection excludes any violation over any extension field,
because a point of the incidence variety over that extension would
have image in the excluded locus. This proves all assertions.
\end{proof}

It would generally be incorrect to specialize the forms themselves
to the marked monomials for the calculation of the kernel of
\eqref{grow:mult}. For example the monomials can all be divisible by
a high power of $x_0$ if $D$ is much larger than the coordinate sums.
Two such monomials with a common factor have a relation below
degree $2D$. The property passed to general forms is instead the
bound on products of all containing spaces. It will be applied
only after passing to independent coefficients.

\section{The first Koszul degree by coefficient differentiation}
\label{grow:differentiation}

We now turn a uniform product estimate into the exact dimension of
the kernel of multiplication. There are two uses of the generic
coefficients. First a relation among the generators persists
infinitesimally and forces every coefficient of that relation into a
particular subspace. Then differentiating a representation of an
element of the square of this subspace forces the \emph{representing}
coefficients into the same subspace. The two conclusions together
give an exact numerical expression for the dimension we seek.

\subsection{An identity for generic products}

We give the argument in slightly more generality since its use of
a polynomial ring is limited to the construction of marks. Let $E$
and $B$ be finite-dimensional vector spaces over $k$ with a symmetric
bilinear map $E\times E\to B$, written $(a,b)\mapsto ab$. For
independent parameters $t_{ij}$, $1\le i\le r$, $1\le j\le\dim E$,
take $K=k(t_{ij})$. Extend all spaces to $K$, and for a fixed
$k$-basis $(e_j)$ of $E$ put
\[
            f_i=\sum_j t_{ij}e_j,\qquad
            W=\langle f_1,\ldots,f_r\rangle_K,\qquad
            I=WE_K\subseteq B_K.
\]
Here $E_K=E\otimes_k K$, and similarly for $B$. Products of
subspaces always mean their linear span over the current field.
Define
\begin{equation}\label{grow:enlargement}
                 U=\{a\in E_K:aE_K\subseteq I\}.
\end{equation}
This contains $W$. It is the kernel of the map to
$\operatorname{Hom}_K(E_K,B_K/I)$ induced by the given product.

\begin{lemma}[Two differentiations]\label{grow:twice}
For the generic tuple, the kernel of
$\Phi:E_K^r\to B_K$, $(g_i)\mapsto\sum f_i g_i$ is contained
in $U^r$. Moreover
\[
                     U^2=WU,\qquad
       \dim_K\ker\Phi=r\dim_K U-\dim_K U^2 .
\]
\end{lemma}
\begin{proof}
Given arbitrary $v_1,\ldots,v_r\in E_K$, define a $k$-derivation
$\partial$ of $K$ taking the coefficient $t_{ij}$ to the coefficient
of $e_j$ in $v_i$. Explicitly this is a $K$-linear combination
of the formal partial derivatives with respect to the $t_{ij}$,
extended by the quotient rule. On $E_K,B_K$ differentiate only the
scalar coefficients in a basis over $k$. Since the structure
constants of the product belong to $k$ we have the usual product rule
$\partial(ab)=(\partial a)b+a(\partial b)$. In particular
$\partial f_i=v_i$.

Suppose $\sum f_i g_i=0$. In $B_K$ one has
\[
               \sum_i v_i g_i=-\sum_i f_i\partial g_i\ \in I .
\]
All the $v_i$ are free, so keeping one $v_i$ arbitrary and setting all
the others to zero gives $E_K g_i\subseteq I$. This proves the first
assertion.

For $a,b\in U$, the element $ab$ belongs to $I$. Fix a representation
$ab=\sum f_i g_i$. We obtain
\[
        \sum_i v_i g_i=(\partial a)b+a(\partial b)
                                      -\sum_i f_i\partial g_i .
\]
The first term belongs to $I$ because $b\in U$, and the second
because $a\in U$. The last sum also lies in $I$. With the same freedom
in the $v_i$ as before, each $g_i$ lies in $U$. Thus $U^2\subseteq WU$,
and the reverse containment follows from $W\subseteq U$. The image of
$\Phi|_{U^r}$ is now $U^2$, and its kernel is the whole kernel of
$\Phi$. Rank and nullity give the numerical identity.
\end{proof}

In particular the calculation does not require differentiating an
inclusion of subspaces as if they were constant. The term
$\partial a$ need not lie in $U$, which itself varies with the
coefficients. Nor is there an assumption that a rational map of
parameter spaces is generically separable. The independent coefficient
field is used before any extension to its algebraic closure. In
positive characteristic a derivation taking a parameter to one
would not in general extend to a field containing a $p$th root of
that parameter.

\begin{corollary}[Product test]\label{grow:producttest}
Suppose $r\le\dim E$ and that for one $r$-tuple in $E$, after extending
the base field to an algebraic closure if necessary, every containing
subspace $V$ over that algebraic closure satisfies
\[
                       \dim V^2\ge r\dim V-\binom r2 .
\]
Then at the generic tuple the kernel of $\Phi$ has dimension exactly
$\binom r2$ and consists of the obvious alternating relations. The
same holds on a nonempty open of $r$-tuples.
\end{corollary}
\begin{proof}
The Grassmannian incidence argument of Theorem~\ref{grow:space}
applies verbatim to the fixed bilinear product. Thus the inequality
holds for the particular subspace \eqref{grow:enlargement} over $K$.
Use Lemma~\ref{grow:twice} for the upper bound on the kernel. To see
the lower bound, for an alternating scalar matrix $H=(h_{ij})$
set $g_i=\sum_j h_{ij} f_j$. Symmetry of the product gives
$\sum f_i g_i=0$. Alternating here means $h_{ii}=0$ and
$h_{ji}=-h_{ij}$, including in characteristic two. At an independent
tuple the assignment $H\mapsto(g_i)$ is injective by inspecting each
row. A generic tuple is independent, and so these relations have
dimension $\binom r2$. Both independence and a lower bound on the
rank of $\Phi$ are open conditions.
\end{proof}

\begin{remark}
If the inequality of the corollary holds with a fixed loss $b\ge0$
for every containing subspace at one tuple, the same proof bounds
the excess dimension of the generic kernel by $b$. In the polynomial
case a sufficient condition for this weaker conclusion is the
corresponding marked sumset inequality with loss $b$. This follows
from the leading exponent calculation without changing the choice
of product or of differentiation variables.
\end{remark}

\subsection{Degree twice the input degree}

\begin{theorem}[First Koszul degree]\label{grow:first}
For fixed $m\ge1$ there is an integer $D_*(m)$ such that for every
$D\ge D_*(m)$, every $1\le r<2^m$, and every infinite field $k$,
general degree-$D$ forms in $m+1$ variables have just the
$\binom r2$ independent Koszul relations and their linear combinations
in total degree $2D$. In particular
\begin{equation}\label{grow:degree2}
              \dim(R/(f_1,\ldots,f_r))_{2D}
                 = N_{2D}-rN_D+\binom r2 .
\end{equation}
\end{theorem}
\begin{proof}
In Corollary~\ref{grow:producttest} take $E=R_D$, $B=R_{2D}$,
and the ordinary product. The marked tuple in
Theorem~\ref{grow:space} is independent, so $N_D\ge r$.
The corollary gives the kernel statement and subtracting the
dimension of the image from $N_{2D}$ proves \eqref{grow:degree2}.
For example one can take $D_*(m)$ at least one and equal to the
maximum coordinate sum of the full list of $2^m-1$ marks if that
maximum is positive.
\end{proof}

There is a simple downward argument. We include it since a numerical
formula at degree $2D$ by itself need not explain why a putative
lower-degree relation cannot contribute to the counted kernel.

\begin{lemma}[Excluding earlier relations]\label{grow:lower}
Suppose the $f_i\in R_D$ have exactly the independent alternating
relations in degree $2D$ and that their restrictions to one
hyperplane $H=\{\ell=0\}$ are linearly independent. Then they have
no nonzero relation in total degree less than $2D$.
\end{lemma}
\begin{proof}
If $\sum f_i g_i=0$ has degree $t<2D$, multiply its coefficients
by $\ell^{2D-t}$. Thus
\[
               \ell^{2D-t}g_i=\sum_j h_{ij}f_j
\]
for an alternating matrix of scalars. The left side vanishes on $H$.
Independence on $H$ implies every row of $H'=(h_{ij})$ is zero.
Since $\ell$ is a nonzero divisor, all $g_i$ vanish.
\end{proof}

For $m\ge2$ the required independence on any one fixed hyperplane
holds generically as soon as
\begin{equation}\label{grow:hypdim}
                     \binom{D+m-1}{m-1}\ge r .
\end{equation}
Restriction is surjective and the target has the displayed dimension.
For $m=1$ only $r=1$ is needed. Taking $D_*(m)$ larger if necessary
we obtain simultaneous validity of the Hilbert function predicted
by Fr\"oberg through degree $2D$. Indeed before $2D$ the formula
is $N_t-rN_{t-D}$, and \eqref{grow:degree2} adds the pair term at
$2D$. All these values are dimensions of graded pieces of the same
standard graded quotient. Once one vanishes the subsequent values
in the interval vanish as well, so the positive truncation is respected.

\subsection{An interpretation for squares}

The derivative in Lemma~\ref{grow:twice} was a derivation on the
coefficient field. There is also a geometric differential at an
ordinary tuple of forms. The distinction is significant when the
characteristic is two.

\begin{corollary}[Dimension of sums of squares]\label{grow:secant}
Work over an algebraically closed field of characteristic different
from two. For $D\ge D_*(m)$ and $1\le r<2^m$, the affine closure
of the set of sums of $r$ squares of degree-$D$ forms in $m+1$
variables has dimension
\[
                             rN_D-\binom r2 .
\]
Its projectivization has dimension one less.
\end{corollary}
\begin{proof}
The morphism $\Psi:R_D^r\to R_{2D}$ given by
$\Psi(f_1,\ldots,f_r)=\sum_i f_i^2$ has differential twice
\eqref{grow:mult}. Theorem~\ref{grow:first} supplies a point where
the differential has rank $rN_D-\binom r2$. For the usual lower
bound on dimension one can intersect the nonempty open of such
tuples with the inverse image of the smooth locus of the reduced
image closure. The inverse image is dense open since the image
is dense and the source irreducible. At the resulting point the
differential factors through a tangent space of dimension equal
to the dimension of that closure.

For the other inequality an independent tuple has an orbit in its
fiber under the left action of the orthogonal group on the list of
forms. The orbit of this tuple is isomorphic to the group, since
coordinates in the given independent list recover all matrix entries
linearly. The group has dimension $\binom r2$. For instance the
differential of $M\mapsto M^{\mathsf T}M$ at the identity takes
$A$ to $A+A^{\mathsf T}$ and maps onto the symmetric matrices.
Translation by group elements gives smoothness and the same dimension
at every point of the fiber of the identity. Thus the generic fiber
of $\Psi$ has dimension at least $\binom r2$, proving the upper bound
by the dimension formula. Finally the affine closure is a nonzero cone
since all scalars have square roots.
\end{proof}

The characteristic-zero upper bound on the number of summands needed
to express a general form, at the threshold $2^m$, is part of the
power decomposition theorem of Fr\"oberg, Ottaviani and Shapiro
\cite{FOS}. One must separate the orbit dimension deducted in
Corollary~\ref{grow:secant} from the number of orbits in a fiber.
Even if the generic fiber has just the dimension of one orbit, it
could contain several components of that dimension. Also, the
dimension calculation here uses the differential of an explicit
affine parametrization. It requires no transfer of secant dimensions
through a projection.

\begin{example}
In characteristic two the kernel statement for products remains
valid, but the map $\Psi$ has zero differential. Over an algebraically
closed field the sums of arbitrarily many squares are already single
squares, and their image is the entire linear space spanned by even
monomials of degree $2D$, of dimension $N_D$. The identity
$(f+g)^2=f^2+g^2$ explains this discrepancy. This example illustrates
why the derivative with respect to the independent coefficients of
an equation $\sum f_i g_i=0$ can still be useful when differentiating
the square parametrization gives no rank information.
\end{example}

\section{Passing the first Koszul degree by a linear margin}
\label{grow:transfersection}

A relation in total degree $2D$ has scalar coefficients in front of
the elementary Koszul relations, if the product theorem applies.
To use this at higher degrees it will be necessary to track polynomial
coefficients. We first specify precisely the open condition needed
in each degree.

\subsection{The three relevant terms}

For a tuple $f=(f_i)$ of forms of degrees $d_i$, let
\[
 \begin{aligned}
 K_2(f)_t&=\bigoplus_{1\le i<j\le r}R_{t-d_i-d_j},\\
 K_1(f)_t&=\bigoplus_{1\le i\le r}R_{t-d_i},\qquad
 K_0(f)_t=R_t .
 \end{aligned}
\]
On the first of these spaces extend an array of coefficients
$b_{ij}$ to an alternating matrix by $b_{ji}=-b_{ij}$, $b_{ii}=0$.
With this choice of signs the maps are
\[
 \begin{split}
       \partial_2(b)_i&=\sum_j b_{ij} f_j,\\
       \partial_1(g)&=\sum_i g_i f_i.
 \end{split}
\]
Their composite vanishes. Write $\mathcal E_t(f)$ for the conjunction
\begin{equation}\label{grow:exact}
           \partial_2\text{ is injective},\qquad
                    \ker\partial_1=\operatorname{im}\partial_2
              \quad\text{in degree }t.
\end{equation}
Equivalently every homogeneous relation has one and only one
representation by such an alternating matrix. This condition
is open at fixed degrees. In fact if $b=\dim K_2(f)_t$ and
$a=\dim K_1(f)_t$, impose the two rank bounds
\[
                \operatorname{rank}\partial_2\ge b,\qquad
                \operatorname{rank}\partial_1\ge a-b.
\]
Equality is then forced in both by the vanishing composite.
If the generating degrees are all at least $d$ and $t<3d$,
$K_3(f)_t=0$, so no higher Koszul differential could force
a kernel in $K_2(f)_t$.

\begin{lemma}[A downward test]\label{grow:endpoint}
For $m\ge1$ and arbitrary positive degrees, if $\mathcal E_t(f)$
holds and $\partial_2$ is injective also in degree $t+1$, then
$\mathcal E_{t'}(f)$ holds for $0\le t'\le t$.
\end{lemma}
\begin{proof}
Injectivity descends in degree by multiplication by any nonzero
monomial. Given a relation $g$ in degree $t-1$, choose $b_0,b_1$
with $\partial_2 b_i=x_i g$ in degree $t$ for $i=0,1$.
Then $\partial_2(x_1 b_0-x_0 b_1)=0$. The extra injectivity gives
$x_1 b_0=x_0 b_1$. Since $x_0,x_1$ are coprime and $K_2$ is free,
there is an element $b$ with $b_0=x_0 b$ and $b_1=x_1 b$.
Cancellation in $K_1$ gives $\partial_2 b=g$. Iterate.
\end{proof}

The extra injectivity in this lemma must be checked when using it.
For the main transfer below we will verify all relevant degrees
directly. A useful way to check the extra injectivity, when needed,
is to bound the smallest relation degree of sublists. Each row of a
kernel element of $\partial_2$ is a relation on the forms other than
the form at the row index. In total degree $t$ such a row at $i$
has relation degree $t-d_i$ on the sublist.

\subsection{A finite test for a whole interval}

\begin{theorem}[Power substitution]\label{grow:finite}
Let $m\ge2$, $D\ge2$, and let $k$ be infinite. Suppose
\eqref{grow:hypdim} holds and there are $r$ forms of degree $D$
satisfying $\mathcal E_{2D}$. For every positive integer $q$ and
any prescribed degrees $d_i\ge Dq$, a general tuple of forms of
these degrees satisfies
\[
              \mathcal E_t(f)\qquad(0\le t<(2D+1)q).
\]
The degrees are independent, and $q$ need not be prime to the
characteristic.
\end{theorem}

The source of the strict upper endpoint is easy to describe. The
polynomial ring is free over the subring generated by $q$th powers
of the variables. The degree of the new Koszul coefficient is
$t-2Dq$. Up to the indicated endpoint, this degree is smaller than
$q$, so every residue vector of exponents accounts for at most one
monomial in each coefficient. This separation must hold a second time
after restricting to a hyperplane, because the degrees of individual
forms may be strictly larger than $Dq$.

\begin{proof}
Choose pairwise distinct $a_i\in k$ and put $\ell_i=x_0-a_i x_1$.
Use variables $Y_0,\ldots,Y_m$ for the ring of the degree-$D$
test and choose forms $F_i(Y)$ satisfying $\mathcal E_{2D}$.
By openness we may choose the tuple so that the entire list
$F_1,\ldots,F_r$ restricts independently to every one of the
hyperplanes
\[
                     Y_0=a_i^qY_1\qquad(1\le i\le r).
\]
Indeed each independence condition is nonempty and open by
\eqref{grow:hypdim}. The parameter space is an irreducible affine
space over an infinite field. Even if some of the $a_i^q$ coincide,
we are intersecting just finitely many dense opens. Independence on
one hyperplane also ensures independence of the $F_i$ themselves.
By Lemma~\ref{grow:lower}, the $F_i$ admit no relation in degree
less than $2D$.

Set
\begin{equation}\label{grow:special}
       G_i=F_i(x_0^q,\ldots,x_m^q),\qquad
       e_i=d_i-Dq,\qquad
       f_i=\ell_i^{e_i}G_i .
\end{equation}
This is one special tuple in the prescribed degrees. We show that it
satisfies the desired conditions. The proof will only use division
by $\ell_i$ after proving divisibility.

\smallskip
\noindent\textit{Step 1. Relations on the $G_i$.}
For $u=(u_i)$ a homogeneous relation of degree $t$ on the $G_i$,
write
\[
    u_i=\sum_{0\le\alpha_j<q}x^\alpha
                      u_{i,\alpha}(x_0^q,\ldots,x_m^q).
\]
This is the direct-sum decomposition over
$k[x_0^q,\ldots,x_m^q]$ obtained by Euclidean division of each
monomial exponent by $q$. Coefficients in $k$ are unchanged.
In each nonzero residue component the $u_{i,\alpha}(Y)$ are
homogeneous of degree $(t-|\alpha|)/q-D$ and give a relation
on the $F_i$ of total degree
\[
                             (t-|\alpha|)/q .
\]
If this number is nonintegral all the corresponding coefficients
are zero. For $t<(2D+1)q$ every nonempty component has total
degree at most $2D$. It follows that the only possible nonzero
components have
\[
                      |\alpha|=t-2Dq,\qquad
                      u_{i,\alpha}=\sum_j h_{ij,\alpha} F_j
\]
for a unique alternating matrix of scalars $(h_{ij,\alpha})$.
Collecting components gives
\begin{equation}\label{grow:collect}
                 u_i=\sum_j h_{ij}G_j,\qquad
                 h_{ij}=\sum_\alpha x^\alpha h_{ij,\alpha}.
\end{equation}
Here $h_{ij}$ is homogeneous of degree $t-2Dq<q$. If this degree
is negative, all $u_i$ and $h_{ij}$ are zero. Otherwise every
monomial of this degree has all exponents less than $q$. Thus any
other alternating matrix of the required degree satisfying the
same equations would yield the same scalar matrices after residue
decomposition. This proves uniqueness as a polynomial matrix.

\smallskip
\noindent\textit{Step 2. Low-degree independence after restriction.}
Fix $i$. We claim that if $b_j$ are homogeneous of a common degree
$0\le v<q$ in $R$ and
\[
                        \sum_j b_jG_j=0\pmod{\ell_i},
\]
then $\ell_i$ divides each $b_j$. Indeed on $x_0=a_i x_1$ the
polynomials $G_j$ become the restrictions
$F_j(a_i^qY_1,Y_1,\ldots,Y_m)$ evaluated at
$Y_j=x_j^q$ for $1\le j\le m$. Decompose the restricted $b_j$
by residue classes in $x_1,\ldots,x_m$. Each monomial of degree
$v$ has a distinct residue vector, so in each component we obtain
a relation with scalar coefficients on the restricted $F_j$.
By their independence each scalar vanishes. The kernel of
substitution $x_0=a_i x_1$ is $(\ell_i)$, proving the claim.

The claim iterates. If $\ell_i^e$ divides $\sum_j b_jG_j$, then
$\ell_i^e$ divides every $b_j$. For $e>0$ the previous paragraph
gives a factor $\ell_i$ in every coefficient. Cancel it from
the divisibility and use induction with the new coefficient degree
$v-1$. When that degree is negative all coefficients are already
zero. In particular this argument also applies when $e>v$.

\smallskip
\noindent\textit{Step 3. Returning to the specified degrees.}
Suppose now that $\sum_i g_i f_i=0$ has total degree $t$.
Apply Step 1 to the relation with $u_i=\ell_i^{e_i}g_i$.
The left side of \eqref{grow:collect} is divisible by
$\ell_i^{e_i}$. Step 2 gives $\ell_i^{e_i}\mid h_{ij}$ for
every $j$. Applying this statement at $j$ and using alternation
gives $\ell_j^{e_j}\mid h_{ij}$ for $j\ne i$. Since the linear forms
are pairwise nonassociate, unique factorization gives
\[
                    h_{ij}=\ell_i^{e_i}\ell_j^{e_j}b_{ij}
                    \quad(i\ne j)
\]
with $b_{ij}$ homogeneous of degree $t-d_i-d_j$. Set $b_{ii}=0$.
The matrix $b$ is alternating. Cancelling the row factor now yields
\[
                           g_i=\sum_j b_{ij} f_j .
\]
Uniqueness follows because any such $b$ gives a matrix $h$ in
Step 1 and that matrix is unique. Multiplying and cancelling
the nonzero $\ell_i^{e_i}$ introduces no ambiguity, even when
some $e_i$ are zero. Thus every $g$ in the kernel has a unique
preimage. In particular $g=0$ has only the zero preimage.

\smallskip
\noindent\textit{Step 4. Openness.}
We have proved $\mathcal E_t$ for the single tuple
\eqref{grow:special} simultaneously in all degrees of the interval.
Apply the rank test for \eqref{grow:exact} in each of the finitely
many degrees and intersect the resulting opens. The nonempty
intersection proves the theorem.
\end{proof}

When $d_i=Dq$ for every $i$, Step 1 alone suffices. In this case
the same statement holds without the hyperplane dimension hypothesis
provided the original forms have no lower relations and satisfy
$\mathcal E_{2D}$. For unequal degrees it is important to choose
the factors $\ell_i$ separately. Multiplying every form by the same
positive-degree factor would create relations from which that common
factor can be removed.

\begin{example}[Which corrections survive?]\label{grow:offset}
Take $q=5$ and $t=10D+4$. For degrees
$5D,5D+1,5D+3$ the three possible Koszul coefficients in order
$(1,2),(1,3),(2,3)$ have degrees $3,1,0$. In the relation on
the unmodified $G_i$ the three coefficients all have degree four.
The required factors in them are $\ell_2,\ell_3^3$ and
$\ell_2\ell_3^3$, respectively. If the third offset is increased
to four, the pair $(2,3)$ disappears since its required factor
has degree five. This is exactly the change in the Hilbert function
coming from the loss of one scalar relation for that pair. Of course
the change of the generator degree also affects the first sum of
multiples.
\end{example}

\subsection{Uniform bounds and the Hilbert function}

\begin{theorem}[A linear interval of Koszul relations]\label{grow:margin}
Fix $m\ge2$. There is an integer $D\ge2$ depending only on $m$
with the following property. Take any infinite field, any
$1\le r<2^m$ and any generating degrees $d_i$ with least value
$d\ge6D^2$. Put $\delta_{m+1}=1/(3D)$. A general tuple of those degrees
satisfies \eqref{grow:exact} in every degree $0\le t\le(2+\delta_{m+1})d$,
and its Hilbert function there is
\begin{equation}\label{grow:mainformula}
     N_t-\sum_i N_{t-d_i}+\sum_{i<j} N_{t-d_i-d_j}.
\end{equation}
This agrees with the positive truncation in Fr\"oberg's conjecture.
\end{theorem}
\begin{proof}
Choose $D$ as in Theorem~\ref{grow:first}, large enough for
\eqref{grow:hypdim} at $r=2^m-1$. Both requirements are uniform
in the field and all smaller positive $r$. For $q=\lfloor d/D\rfloor$
we have $d_i\ge Dq$ and
\[
       (2D+1)q>(2+1/D)d-(2D+1)>(2+\delta_{m+1})d .
\]
For the last inequality use $2d/(3D)\ge4D>2D+1$.
Apply Theorem~\ref{grow:finite}. Taking dimensions in the resulting
exact sequence
\[
  0\longrightarrow K_2(f)_t
   \longrightarrow K_1(f)_t
   \longrightarrow R_t
   \longrightarrow (R/(f))_t\longrightarrow 0
\]
gives \eqref{grow:mainformula}. As $t<3d$, this is also the coefficient
before positive truncation. It is nonnegative throughout the interval
and remains zero after any first zero there, by generation in degree
one of the quotient. This proves the truncated assertion.
\end{proof}

The numerical constant $1/(3D)$ is only a convenient way to remove
the floor from the estimate. The following consequence is useful
when a small value of $D$ is available.

\begin{corollary}[Using the full test interval]\label{grow:flexible}
Given the hypotheses of Theorem~\ref{grow:finite}, let $d\ge D$.
For general forms of least degree $d$ its conclusions apply in
every degree up to and including
\[
                  (2D+1)\lfloor d/D\rfloor-1 .
\]
Thus for any fixed $0<\delta<1/D$ the conclusion of
Theorem~\ref{grow:margin} with this $\delta$ holds as soon as
\[
                      d\ge\frac{2D+1}{1/D-\delta}.
\]
For $d$ divisible by $D$ the upper endpoint is $(2+1/D)d-1$.
\end{corollary}
\begin{proof}
Take $q=\lfloor d/D\rfloor$. For the second assertion,
$(2D+1)q>(2+1/D)d-(2D+1)\ge(2+\delta)d$. Since $D\ge2$
the endpoint stays below $3d$.
\end{proof}

For the first Koszul term it is enough to start with one tested
list of maximum desired length. If $\mathcal E_{2D}$ holds for an
independent tuple, a relation on a sublist may be extended by zero
coefficients. In its alternating representation each omitted slot
has a zero row, by independence of the whole tuple. Hence the
corresponding columns are zero too. Restriction gives the unique
representation on the sublist. This observation does not require
simultaneous choices of generic coefficients for infinitely many
degrees. One fixes the initial numerical test and uses a separate
nonempty open in each prescribed degree list.

\subsection{A finite integral criterion}

An alternative to the bound on the size of the marks is to certify a
single ordinary rank condition over all fields by finitely many
integral coefficients. This clarifies exactly what information on an
initial degree is sufficient for the later range.

\begin{proposition}\label{grow:content}
Fix $m,r,D$ satisfying \eqref{grow:hypdim} and $D\ge2$. Form the
matrix of \eqref{grow:mult} with independent coefficient variables
over $\mathbb Z$ in the monomial bases. Put
$L=rN_D-\binom r2$. Let $c$ be the nonnegative gcd of all integer
coefficients of all its minors of size $L$, with value zero if
there is no such nonzero coefficient.
\begin{enumerate}
\item The generic condition $\mathcal E_{2D}$ holds in characteristic
zero exactly when $c>0$. In positive characteristic $p$ it holds
exactly when $p\nmid c$.
\item The value $c=1$ is a sufficient integral test for the entire
range of Corollary~\ref{grow:flexible} over every infinite field and
for all tuple lengths at most $r$.
\item For fixed $m\ge2$, $r<2^m$, testing successive $D$ with
\eqref{grow:hypdim} must eventually give $c=1$.
\end{enumerate}
\end{proposition}
\begin{proof}
A generic tuple of length $r$ is independent by
\eqref{grow:hypdim}, so the rank cannot exceed $L$ there. Some
minor of size $L$ must survive in the polynomial ring over the
prime field for equality to hold. This is exactly the stated
coefficient test, even when some nonzero polynomial would vanish
as a function on the finite prime field. The second assertion follows
by the sublist argument and Theorem~\ref{grow:finite}. For the last
assertion use Theorem~\ref{grow:first} over algebraically closed
fields of every characteristic. For every sufficiently large $D$
the content is positive and no prime divides it.
\end{proof}

The proposition expresses the degree threshold by a terminating
finite criterion. It is not a claim that expanding all these minors
is efficient. In particular the proof of Theorem~\ref{grow:margin}
does not depend on knowing the result of such a test at any proposed
small degree. We give some hand-verifiable small degrees next.

\subsection{Explicit tests on disjoint sets of variables}

Here is a family of tests requiring no large initial degree. There
are two ingredients. The first is the usual multiplication by a
power of a Lefschetz element in a monomial complete intersection,
for which we give the argument in the range used here. The second
treats the six-variable quadratic test even in characteristic two.
In that characteristic we will vary the complete intersection itself.

\begin{lemma}[Adding one generator]\label{grow:one}
In a polynomial ring $B$ let $P_1,\ldots,P_s$ be a regular
sequence of forms of degree $D$. Put $S=B/(P_1,\ldots,P_s)$.
For $H\in B_D$ the tuple $(P_1,\ldots,P_s,H)$ satisfies
$\mathcal E_{2D}$ if and only if multiplication by $H$ gives an
injection
\[
                           S_D\longrightarrow S_{2D}.
\]
\end{lemma}
\begin{proof}
In a relation $\sum_i g_iP_i+hH=0$ of degree $2D$, the class
of $h$ is killed by $H$. Conversely any element of this kernel
lifts to such a relation by the definition of the quotient.
A Koszul relation has $h$ in the span of the $P_i$. Thus
$\mathcal E_{2D}$ implies injectivity. If injectivity holds, write
$h=\sum_i c_iP_i$ with unique scalars $c_i$ by independence of the
regular sequence. The Koszul relations involving $H$ with these
coefficients remove this last slot. The relation left on the $P_i$
is uniquely Koszul by exactness of the Koszul complex on a regular
sequence and the vanishing of its third term in degree $2D$.
This proves the converse.
\end{proof}

\begin{lemma}[Disjoint variables]\label{grow:disjoint}
Partition the variables into nonempty blocks. In each block take
an independent tuple of forms of degree $D$ using only its own
variables, satisfying $\mathcal E_{2D}$ there and admitting no relation
below total degree $2D$. Their concatenation
satisfies $\mathcal E_{2D}$ in the full polynomial ring.
\end{lemma}
\begin{proof}
Give the polynomial ring its multigrading by the total degree in
each block. In the free module of relations give each basis vector
the multidegree of its associated form. A total degree $2D$ relation
splits by multidegree, and only blocks whose degree is at least
$D$ can contribute. If only one such block contributes and has
degree $2D$, its Koszul relations suffice by hypothesis.

If only one block contributes and has degree less than $2D$,
take coefficients of monomials in all other blocks. This gives
relations in the contributing block of total degree less than
$2D$. These are zero by hypothesis.

The last possibility consists of two blocks each of degree $D$.
Write $V_1,V_2$ for their degree-$D$ components and $W_i$ for
the span of the forms in $V_i$. The two sets of contributions
identify injectively with $W_1\otimes V_2$ and $V_1\otimes W_2$.
Their intersection in $V_1\otimes V_2$ is $W_1\otimes W_2$, as
is seen by extending bases. Its tensor product basis gives precisely
the cross relations, one for each pair from different blocks.
The signs in the relations come from taking opposite copies of
the same tensor. This gives a basis in each multidegree and proves
the lemma.
\end{proof}

When the number of variables in $B$ is $s$, the lower-degree
hypothesis in Lemma~\ref{grow:disjoint} is automatic for the
tuple of Lemma~\ref{grow:one} with the indicated injection and
$s(D-1)\ge D$. Indeed $S$ has socle concentrated in degree
$s(D-1)$. To see this, compute $\operatorname{Tor}^B_s(S,k)$
using the regular sequence $P_i$. It is a copy of $k$ in degree
$sD$. Using the Koszul resolution of $k$ on the variables instead
identifies the same space with the socle shifted up in degree by
$s$. Thus a nonzero element of $S_j$ with $j<D$ can be multiplied
by a monomial of degree $D-j$ without becoming zero, choosing
one variable at a time. If $H$ killed this element it would
contradict the injection in degree $D$. The relation argument
in Lemma~\ref{grow:one} now excludes all lower relations.

\begin{lemma}[Power of a linear form]\label{grow:strings}
Suppose $D\ge2$ and $M=s(D-1)\ge3D$. In $s$ variables
$z_1,\ldots,z_s$ the forms
\[
           z_1^D,\ldots,z_s^D,\quad (z_1+\cdots+z_s)^D
\]
satisfy $\mathcal E_{2D}$ and admit no lower relations if
$\operatorname{char} k=0$ or $\operatorname{char} k>M$.
\end{lemma}
\begin{proof}
This is the relevant part of the strong Lefschetz property for
monomial complete intersections, cf.\ \cite{GWStanley,GWCook}.
Take $S=k[z_1,\ldots,z_s]/(z_1^D,\ldots,z_s^D)$ and let $X$
be multiplication by $\sum_i z_i$. On its standard monomial
basis define
\[
              Y z^a=\sum_{i:a_i>0} a_i(D-a_i)z^{a-e_i}.
\]
The commutator $YX-XY$ on $S_j$ equals $(M-2j)$ times the
identity. The different variables commute with one another in
this computation. The contribution for one exponent $a_i$ is
$(a_i+1)(D-a_i-1)-a_i(D-a_i)$, also at both endpoints of the
interval $0\le a_i\le D-1$.

For $v\in P_i=\ker(Y|_{S_i})$ this implies by induction
\[
                    YX^h v=h(M-2i-h+1)X^{h-1}v.
\]
For $j\le D$ we have
$S_j=\bigoplus_{i=0}^j X^{j-i}P_i$. Indeed it holds at $j=0$.
Assuming it at $j-1$, the operator $YX$ acts invertibly on
$S_{j-1}$ since on each summand the displayed scalar with
$h=j-i$ is a product of integers between $1$ and $M$.
Thus $X$ is injective there and $Y$ maps $X S_{j-1}$
isomorphically onto $S_{j-1}$, giving the direct sum with $P_j$.

On each summand of $S_D$ the operator $Y^D X^D$ acts by the product
of the displayed scalars with $D-i+1\le h\le 2D-i$. The smallest
possible second factor for this $i$ is $M-2D-i+1\ge1$.
Again all factors are at most $M$ and positive. Hence $X^D$
is injective on $S_D$. Apply Lemma~\ref{grow:one} and the
socle argument above.
\end{proof}

\begin{lemma}[Seven quadrics in every characteristic]\label{grow:seven}
Over any infinite field there are seven quadrics in six variables
satisfying $\mathcal E_4$ and having no relations below degree four.
\end{lemma}
\begin{proof}
Write the variables as $u_i,v_i$ for $1\le i\le3$, set $A_i=u_i v_i$
and let $H=A_1+A_2+A_3$. Start with the quotient by all six squares
of the variables. The multiplication map by $H$ from degree two to
degree four has a simple decomposition. The twelve squarefree
quadratics meeting two different pairs each multiply to the monomial
obtained by appending the remaining full pair. These images are
distinct. The three other basis monomials $A_i$ map to combinations
of $A_i A_j$. In the basis of the target indexed by the omitted pair,
the resulting three by three matrix has zeros on the diagonal and
ones elsewhere. Its determinant is $2$. This proves the assertion
outside characteristic two, by Lemma~\ref{grow:one}.

In characteristic two the map has rank fourteen with kernel
$kH$. Multiplication by $H$ from degree four to degree six is a
nonzero functional after identifying $A_1 A_2 A_3$ with $1$.
It kills the preceding image since $H^2=0$, so detects its
one-dimensional cokernel. To remove the kernel, keep the squares
of the first four variables and replace the last two equations by
\[
                    u_3^2-\lambda u_1u_2,\qquad
                    v_3^2-\lambda v_1v_2.
\]
For every $\lambda$ these six equations are a regular sequence,
by successive monic division in the new variables. The squarefree
monomials are a basis even over $k[\lambda]$. In the resulting
quotient,
\[
                            H^2=\lambda^2 A_1 A_2 .
\]
Choose a basis of the source starting with $H$, completed by
fourteen vectors independent of $\lambda$ whose images at zero
are independent. In the determinant of multiplication by $H$
factor out $\lambda^2$ from its first column. At zero the remaining
determinant is nonzero, since $A_1A_2$ maps to $A_1A_2A_3$ under
the cokernel functional and the other columns span its kernel.
Consequently a specialization over the infinite field gives an
isomorphism. Lemma~\ref{grow:one} and the same socle argument
finish the proof.
\end{proof}

\begin{corollary}[Explicit ranges]\label{grow:blocks}
Let $n=m+1\ge s$ and $r\le n+\lfloor n/s\rfloor$. Any of the
following choices gives \eqref{grow:mainformula} and
$\mathcal E_t$ for general forms over an infinite field of the
indicated characteristic, of least degree $d\ge D$, in the
indicated range.
\[
 \begin{array}{c|c|c|c}
 s&D&\text{characteristic}&\text{range}\\ \hline
 6&2&\text{any}&0\le t<5\lfloor d/2\rfloor\\
 5&3&0\text{ or }>10&0\le t<7\lfloor d/3\rfloor\\
 4&4&0\text{ or }>12&0\le t<9\lfloor d/4\rfloor
 \end{array}
\]
\end{corollary}
\begin{proof}
Use as many disjoint blocks of size $s$ as possible, applying
Lemma~\ref{grow:seven} in the first row and Lemma~\ref{grow:strings}
in the other two. On leftover variables take just their pure
$D$th powers. Lemma~\ref{grow:disjoint} and passage to sublists
give the initial test. For $n\ge4$ the hyperplane dimension is
at least $\binom n2\ge n+\lfloor n/4\rfloor$.
Apply Corollary~\ref{grow:flexible}.
\end{proof}

For instance, in twelve variables take fourteen forms of the same
even degree $d=2q$. Across all characteristics the last degree
given by the first row is $5q-1$. At that degree the quotient
has dimension
\[
          \binom{5q+10}{11}-14\binom{3q+10}{11}
                          +91\binom{q+10}{11}.
\]
The last term counts the independent Koszul corrections, including
those between the two different six-variable blocks. Their
independence after increasing the degree is exactly the uniqueness
assertion in the power substitution argument.

\section{The critical number of generators}\label{grid:start}

Suppose the number of generators is exactly $2^m$ in $m+1$ variables.
At degree $2d$ the leading terms of the dimensions of the two spaces in
the multiplication map agree. A proof that loses a fixed positive
proportion of either space gives little information here. We will
resolve the comparison to the accuracy of a single degree, by deforming
a special family for which both the missing rows and the missing columns
can be identified.

Throughout these sections on the critical count, write
\[
 R=K[X_0,\ldots,X_m],\quad N_j=\dim R_j,\quad
 G=\{1,-1\}^m,\]
\[
 h_0=\lfloor m/2\rfloor,\quad b=h_0+1=\lceil(m+1)/2\rceil.
\]
We set $R_j=0$ for $j<0$. The signs in $G$ will be distinct in all
characteristics used here. Given a tuple $\mathbf F=(F_\sigma)_{\sigma\in G}$
of degree-$d$ forms, put
\[
 M_T(\mathbf F):\bigoplus_{\sigma\in G}R_{T-d}\longrightarrow R_T,\qquad
             (g_\sigma)\longmapsto\sum_\sigma F_\sigma g_\sigma .
\]
The group structure on the indexing set is useful in the construction.
Generality of the tuple always means generality in the full product
of the spaces of forms.

\begin{theorem}[Critical count]\label{grid:main}
Fix $m\ge4$. There is an integer $d_*(m)$, specified in
\eqref{grid:threshold} below, such that the following holds for every
$d\ge d_*(m)$. Let $K$ be infinite of characteristic zero or of
prime characteristic $p>2d-h_0$. For a general tuple of $2^m$ forms
of degree $d$ the map $M_T$ is injective for $T\le 2d-b$ and
surjective for $T\ge 2d-b+1$. The first zero of the Hilbert function
of $R/(\mathbf F)$ occurs in degree $2d-b+1$. In particular the entire
Hilbert series agrees with Fr\"oberg's prediction.
One may take $d_*(4)=d_*(5)=3$.
\end{theorem}

The assertion for $p>2d$ follows immediately. The slightly weaker
restriction on $p$ in the statement is useful for seeing precisely
which degrees enter the differential argument. No assertion in this
theorem concerns an unbounded sequence of $d$ at fixed positive
characteristic.

\subsection{Why two neighboring degrees matter}

For a fixed integer $h$ and growing $d$ we have
\[
 \frac{N_{2d-h}}{N_{d-h}}=
 \prod_{i=1}^m\frac{2d-h+i}{d-h+i}
 =2^m\left(1+\frac{m(2h-m-1)}{4d}+O_m(d^{-2})\right)
\]
when $h$ is one of $h_0,b$. This follows by expanding each factor
after taking out a $2$. At $h=h_0$ the first correction is negative.
At $h=b$ it is positive for even $m$ and vanishes for odd $m$.
In the latter case it is particularly important to decide whether
the earlier degree already has a zero. We will obtain a strict
dimension comparison from an exact decomposition, without estimating
the second correction.

Only two rank tests are necessary. If a relation occurs at degree
$T$ it gives a relation at any higher degree by multiplying all
coefficients by the same monomial. Thus injectivity at $2d-b$
implies injectivity in every smaller degree. If the image at $T$
is $R_T$, the ideal contains all higher components. Thus surjectivity
at $2d-h_0$ suffices in the other direction. Both conditions are open
on the space of tuples by minors. They can be proved on two different
families. Irreducibility of the parameter space will combine them.

We may pass to an algebraic closure for both rank tests. For example,
a minor that becomes a nonzero polynomial in the coefficient variables
over that closure was already nonzero over $K$. The product of a
nonzero minor for each of the two conditions is again nonzero. Over
an infinite field it cannot vanish on the whole parameter space of
rational tuples. In the proof, generic choices of scalars, forms and
projective directions can therefore be made over an algebraically
closed field. We continue to denote it by $K$.

\subsection{The special point and the rank to be recovered}

A natural special point is given by the $d$th powers of the linear forms
\[
             L_\sigma=X_0+\sigma_1 X_1+\cdots+\sigma_m X_m .
\]
Sign configurations and powers of linear forms figure in the
power decomposition method of Fr\"oberg, Ottaviani and Shapiro
\cite{FOS}. Here the powers give a starting point at which the two
obstructions to maximal rank are quite explicit. We will deform the
generators in directions that need not be tangent to the variety of
powers. Restricting the deformation to powers would require a separate
analysis.

Put $T=2d-h$, $e=d-h$, with $h=b$ or $h=h_0$. In all subsequent
calculations assume $d\ge b$, $p=0$ or $p>2d-h_0$, with $p=0$ denoting
characteristic zero. For convenience we also assume
\begin{equation}\label{grid:nonnegative}
        d-h\ \ge\ \left\lfloor\frac{m-h-1}{2}\right\rfloor
        \quad (h=h_0,b).
\end{equation}
This ensures that all the homogeneous pieces used below have
nonnegative degree. We will include it in the explicit threshold.

Consider the transpose $M_T^*$ at the tuple of powers. Its kernel
consists of polynomials with high-order zeros at every point of the
sign configuration. Its cokernel records the combinations of local
conditions which fail to be independent. To establish injectivity of
$M_T$ we need to fill this cokernel. To establish surjectivity of
$M_T$ we need to remove the kernel. These are opposite requirements
on the same first-order map. It is helpful to keep the directions
of the maps in view:
\[
\begin{array}{c|c|c|c}
 h & \text{goal for }M_T & \text{goal for }M_T^*
      & \ker M_T^*\longrightarrow\operatorname{coker}M_T^*
       \text{ at the powers}\\ \hline
 b   &\text{injective}&\text{surjective}&\text{surjective variation}\\
 h_0 &\text{surjective}&\text{injective}&\text{injective variation}
\end{array}
\]
In the last column the map is induced by perturbing the generators.
A second parameter in that perturbation will separate the differential
orders. After this separation we will first treat the upper row of
the table by an explicit system of one-variable matrices. For the lower
row we will need a uniform argument over every projective direction
in $m$ variables.

\section{Simultaneous jets on the sign configuration}\label{grid:jets}

\subsection{The transpose in local coordinates}

Use dual coordinates $Y_0,\ldots,Y_m$ and pair two forms of the
same degree by applying the first as a constant-coefficient
differential operator to the second:
\[
        \langle X^\gamma,Y^\eta\rangle
                  =\begin{cases}\gamma!&\gamma=\eta,\\0&\gamma\ne\eta.
                    \end{cases}
\]
Here and below the factorial of a multi-index is the product of
factorials of its entries. We use this pairing only up to degree
$2d-h_0$, where it is perfect by hypothesis. A dual form $\Phi$ of
degree $T$ corresponds to the polynomial $f(y)=\Phi(1,y)$ in $m$
affine variables, of total degree at most $T$. The inverse map is
homogenization to degree $T$.

Let $\alpha$ denote an $m$-tuple of nonnegative integers and use
$X'=(X_1,\ldots,X_m)$. A basis of the copy of $R_e$ at $\sigma$ is
\[
                    (X')^\alpha L_\sigma^{\,e-|\alpha|},
                         \qquad |\alpha|\le e.
\]
Indeed $L_\sigma,X_1,\ldots,X_m$ are linear coordinates. The basis
in this summand remains fixed even when the generator at $\sigma$ is
perturbed.

\begin{lemma}\label{grid:jetformula}
The transpose at $\mathbf F^0=(L_\sigma^d)_\sigma$ is, after fixed
isomorphisms of source and target, the simultaneous Taylor map
\[
        f\ \longmapsto\
          \big(f(\sigma+v)\bmod (v_1,\ldots,v_m)^{e+1}\big)_{\sigma\in G}.
\]
More generally if $Q\in K[X']$ is homogeneous of degree $k\le d$
and the generator in that summand is replaced by $L_\sigma^{d-k}Q$,
the output coefficient at $v^\alpha$ under the same isomorphisms is
\begin{equation}\label{grid:jetcoef}
  \frac{(T-|\alpha|-k)!}{(T-|\alpha|)!}\,
  \frac{\partial_y^\alpha Q(\partial_y)f(\sigma)}{\alpha!}.
\end{equation}
\end{lemma}
\begin{proof}
For a homogeneous polynomial $\Psi$ of degree $a$ in the $Y$'s,
\[
              L_\sigma(\partial_Y)^a\Psi=a!\,\Psi(1,\sigma).
\]
This is the multinomial formula on each monomial. Apply it to
$\partial_{Y'}^\alpha Q(\partial_{Y'})\Phi$, whose degree is
$T-|\alpha|-k$. The result is the unnormalized pairing with the
chosen basis vector times the new generator. Dehomogenization commutes
with differentiation in $Y'$. Divide the coordinate of the target
by $(T-|\alpha|)!\,\alpha!$, a factor fixed independently of $k,Q$.
This gives \eqref{grid:jetcoef}. For $k=0$ and $Q=1$ it is the Taylor
coefficient as claimed.
\end{proof}

The factorial quotient in \eqref{grid:jetcoef} varies with the output
order. In particular it cannot be discarded as one scalar depending
only on $Q$. This dependence will factor into a row and a column
factor after passing to the leading orders.

\subsection{Parity and the Fourier basis}

At each sign point use parameters
\[
             u_i=y_i^2-1=2\sigma_i v_i+v_i^2,\qquad y_i=\sigma_i+v_i.
\]
In the truncated Taylor ring this is a change of coordinates.
Indeed $y_i=\sigma_i(1+u_i)^{1/2}$, with the series having constant
sign $\sigma_i$. The formal square root of $1+u_i$ exists uniquely
with constant term one by successively solving for each coefficient,
at each stage dividing by two. We only need it modulo terms of degree
greater than $e$. Both this substitution and its inverse preserve
the filtration by order of vanishing.

For $S\subseteq[m]=\{1,\ldots,m\}$ put
\[
      y^S=\prod_{i\in S}y_i,\qquad
      \chi_S(\sigma)=\prod_{i\in S}\sigma_i,\qquad
      D_S(u)=\prod_{i\in S}(1+u_i)^{1/2}.
\]
Empty products are one. Every polynomial of degree at most $T$ has
a unique expansion
\begin{equation}\label{grid:parity}
             f(y)=\sum_{S\subseteq[m]} y^S f_S(u),\qquad
             \deg f_S\le e+\left\lfloor\frac{h-|S|}{2}\right\rfloor .
\end{equation}
A negative degree bound denotes the zero space. To see this, first
separate monomials by the parity of their exponents, writing each as
$y^S$ times a monomial in the squares. Replacing the squares by $1+u_i$
preserves the filtration by total degree in the squares and has an
inverse. The relevant upper bound is $\lfloor (T-|S|)/2\rfloor$, which
has the displayed form because $T=2e+h$.

For a family $q_\sigma(u)$ of jets apply the Fourier transform
\[
                 \widehat q_J(u)=2^{-m}\sum_{\sigma\in G}
                                      \chi_J(\sigma)q_\sigma(u).
\]
The inverse is $q_\sigma=\sum_J\chi_J(\sigma)\widehat q_J$, by the
orthogonality identity for the signs. In these coordinates the jets
of \eqref{grid:parity} have component $\widehat q_J=D_J f_J$ modulo
degree $e+1$. Divide that component by $D_J$, which is a unit in the
jet ring. Thus the entire transpose at the special point is a sum of
truncation maps. This last division takes place in the target only.
In particular it makes the image an explicit coordinate subspace,
which is important when perturbing the generators.

Let $P_i=K[u_1,\ldots,u_m]_i$ be the homogeneous degree $i$ forms and
$P_{\le j}=\bigoplus_{i=0}^j P_i$. Introduce the two sets of labels
\begin{align}
 \mathcal A_h&=\{(S,l): S\subseteq[m],\ l\ge1,\ |S|\le h-2l\},
                                                   \label{grid:A}\\
 \mathcal B_h&=\{(J,c): J\subseteq[m],\ c\ge0,\ |J|\ge h+1+2c\}.
                                                   \label{grid:B}
\end{align}
Here $l,c$ are integers. The notation $l$ records excess degree and
$c$ records the distance below the last target degree.

\begin{proposition}\label{grid:kc}
In the coordinates above, $M_T(\mathbf F^0)^*$ has kernel and
cokernel
\begin{equation}\label{grid:spaces}
    \mathcal K_h=\bigoplus_{(S,l)\in\mathcal A_h}P_{e+l},\qquad
    \mathcal C_h=\bigoplus_{(J,c)\in\mathcal B_h}P_{e-c}.
\end{equation}
In particular
\[
              N_T-2^mN_e=\dim\mathcal K_h-\dim\mathcal C_h .
\]
\end{proposition}
\begin{proof}
For $S$ fixed, truncate the polynomial space of maximum degree
$e+\lfloor(h-|S|)/2\rfloor$ to $P_{\le e}$. A term of degree $e+l$
in the kernel occurs exactly for $l\ge1$ and $2l\le h-|S|$.
For $J$ fixed a term of degree $e-c$ in the target is missing
precisely when
\[
        -c>\lfloor(h-|J|)/2\rfloor,
       \quad\text{equivalently}\quad |J|\ge h+1+2c.
\]
The maximum possible $c$ is $\lfloor(m-h-1)/2\rfloor$, which is at
most $e$ by \eqref{grid:nonnegative}. This proves both identifications.
Subtract kernel and cokernel dimensions to get the dimension identity.
\end{proof}

\begin{example}\label{grid:examplespaces}
For $m=4$ the degree of the last desired injection is $2d-3$.
Here $h=3$, and the kernel labels consist of the five subsets of
size at most one, each with $l=1$. The only cokernel label is
$([4],0)$. Passing to $2d-2$ gives $h=2$. Now the empty set with
$l=1$ is the only kernel label, and there are five cokernel labels,
with $|J|\ge3$ and $c=0$. Thus the two problems after taking first
variations amount to maps of the shapes
\[
          (P_{d-2})^5\longrightarrow P_{d-3},
              \qquad P_{d-1}\longrightarrow (P_{d-2})^5 .
\]
The spaces here are in four $u$ variables even though the original
forms are in five $X$ variables.

For $m=5$ the tested degrees are still $2d-3$ and $2d-2$.
At the former the two label sets each have six members. The
dimension difference comes entirely from the difference between
$P_{d-2}$ and $P_{d-3}$. At the latter there is one kernel label
and there are sixteen cokernel labels with $c=0$ and one with $c=1$.
The last row calls for second derivatives. The appearance of several
orders cannot generally be handled by treating all entries as
independent linear forms.
\end{example}

\section{Separating the orders of the first variation}\label{grid:variation}

\subsection{A minor under a pencil}

We record two elementary facts concerning rank. Both apply over an
extension of the original field, for instance a rational function
field. No lifting of a basis over a nonreduced ring is needed.

\begin{lemma}\label{grid:pencil}
Let $A,B:V\to W$ be linear maps between finite dimensional spaces
over a field $k$. Let $\overline B:\ker A\to W/\operatorname{im}A$
be induced by $B$. For an indeterminate $t$,
\[
           \operatorname{rank}_{k(t)}(A+tB)
                \ \ge\ \operatorname{rank}A+\operatorname{rank}\overline B.
\]
In particular, if $\overline B$ is onto or injective then $A+tB$ has
the corresponding property over $k(t)$.
\end{lemma}
\begin{proof}
Choose bases in which $A$ has an identity block of size $a$ followed
by zeros. In the bottom right block of $B$ choose a nonsingular minor
of size $s=\operatorname{rank}\overline B$. Adjoin its rows and
columns to the identity block. The selected determinant of $A+tB$
is divisible by $t^s$ by the last $s$ rows. After removing this power
and setting $t=0$, the top blocks become $I_a,0$ and the bottom
right block is the selected minor. Its nonzero determinant proves
the estimate. The two consequences follow by counting dimensions.
\end{proof}

The second fact concerns a matrix $B(z)$ depending on a separate
indeterminate $z$. Suppose that after multiplying its rows and
columns by nonzero rational functions the entries are regular at zero.
The rank over $k(z)$ is at least the rank of the resulting matrix
at zero. This follows by choosing a minor nonzero at zero and undoing
the scalings. In our application it is the matrix of $\overline B(z)$
to which this fact will be applied. Scaling the whole original pencil
instead would alter the comparison of the unperturbed and perturbed
blocks.

\subsection{A family of deformations}

Put $k_*=\lfloor(m-1)/2\rfloor$. Equations \eqref{grid:A}
and \eqref{grid:B} imply
\[
              1\le l+c\le
                \lfloor h/2\rfloor+\lfloor(m-h-1)/2\rfloor
                         \le k_*.
\]
As $d\ge b$, all the following forms have nonnegative exponents.
For each $\sigma\in G$ and $1\le k\le k_*$ choose a homogeneous
$Q_{\sigma,k}(X')$ of degree $k$, independently, and consider
\begin{equation}\label{grid:perturb}
        F_\sigma(t,z)=L_\sigma^d+
                  t\sum_{k=1}^{k_*} z^k L_\sigma^{d-k}Q_{\sigma,k}(X').
\end{equation}
We work over $K(z)$ when applying Lemma~\ref{grid:pencil} to the
transpose. Thus the coefficient of $t$ defines a map
\[
                    B_h(z):\mathcal K_h\longrightarrow\mathcal C_h
\]
with polynomial entries in $z$. The coordinate choices of the jet
calculation are kept fixed. The reason for the inner variable $z$
is that the lowest order that can appear in a block depends on both
its labels.

For a homogeneous form $H(\xi)$ in $m$ formal variables
$\xi=(\xi_1,\ldots,\xi_m)$ write $H(\partial_u)$ for the corresponding
constant-coefficient differential operator. Define
\begin{equation}\label{grid:FourierQ}
      H_{A,k}(\xi)=2^{-m}\sum_{\sigma\in G}
                \chi_A(\sigma)\,
                Q_{\sigma,k}(2\sigma_1\xi_1,\ldots,2\sigma_m\xi_m).
\end{equation}
The $H_{A,k}$ can be assigned arbitrarily and independently. For fixed
$k$ the substitution in each summand is a linear automorphism of the
space of forms, and the subsequent Fourier transform in $\sigma$ is
invertible. This independence is indexed by \emph{pairs} $(A,k)$.
Entries with the same pair in the following matrix must be the same
operator.

\begin{proposition}[First variation]\label{grid:var}
The block of $B_h(z)$ from $(S,l)$ to $(J,c)$ is divisible by
$z^{l+c}$, and its coefficient of $z^{l+c}$ is
\begin{equation}\label{grid:lead}
             \frac{(d-l)!}{(d+c)!}\,
              H_{J\triangle S,l+c}(\partial_u)
                : P_{e+l}\longrightarrow P_{e-c},
\end{equation}
where $\triangle$ is symmetric difference. Consequently the rank of
$B_h(z)$ over $K(z)$ is bounded below by the rank of the block matrix
\begin{equation}\label{grid:operator}
    \mathcal D_h(H)=
    \left(H_{J\triangle S,l+c}(\partial_u)\right)_{
                (J,c)\in\mathcal B_h,\ (S,l)\in\mathcal A_h}.
\end{equation}
\end{proposition}

\begin{proof}
Fix a kernel input represented by $f(y)=y^S P(u)$, $P\in P_{e+l}$.
At $\sigma$ write $y=\sigma+v$. Its Taylor expansion starts in order
$e+l$ with the term
\[
                 \chi_S(\sigma) P(2\sigma_1 v_1,\ldots,2\sigma_m v_m).
\]
This follows by taking the constant term of $y^S$ and the linear part of
every $u_i$. Any use of a higher term increases the order by at least
one.

In \eqref{grid:jetcoef}, set $j=e-c$. For a contribution of order $a$
with $a\le j$, the derivative order is $a+k$. For $k<l+c$ we have
$a+k<e+l$ throughout this range. All these coefficients are therefore
zero in every sign component. Replacing $v$ by a series in $u$ with
zero constant term, Fourier transforming and dividing by $D_J$ cannot
create coefficients in orders $\le j$ from orders $>j$. This proves
the divisibility.

At $k=l+c$, only $a=j$ can contribute to the specified order and
only the displayed initial part of $f$ is used. On all Taylor
coefficients at order $j$ the factorial quotient is the same:
\[
         \frac{(T-j-k)!}{(T-j)!}
                   =\frac{(d-l)!}{(d+c)!}.
\]
In particular, \emph{after} restricting to this order, it is possible
to take it out of the Taylor polynomial. The rest of the degree-$j$
polynomial in $v$ is
\[
       Q_{\sigma,k}(\partial_v)
       \big(\chi_S(\sigma)P(2\sigma_1 v_1,\ldots,2\sigma_m v_m)\big).
\]
The factor $1/\alpha!$ in \eqref{grid:jetcoef} has been used in
assembling this polynomial. There is no further coefficient conversion
at this step. Substituting the linear part $v_i=u_i/(2\sigma_i)$ of
the inverse coordinate change gives
\[
       \chi_S(\sigma)Q_{\sigma,k}
               (2\sigma_1\partial_{u_1},\ldots,2\sigma_m\partial_{u_m})P(u).
\]
All nonlinear terms contribute only to higher orders. Division by
$D_J$ after Fourier transformation also uses just its constant
coefficient, since all lower orders are zero. Finally,
$\chi_J\chi_S=\chi_{J\triangle S}$, giving \eqref{grid:lead}.

Divide every column in block $(S,l)$ by $z^l(d-l)!$ and multiply
every row in block $(J,c)$ by $(d+c)!/z^c$. These operations preserve
rank over $K(z)$. The divisibility just proved gives a matrix regular at
zero whose value there is precisely \eqref{grid:operator}. Here $d-l$
is nonnegative and $d+c\le d+e=T$ by \eqref{grid:nonnegative}. Thus all
the factorials used are units. The observation after
Lemma~\ref{grid:pencil} proves the rank assertion.
\end{proof}

\begin{corollary}\label{grid:reduction}
For $h=b$ it suffices to produce $H$ making $\mathcal D_h(H)$
surjective. For $h=h_0$ it suffices to produce $H$ making
$\mathcal D_h(H)$ injective.
\end{corollary}
\begin{proof}
Choose the preimages in \eqref{grid:FourierQ} and use
Proposition~\ref{grid:var}. With $A=M_T(\mathbf F^0)^*$ in
Lemma~\ref{grid:pencil}, the induced map of that lemma is $B_h(z)$.
Thus a maximal minor of $M_T(\mathbf F(t,z))^*$ is a nonzero
polynomial in $t,z$. The same minor in the coefficient variables of
the original tuple cannot be identically zero. Transposition reverses
injectivity and surjectivity.
\end{proof}

\subsection{The earlier degree by complementary characters}

Let $h=b$. We first choose a highly restricted family of symbols,
\[
                  H_{[m],k}=a_k\xi_1^k,\qquad
                  H_{A,k}=0\quad (A\ne[m]).
\]
Thus only the blocks between $S$ and $J=[m]\setminus S$ may be
nonzero. For $s=|S|$ let
\[
       a(s)=\max\{0,\lfloor(h-s)/2\rfloor\},\qquad
       b(s)=\max\{0,\lfloor(m+1-h-s)/2\rfloor\}.
\]
The column labels above $S$ have $1\le l\le a(s)$, while the row
labels above its complement have $0\le c<b(s)$. The latter count
follows by solving $m-s\ge h+1+2c$. Because $2b\ge m+1$,
$a(s)\ge b(s)$ for every $s$.

\begin{proposition}\label{grid:earlier}
With $h=b$ the choice above gives a surjective map
$\mathcal D_b(H)$ for suitable scalars $a_k$. Moreover
$N_{2d-b}>2^mN_{d-b}$.
\end{proposition}
\begin{proof}
Use bases of divided monomials $u^\gamma/\gamma!$ in the $P_i$,
which are legitimate since $i\le T$. Differentiation in $u_1$ shifts
the first exponent by one or gives zero. For each $S$ fix a
multi-index $\gamma'$ of exponents on $u_2,\ldots,u_m$. The output
monomial with these exponents exists for
\[
          0\le c<b(s),\qquad c\le e-|\gamma'|.
\]
If this range is nonempty, every $1\le l\le a(s)$ gives an input
monomial with those exponents. For every such pair, differentiating
$l+c$ times leaves first exponent $e-c-|\gamma'|\ge0$. The resulting
scalar matrix has $(c,l)$ entry $a_{l+c}$, on an initial segment of
the indicated rows.

If the number of rows is $v>0$, the first $v$ columns give a square
minor with determinant a nonzero polynomial. Setting $a_v=1$ and
all other scalars zero turns it into an antidiagonal permutation
matrix. This proves nonvanishing over every characteristic in question.
There are only finitely many possible positive row counts. Their
determinant polynomials have nonzero product, so a single choice of
the $a_k$ works for all $S,\gamma'$. Since these blocks exhaust the
rows, the operator is surjective.

For the strict comparison, pair each row summand $P_{e-c}$ over the
complement of $S$ with $P_{e+c+1}$ over $S$. This uses distinct
columns because $a(s)\ge b(s)$. Each column summand has strictly
larger dimension than its paired row, since the $P_i$ are spaces
in $m\ge 2$ variables. The empty $S$ supplies at least the row $c=0$
for $m\ge4$. Extra column summands can only increase the difference.
Apply Proposition~\ref{grid:kc}.
\end{proof}

For $h=h_0$ the same scalar strategy need not give an injection.
Even if each column label is matched to a row label, differentiation
in one variable kills the forms in the remaining variables. The next
argument varies the symbols in all directions and takes account of
the repeated entries of \eqref{grid:operator}.

\section{Symbols of full rank at every projective direction}\label{grid:symbols}

We now fix $h=h_0$ and abbreviate $\mathcal A_h,\mathcal B_h$ by
$\mathcal A,\mathcal B$. Put $a=|\mathcal A|$, $q=|\mathcal B|$.
Here $a\ge1$ since $h\ge2$. We distinguish two matrices of the
same shape. The first is the scalar matrix
\begin{equation}\label{grid:scalar}
          D(x)_{(J,c),(S,l)}=x_{J\triangle S,l+c}
\end{equation}
with one variable $x_{A,k}$ for each $A\subseteq[m]$, $1\le k\le k_*$.
The second is the matrix of forms
\[
          D(H)(\xi)_{(J,c),(S,l)}
                    =H_{J\triangle S,l+c}(\xi).
\]
Both have $q$ rows and $a$ columns. The scalar matrix controls the
codimension of the bad choices of forms at one point. To get a
single choice of forms for all points we need codimension strictly
larger than the dimension $m-1$ of the projective space of directions.

\subsection{How many equations does one dependence impose?}

The entries of $D(x)$ are repeated whenever the two indices
$J\triangle S$ and $l+c$ agree. Consequently the number of equations
on the $x_{A,k}$ imposed by a column dependence need not be the
number $q$ of rows. We compute that number exactly in terms of a
support on the sign cube.

Regard a vector $\alpha=(\alpha_{S,l})$ of column coefficients as
the family of polynomials
\begin{equation}\label{grid:alpha}
      A_\sigma(w)=\sum_{(S,l)\in\mathcal A}
                      \alpha_{S,l}\chi_S(\sigma) w^l,\qquad \sigma\in G .
\end{equation}
Use a new formal variable $w$. By Fourier inversion one recovers the
coefficients $\alpha$ uniquely from this family. Put
\[
       U(\alpha)=\{\sigma\in G:A_\sigma(w)\ne0\ \text{in }K[w]\}.
\]
The condition is that the polynomial be nonzero, irrespective of
its values at particular arguments. For $U\subseteq G$ and $j\in
\mathbb Z$ let
\[
         w_j(U)=\dim_K\operatorname{span}\{\chi_S|_U:|S|\le j\}.
\]
We have $w_j(U)=0$ for $j<0$ and $w_j(U)=|U|$ for $j\ge m$.
This is the dimension of all evaluations on $U$ of polynomials of
degree at most $j$, since each square of a sign coordinate is one.

\begin{lemma}\label{grid:characters}
For $j\in\mathbb Z$ the space of functions in the span of the
$\chi_S$ with $|S|\le j$ on the whole cube that are supported
on $U$ has dimension
\[
                            |U|-w_{m-1-j}(U).
\]
\end{lemma}
\begin{proof}
Start with a function on $U$ and extend it by zero. Its expansion
has no terms of degree greater than $j$ precisely when its scalar
products with all characters of weight greater than $j$ vanish.
These are linear equations on the $|U|$ coordinates with coefficient
vectors given by the restricted characters of those weights.
Multiplying all the vectors pointwise by $\chi_{[m]}|_U$ is invertible
and takes them to the restrictions of characters of weight at most
$m-1-j$. This computes the rank of the equations. The argument does
not require that the restricted characters be orthogonal on $U$.
\end{proof}

Let $v(U)$ denote the dimension of the linear space of column vectors
$\alpha$ with $U(\alpha)\subseteq U$. In \eqref{grid:alpha} the
coefficient of $w^l$ is a character combination of weight at most
$h-2l$. Conditions on different $l$ are independent. Therefore
\begin{equation}\label{grid:v}
                 v(U)=\sum_{l\ge1}\big(|U|-w_{m-1-h+2l}(U)\big).
\end{equation}
All but finitely many summands are zero. If the stratum with support
exactly $U$ is nonempty then it is open in this linear space. Indeed
each required nonzero polynomial condition is the complement of a
linear subspace.

\begin{lemma}[Rank at fixed support]\label{grid:rows}
For a fixed nonzero column vector $\alpha$ with $U(\alpha)=U$, the
equations $D(x)\alpha=0$ on the scalar parameters have rank
\begin{equation}\label{grid:r}
                        r(U)=\sum_{c\ge0} w_{m-h-1-2c}(U).
\end{equation}
\end{lemma}
\begin{proof}
A linear dependence of the equations has row coefficients
$\beta_{J,c}$. It means that
\[
     \sum_{\substack{(S,l)\in\mathcal A,\ (J,c)\in\mathcal B\\
                     J\triangle S=A,\ l+c=k}}
                         \beta_{J,c}\alpha_{S,l}=0
\]
for every $A,k$, by independence of the scalar parameters. Introduce
\[
          B_\sigma(w)=\sum_{(J,c)\in\mathcal B}
                                \beta_{J,c}\chi_J(\sigma)w^c.
\]
Multiplication of the two sign polynomials gives the left sides
above as coefficients of $\chi_A(\sigma)w^k$. Every occurring $k$
belongs to $[1,k_*]$, and all subsets $A$ are allowed as parameters.
By Fourier inversion the equations for a row dependence are therefore
equivalent to
\[
                A_\sigma(w)B_\sigma(w)=0
                         \quad\text{in }K[w]\text{ for every }\sigma .
\]
For each $\sigma$ in $U$ we can cancel the nonzero $A_\sigma$ in
this integral domain. Outside $U$ there is no constraint at all.

It follows that the row dependences are precisely the kernel of the
restriction map $\beta\mapsto(B_\sigma(w))_{\sigma\in U}$. The rank
of this restriction map is the rank of the original list of equations.
At each $c$ we restrict the span of characters of weight at least
$h+1+2c$, which multiplication by $\chi_{[m]}$ identifies with the
span of weights at most $m-h-1-2c$. Summing their ranks gives
\eqref{grid:r}.
\end{proof}

One can see the reason for the variable $w$ here. A dependence could
mix blocks with several $l$'s and several $c$'s, and the parameters
combine precisely at the same total $l+c$. Treating those sums as
separate parameters would discard the corresponding cancellations.
Fourier inversion diagonalizes symmetric difference, while the ordinary
polynomial product retains every collision of the total orders.

\subsection{A uniform excess from a downset}

We need a lower bound for $r(U)-v(U)$ for the supports which can
actually occur. The dimensions $w_j(U)$ may depend on the field and
the shape of $U$. A property independent of both is enough.

\begin{lemma}\label{grid:downset}
There is a family $\mathcal D$ of subsets of $[m]$ closed under taking
subsets such that $|\mathcal D|=|U|$ and
\[
                  w_j(U)=|\{S\in\mathcal D: |S|\le j\}|
                       \quad\text{for all }j.
\]
\end{lemma}
\begin{proof}
Order all monomials in $m$ variables by a degree-compatible monomial
order, for example graded lexicographic order. Retain a monomial
when its restriction to $U$ does not lie in the span of the earlier
ones. The dimension of the span at each degree threshold is then
the number retained by that threshold. If a monomial is rejected,
its restriction is a linear combination of restrictions of strictly
earlier monomials. Multiplication by any monomial gives such a
combination for the product, since the order is multiplicative.
Consequently every multiple of a rejected monomial is rejected.
Every square of an individual variable has the same restriction as
the constant one. Thus all retained monomials are squarefree and
give a downset $\mathcal D$. The full character basis restricts to
a spanning set of functions on $U$, proving the total count.
\end{proof}

For $0\le j\le m$ write $n_j=|\{S\in\mathcal D:|S|=j\}|$. Counting
pairs $A\subset B$ of successive sizes in the downset yields
\[
           (j+1)n_{j+1}\le(m-j)n_j\qquad(0\le j<m).
\]
Indeed every $B$ of size $j+1$ has all $j+1$ possible predecessors
present. Each $A$ of size $j$ has at most $m-j$ possible successors.
Hence $n_j/\binom mj$ is nonincreasing. For $j\le m/2$ this gives
$n_{m-j}\le n_j$, since the denominators coincide. These are
integer counting inequalities even when $K$ has positive characteristic.

\begin{proposition}\label{grid:excess}
If $v(U)>0$, then
\[
              r(U)-v(U)\ \ge\ \binom{m-h+2}{3}\ \ge\ m-1.
\]
\end{proposition}
\begin{proof}
Pair the summand with index $l=c+1$ in \eqref{grid:v} with the
summand of index $c$ in \eqref{grid:r}. By Lemma~\ref{grid:downset}
the former is
\[
              \sum_{j\ge m-h+2+2c} n_j .
\]
Reflecting the levels about $m/2$ and applying the preceding count
bounds this by $\sum_{j\le h-2-2c}n_j$. If the upper limit is
negative the two sums are both zero. The latter summand of the
pair is $\sum_{j\le m-h-1-2c} n_j$. Since $m\ge2h$, its upper
limit exceeds the reflected upper limit by at least one. In
particular the total excess includes at least $n_{m-h-1}$ from
$c=0$.

Since $v(U)>0$, some member of $\mathcal D$ has size at least
$m-h+2$. Its subsets give
\[
              n_{m-h-1}\ \ge\
              \binom{m-h+2}{m-h-1}=\binom{m-h+2}{3}.
\]
Writing $u=m-h=\lceil m/2\rceil$, we have $u\ge2$ and
$\binom{u+2}{3}\ge2u$ by $(u+1)(u+2)\ge12$. This is even
at least $m$, proving the claimed estimate with room to spare.
\end{proof}

\begin{example}
For $m=6$ we have $h=3$ and the only allowed $l$ is one, with
$|S|\le1$. A nonzero coefficient function $A_\sigma(w)/w$ can
vanish on a large part of the cube. For instance $1+\sigma_1$ is
supported on the half with $\sigma_1=1$. On this half the unforced
five coordinates form a full cube. Thus $w_2=1+5+10=16$,
$w_0=1$, $w_4=31$ and $w_6=32$. The two relevant numbers are
$r(U)=w_2+w_0=17$ and $v(U)=32-w_4=1$. On the full cube they would
be $r(G)=23$ and $v(G)=7$. In this example both differences are
sixteen, even though counting all twenty-three equations independently
at the half-cube support would overstate the rank by six.
\end{example}

\subsection{Avoiding all projective directions simultaneously}

\begin{theorem}\label{grid:fullsymbol}
There is a nonempty Zariski open set of tuples of homogeneous forms
$(H_{A,k})$ for which $D(H)(\xi)$ has rank $a$ at every nonzero
geometric point $\xi$ of affine $m$-space.
\end{theorem}
\begin{proof}
First work with \eqref{grid:scalar}, with scalar parameter space of
dimension $D=2^m k_*$. A nonzero column dependence can be considered
up to overall scalar. Stratify its projective space by the finitely
many exact supports $U$. For a nonempty stratum the dimension is
$v(U)-1$, and Lemma~\ref{grid:rows} gives the same rank $r(U)$
at every point of that stratum. Hence the incidence of scalar
parameters and projective dependences on it has dimension at most
\[
                 D-r(U)+v(U)-1\le D-m.
\]
For instance this estimate follows by covering the stratum by open
sets on which a specified maximal nonzero minor of the equations in
$x$ is invertible, and solving for the corresponding $r(U)$ parameters.
Taking the union over the supports and projecting proves that the
rank-deficient scalar matrices form a subset of codimension at least
$m$ in the space of scalar parameters.

Let $\mathcal H$ be the affine space of all tuples of forms used in
\eqref{grid:FourierQ}. At a fixed nonzero $\xi$, evaluation on each
space of degree-$k$ forms is surjective onto $K$, by a power of
any coordinate nonzero at $\xi$. Thus the map from $\mathcal H$
to the scalar parameter space is surjective linear and the
rank-deficient condition still has codimension at least $m$.
The rank is unchanged when $\xi$ is replaced by $t\xi$, $t\ne0$,
since row $(J,c)$ is then scaled by $t^c$ and column $(S,l)$ by
$t^l$. In particular each maximal minor is homogeneous, its degree
being the sum of the column indices $l$ and the selected row indices
$c$. The bad incidence is closed in
$\mathcal H\times\mathbf P^{m-1}$. Its dimension is at most
\[
              \dim\mathcal H-m+(m-1)=\dim\mathcal H-1.
\]
Projecting along the projective factor gives a proper closed subset
of $\mathcal H$. This proves the theorem.
\end{proof}

This argument requires the strict surplus of equations over projective
parameters. Showing that the matrix has full rank at a general
direction would allow a nonempty exceptional set of directions.
For example a single nonzero linear form in at least two variables
gives a one-by-one matrix invertible in a general direction. Its
multiplication cokernel is still nonzero in arbitrarily high degrees.
The projective conclusion of Theorem~\ref{grid:fullsymbol} rules out
exactly this problem.

\section{From symbols to a uniform bound on the generating degree}\label{grid:bound}

The final passage involves two different degrees. The sizes and
degrees of the matrix of symbols are fixed once $m$ is fixed. The
homogeneous degree in which that matrix acts grows with $d$. We
will give two bounds on the latter degree. The first uses only a
complete intersection in an ideal of minors. The second uses the
degrees of individual rows and columns and is much smaller in the
first dimensions.

\subsection{The graded multiplication map}

Write $B=K[\xi_1,\ldots,\xi_m]$. We continue with $h=h_0$. List the
column indices $l$ with repetitions as $l_1,\ldots,l_a$ and the
row indices $c$ with repetitions as $c_1,\ldots,c_q$. We use the
grading convention $B(j)_e=B_{e+j}$. The transpose of the symbol
matrix gives a homogeneous map
\begin{equation}\label{grid:graded}
 \varphi:\bigoplus_{j=1}^{q} B(-c_j)\longrightarrow
                         \bigoplus_{i=1}^{a} B(l_i).
\end{equation}
Indeed the entry in position $(i,j)$ has degree $l_i+c_j$.
Fix a choice of forms as in Theorem~\ref{grid:fullsymbol}. No
genericity is needed below beyond that conclusion.

For nonnegative degrees $s$ with $s\le T$, pair $P_s$ with $B_s$
by ordinary differentiation in $u$. The transpose of
$H(\partial_u):P_s\to P_{s-k}$ is multiplication by $H$ on $B_{s-k}$.
To check it, pair with a monomial of degree $s-k$ and compose the
operators. They commute, and their product is the differential
operator associated to the product of the polynomials. For
$s=e+l_i$ we have $s\le T$ since $l_i\le d$. Every smaller index
$e-c_j$ is nonnegative by \eqref{grid:nonnegative}. Hence these
pairings are perfect and the degree-$e$ map $\varphi_e$ is precisely
dual to $\mathcal D_h(H)$ in the sense that
\[
             \varphi_e\text{ is onto}
                  \quad\Longleftrightarrow\quad
             \mathcal D_h(H)\text{ is injective}.
\]
All remaining arguments about \eqref{grid:graded} work in arbitrary
characteristic.

\subsection{A first bound by maximal minors}

Let $J\subset B$ denote the ideal of maximal minors of $\varphi$,
of size $a$. Since $a>0$ and all $l_i\ge1$, these minors have
positive degrees. Theorem~\ref{grid:fullsymbol} implies that the
only common affine zero over an algebraic closure is zero.
Each maximal minor annihilates $\operatorname{coker}\varphi$.
In fact the corresponding $a$ columns of \eqref{grid:graded},
multiplied by the adjugate of their square matrix, give the
minor times the identity on the target.

\begin{lemma}\label{grid:minorbound}
Let $D$ be an integer at least as large as the degree of every maximal
minor of \eqref{grid:graded}. Then $\varphi_e$ is onto for every
$e\ge m(D-1)$.
\end{lemma}
\begin{proof}
The space $J_D$ has no common zero in projective space. At any
direction take a minor not vanishing there and multiply it by a power
of a coordinate nonzero in that direction to reach degree $D$.
Choose $m$ members of $J_D$ without a common projective zero.
To justify this choice, at a fixed point simultaneous vanishing
imposes $m$ independent scalar conditions on the $m$ members.
The incidence with projective space therefore has dimension less
than the parameter space of the tuples.

The selected forms constitute a homogeneous system of parameters
of a polynomial ring, hence a regular sequence by the
Cohen--Macaulay property \cite{GRcomm}. Their quotient has Hilbert
series $(1+z+\cdots+z^{D-1})^m$ by successive multiplication
exact sequences. Thus $(B/J)_s=0$ for $s>m(D-1)$. Since $J$ kills
the cokernel, that module is a quotient of
$\bigoplus_i (B/J)(l_i)$. For every $i$, $e+l_i>m(D-1)$ when
$e\ge m(D-1)$. This proves the assertion.
\end{proof}

For instance, $D=\sum_i l_i+a\max_j c_j$ always works, since a
determinant uses each target index once. Both $D$ and the resulting
bound on $e$ are independent of the ground field. Together with
Corollary~\ref{grid:reduction} this already proves eventual
surjectivity at $2d-h_0$ for the permitted characteristics. This
argument will also serve as an alternative to the projective
calculation for readers interested only in the asymptotic conclusion.

\subsection{A bound using the individual shifts}

Here we state the graded estimate independently of the cube. The
point of the estimate is that each target shift enters once, plus
a contribution from at most $m-2$ repeated shifts. In the previous
bound every target shift was charged $m$ times.

\begin{proposition}[Shift bound]\label{grid:shift}
Let $m\ge2$, $a\ge1$, $q\ge1$. In \eqref{grid:graded} assume
$l_i\ge1$, $c_j\ge0$ and that the map has rank $a$ at every
nonzero geometric point. Set
\[
    L=\sum_{i=1}^a l_i,\qquad l_{\max}=\max_i l_i,\qquad
    C=\text{sum of the largest }\min(q,a+m-1)\text{ of the } c_j .
\]
Then $\varphi_e$ is surjective whenever
\begin{equation}\label{grid:shiftinequality}
                 e\ge C+L+(m-2)l_{\max}-m+1.
\end{equation}
\end{proposition}

The proof uses the Koszul complex of linear equations in the fibers
of a projective bundle. We include the vanishing calculation, in
particular the sign of the determinant contribution and the
endpoint of the inequality. Write $P=\mathbf P^{m-1}$ and
$\mathcal O_P(v)$ for its usual twists. With
\[
                 E=\bigoplus_{i=1}^a\mathcal O_P(l_i)
\]
take $\pi:Z=\mathbf P_P(E)\to P$ parametrizing one-dimensional
quotients, so that the tautological bundle $\mathcal O_Z(1)$ has
$\pi_*\mathcal O_Z(1)=E$. Use the notation
\[
                \mathcal O_Z(k,t)=\mathcal O_Z(1)^{\otimes k}
                                            \otimes\pi^*\mathcal O_P(t),
\]
where negative powers denote the corresponding powers of the dual.

\begin{lemma}[The cohomology used in the estimate]\label{grid:relative}
For every integer $t$ one has
\[
 H^0(Z,\mathcal O_Z(1,t))=\bigoplus_i B_{t+l_i},\qquad
 H^0(Z,\mathcal O_Z(0,t))= B_t .
\]
If $2\le j\le a$, all cohomology groups of $\mathcal O_Z(1-j,t)$
vanish. For $j\ge a+1$ one has
\begin{equation}\label{grid:relativeformula}
 H^{j-1}(Z,\mathcal O_Z(1-j,t))
   \ \simeq\
   \bigoplus_{\substack{\beta_i\ge1\\ \sum_i\beta_i=j-1}}
        H^{j-a}\left(P,\mathcal O_P\left(t-\sum_i\beta_i l_i\right)\right).
\end{equation}
\end{lemma}
\begin{proof}
Trivialize the given direct summands of $E$ on the standard affine
cover of $P$. Over each intersection of base charts use homogeneous
fiber coordinates $z_1,\ldots,z_a$ given by the local frames in the
quotient line. The projective-space calculation over the affine base
ring is the usual one by the standard affine cover in the fibers
\cite{GRproj}. For clarity, each Laurent monomial in the $z_i$ occurs
on precisely those intersections for which every coordinate with a
negative exponent is inverted. If the set of negative exponents is
nonempty and proper, the corresponding complex is contractible by
inserting or deleting one fixed index outside the set, with the usual
alternating signs. Monomials with no negative exponents give the
polynomial sections in cohomological degree zero. Monomials with all
exponents negative give only the top fiber cohomology in degree $a-1$.

For fiber twists one and zero this calculation yields the first two
formulas after taking sections on $P$. For a negative twist $1-j$
there are no polynomial sections, and an all-negative monomial exists
only if $j-1\ge a$. Its form is $z_1^{-\beta_1}\cdots z_a^{-\beta_a}$
with $\beta$ as in \eqref{grid:relativeformula}. The transition
of $z_i$ is the transition of the local frame of $\mathcal O_P(l_i)$,
since that frame maps to the tautological quotient. Therefore the
monomial contributes the transition of
$\mathcal O_P(-\sum_i\beta_i l_i)$. The base twist adds $t$.
There is only one nonzero fiber cohomology row, so the cohomology
in total degree $j-1$ is the cohomology of that row in base degree
$j-1-(a-1)=j-a$. This is also the single-row case of the Leray
spectral sequence \cite{GRhart}. When $a=1$ the negative monomial
itself is a section on a point in each fiber, and the formula reads
$\mathcal O_P(t-(j-1)l_1)$ in the indicated degree, as required.
The same projective-space calculation on the base gives
$H^0(P,\mathcal O_P(v))=B_v$, vanishing in all intermediate
cohomological degrees, and vanishing of the top cohomology for
$v\ge1-m$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{grid:shift}]
On $P$, \eqref{grid:graded} induces a surjection
$\bigoplus_j\mathcal O_P(-c_j)\to E$ by the rank hypothesis.
Compose the pullback of its $j$th summand with the tautological
quotient on $Z$. This gives a section $s_j$ of
$\mathcal O_Z(1,c_j)$. These sections have no common zero.
No quotient line of a fiber of $E$ can kill every column of a
surjective linear map.

Form the Koszul complex of the map from the sum of the inverse line
bundles given by these sections to the structure sheaf, and twist
by $\mathcal O_Z(1,e)$. This gives an exact complex
\[
       0\longrightarrow \mathcal L_q\longrightarrow\cdots
        \longrightarrow\mathcal L_1\longrightarrow\mathcal L_0
        \longrightarrow0,\qquad
       \mathcal L_j=
          \bigoplus_{\substack{D\subseteq[q]\\ |D|=j}}
              \mathcal O_Z\left(1-j,e-\sum_{\nu\in D}c_\nu\right).
\]
Exactness is local. In trivializations around any point one component
is a unit, giving a contracting homotopy by exterior multiplication
by its inverse times the corresponding basis vector. The map
$H^0(\mathcal L_1)\to H^0(\mathcal L_0)$ is precisely $\varphi_e$
by the first two identities in Lemma~\ref{grid:relative}.

We show
\begin{equation}\label{grid:vanish}
                   H^{j-1}(Z,\mathcal L_j)=0
                                    \qquad(2\le j\le q).
\end{equation}
For $j\le a$ this is the empty negative-monomial range in the lemma.
For $j\ge a+1$, \eqref{grid:relativeformula} gives groups on $P$
in degree $j-a\ge1$. By the cohomology of projective space only
$j=a+m-1$ can contribute. If there is no such term, we are done.
At that index $\sum_i\beta_i=a+m-2$. Each $\beta_i$ is at least
one, leaving a total excess of $m-2$. Thus
\[
         \sum_{\nu\in D}c_\nu+\sum_i\beta_i l_i
                            \le C+L+(m-2)l_{\max}.
\]
Under \eqref{grid:shiftinequality} every base twist occurring here
is at least $1-m$, so even the top cohomology vanishes. This proves
\eqref{grid:vanish}.

To spell out the last passage, let $\mathcal Z_j$ be the kernel of
$\mathcal L_j\to\mathcal L_{j-1}$ for $j\ge1$, with
$\mathcal Z_0=\mathcal L_0$. Exactness gives $\mathcal Z_q=0$ and
short exact sequences
\[
              0\to\mathcal Z_j\to\mathcal L_j
                            \to\mathcal Z_{j-1}\to0 .
\]
For $j\ge2$ the vanishing \eqref{grid:vanish} gives injections
$H^{j-1}(\mathcal Z_{j-1})\hookrightarrow H^j(\mathcal Z_j)$.
Thus $H^1(\mathcal Z_1)=0$, also immediate if $q=1$.
The sequence for $j=1$ proves surjectivity on sections.
\end{proof}

\begin{remark}
For $a=1$ and $q=m$, all $c_j=0$ and $l_1=l$, the estimate reads
$e\ge (m-1)l-m+1$. The degree in the target is then at least
$m(l-1)+1$. The example of columns
$\xi_1^l,\ldots,\xi_m^l$ shows why one cannot uniformly replace
$1-m$ in the top cohomology test by $-m$. The monomial
$\xi_1^{l-1}\cdots\xi_m^{l-1}$ still survives in degree $m(l-1)$.
This is a sharpness check for the general shift estimate. The symbol
matrices from the sign configuration have further restrictions,
and we do not claim an optimal threshold for their ranks.
\end{remark}

\subsection{An explicit threshold for the critical count}

Define $a,q,L,l_{\max},C$ using the label sets $\mathcal A_{h_0}$,
$\mathcal B_{h_0}$ in \eqref{grid:A}--\eqref{grid:B} as in the shift
bound. For a formula in binomial coefficients let
\[
        W_m(t)=\sum_{i=0}^{t}\binom mi
\]
with value zero for $t<0$ and the convention of zero terms above
$m$. Then
\begin{align*}
       a&=\sum_{l\ge1} W_m(h_0-2l),&
       L&=\sum_{l\ge1} l\,W_m(h_0-2l),&
       l_{\max}&=\lfloor h_0/2\rfloor,\\
       q&=\sum_{c\ge0} W_m(m-h_0-1-2c).
\end{align*}
For $C$ use the list with $W_m(m-h_0-1-2c)$ copies of $c$, counting
by complements of $J$. Equivalently
\[
       C=\sum_{u\ge1}
              \min\left\{a+m-1,\ \sum_{c\ge u} W_m(m-h_0-1-2c)\right\}.
\]
Indeed a positive integer contributes one unit to the sum for each
threshold it meets. All sums are finite because the arguments of
$W_m$ eventually become negative.

Put
\begin{align}
       E_m&=C+L+(m-2)l_{\max}-m+1,\notag\\
       d_*(m)&=\max\left\{b,\ h_0+E_m,\
             b+\left\lfloor\frac{m-b-1}{2}\right\rfloor\right\}.
                                                     \label{grid:threshold}
\end{align}
The last entry in the maximum ensures \eqref{grid:nonnegative}
for both $h$: the integer function
$h+\lfloor(m-h-1)/2\rfloor=\lfloor(m+h-1)/2\rfloor$ is
nondecreasing. Taking the maximum with $b$ ensures that all
perturbation orders are permitted and $e\ge0$ at the earlier degree.

\begin{proof}[Proof of Theorem~\ref{grid:main}]
Let $d\ge d_*(m)$. At $h=b$ use Proposition~\ref{grid:earlier}
and Corollary~\ref{grid:reduction} to obtain injectivity of the
general multiplication map in degree $2d-b$. Its image is a proper
subspace by the strict inequality of Proposition~\ref{grid:earlier}.
At $h=h_0$ take the symbols given by Theorem~\ref{grid:fullsymbol}.
The degree $e=d-h_0$ is at least $E_m$. Proposition~\ref{grid:shift}
makes \eqref{grid:graded} surjective in that degree, so that
$\mathcal D_{h_0}(H)$ is injective. Corollary~\ref{grid:reduction}
gives surjectivity of the general multiplication map in degree
$2d-h_0$. Both open conditions hold on a common nonempty open, as
explained at the outset. Injectivity propagates down and surjectivity
up.

The quotient in degree $2d-b$ has positive dimension. Therefore none
of its earlier graded pieces vanishes, since it is a quotient of a
standard graded polynomial ring by a homogeneous ideal. In every
degree $T$ through $2d-b$ the dimension is $N_T-2^m N_{T-d}$.
In degree $2d-h_0$ it is zero and $N_{2d-h_0}-2^mN_{d-h_0}\le0$.
As $h_0\ge2$, all of these tests precede degree $2d$. Up to and
including the first zero, the untruncated formal series
\[
                           \frac{(1-z^d)^{2^m}}{(1-z)^{m+1}}
\]
has coefficients $N_T-2^m N_{T-d}$. Its positive truncation agrees
with the actual Hilbert series.

For $m=4$, $h_0=2$, $b=3$, there is one column label of index one
in the later degree and all five row indices are zero. Thus
$L=l_{\max}=1$, $C=0$, $E_4=0$. For $m=5$, the column list is
unchanged, while there is one positive row index, equal to one.
Thus $C=1$, $E_5=1$. Equation \eqref{grid:threshold} gives three
in both cases.
\end{proof}

\subsection{Checks in the first dimensions}

The two smallest values of $m$ admitted here allow a direct choice
of symbols at the later degree. In either case the only column is
$(\varnothing,1)$. The rows with $c=0$ and $|J|\ge3$ number at least
$m$. Assign the independent entries $H_{J,1}$ in $m$ such rows to
$\xi_1,\ldots,\xi_m$, and set the remaining symbols to zero. The
transpose multiplies by these variables and maps onto the entire
space $B_{e+1}$ from $m$ copies of $B_e$ for every $e\ge0$. Thus
for these two cases even the vanishing calculation can be bypassed.

For $m=4,d=3$ the degrees in question are three and four. There
are sixteen generators in five variables. The first test compares
$16$ with $35$ and the second compares $16\cdot5=80$ with $70$.
The theorem gives the Hilbert series
\[
                           1+5z+15z^2+19z^3.
\]
For $m=5,d=3$ the same tests compare $32$ with $56$ and
$32\cdot6=192$ with $126$. The result is
\[
                           1+6z+21z^2+24z^3.
\]
Both calculations hold also over infinite fields of characteristic
five, since the largest degree paired is four. In particular the
appearance of a factorial in a Taylor map does not require inverting
the factorial of the next degree.

Here are the first two cases with more than one column in the
matrix at $h=h_0$.
\begin{itemize}
\item For $m=6$, $h_0=3$, the seven column indices are all one.
There are twenty-two rows with $c=0$ and one with $c=1$.
Thus $C=1$, $E_6=7$ and $d_*(6)=10$. For comparison,
the maximal-minor argument can use $D=8$ since at most one
selected row has positive index. Its bound on $e$ would be $42$.
\item For $m=7$, $h_0=3$, the eight column indices are all one.
There are $64$ rows with $c=0$ and eight with $c=1$.
The largest fourteen indices sum to eight. Thus $E_7=15$
and $d_*(7)=18$.
\end{itemize}
These are sufficient bounds. Index counts are made at the later
degree only, while \eqref{grid:nonnegative} is imposed on both.
No numerical rank experiments are needed in these examples.

\subsection{Dependence on the characteristic and the generator count}

There are three places where a restriction on the characteristic
might enter. First, the pairings and the Taylor normalization use
factorials with argument at most $T$. In the normalized first variation
the largest denominator has argument $d+c\le T$ and the smallest
numerator has nonnegative argument $d-l$. The degrees $e+l$ of the
input homogeneous pieces do not exceed $T$. The maximum $T$ in the
two tests is $2d-h_0$. Second, the Fourier transform and the change
of parameters on the sign configuration require that two be invertible.
Our characteristic hypothesis ensures this, and the successive
square-root calculation requires no further division. Third, the
nonzero minors and dimension estimates must hold in the actual
characteristic. The antidiagonal minors specialize to signs. The
downset argument uses dimensions over the chosen field, with ordinary
integer inequalities for counting sets. The cohomology calculation
uses Laurent monomials with coefficient one. None of these steps
requires transporting a minor that was only shown to be nonzero
in characteristic zero.

The role of the exact number of generators is different. The initial
sign configuration has a whole character basis, and diagonalizing
the jets uses every sign. With fewer generators the dimension of the
codomain is smaller but the Fourier description of the simultaneous
kernel changes. With additional generators one can retain surjectivity
above the target degree, but that alone would give no control of a
possibly earlier first zero. The theorem thus resolves specifically
the critical count. The arguments on the two sides of this count
supply the further conclusions about the number and degrees of
generators.

\section{The uniform interval and the first zero}\label{assemble}
\subsection{Proof of the main Hilbert series statements}

\begin{proof}[Proof of Theorem~\ref{main:critical}]
Take $m=n-1$ in Theorem~\ref{grid:main}. To highlight the direction
of the ranks, at $h=b$ the induced variation of the transpose is
surjective from its kernel onto its cokernel. Thus the transpose
is surjective after deformation, and multiplication is injective.
At $h=b-1$ the variation of the transpose is injective, so that
multiplication becomes surjective. The two witnesses need not
coincide. Both rank conditions are open on the same irreducible
space by Lemma~\ref{basic:open}. The strict inequality at the
earlier degree and Proposition~\ref{basic:stop} give the first
zero and the complete series.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:uniform}]
Let $D$ be as in Theorem~\ref{grow:margin} for $m=n-1$ and choose
$\delta_n=1/(3D)$. Enlarge $d_n$ to be at least $6D^2$, at least
$d_*(m)$ and at least $m$. Enlarge it further so that
\[
                \frac{\binom{2d}{m}}{\binom d m}\le2^m+1
                        \quad(d\ge d_n).
\]
Such a choice is possible by \eqref{par:ratio}. For $r<2^m$ the
claim follows directly from Theorem~\ref{grow:margin}. If $r=2^m$
we have just proved the full series. Finally, for $r\ge2^m+1$ the
displayed inequality is exactly the spanning test of
Corollary~\ref{par:many} at $2d-m$. This proves all three cases
without changing $\delta_n$ or $d_n$ when $r$ changes.
\end{proof}

The proof gives the slightly weaker characteristic restriction
$p>2d-\lfloor m/2\rfloor$ in Theorem~\ref{main:uniform} as well.
Only the case $r=2^m$ uses it. The constants in the interval and in
the full series above the threshold have different origins.
In particular for the complete answer at the critical count one
need not choose the auxiliary degree $D$ used below that count.

\begin{corollary}[Two neighboring counts]\label{assemble:adj}
Fix $n\ge5$, put $m=n-1$, $b=\lceil n/2\rceil$ and assume the
field and degree hypotheses of Theorem~\ref{main:uniform}. After
increasing $d_n$ if necessary the following hold for general forms.
\begin{enumerate}[label=\textup{(\roman*)}]
\item With $2^m-1$ generators the quotient in degree $2d$ has
dimension $d^m/m!+O_n(d^{m-1})$.
\item With $2^m$ generators it vanishes from $2d-b+1$ on.
\item With $2^m+1$ generators the first zero is at distance at
least $\epsilon_n d$ below $2d$ for some $\epsilon_n>0$.
\end{enumerate}
\end{corollary}
\begin{proof}
For (i) use \eqref{grow:degree2} and the leading terms of $N_j$.
Part (ii) is Theorem~\ref{main:critical}. For (iii) choose
$0<\epsilon<1$ so small that
$((2-\epsilon)/(1-\epsilon))^m<2^m+1$. The ratio
$N_t/N_{t-d}$ tends to the left side at
$t=\lfloor(2-\epsilon)d\rfloor$. This degree is at most $2d-m$
eventually, so Theorem~\ref{par:main} gives the assertion.
\end{proof}

\subsection{A numerical check independent of the deformation}

For $d\ge h$ write
\[
   A_h=\frac{N_{2d-h}}{2^m N_{d-h}}
          =\prod_{i=1}^m\frac{1+(i-h)/(2d)}{1+(i-h)/d}.
\]
The factor for $i=h$ is one. For each pair $i=h\pm j$ with
$j>0$ the product is
\[
                \frac{1-j^2/(4d^2)}{1-j^2/d^2}>1.
\]
For $h=b$, all indices to the right of $b$ can be paired, and
any unpaired index on the left contributes a factor greater than
one. In particular $A_b>1$ for $m\ge4$. This sign is a useful
check when $n$ is even. Indeed, for fixed $h,m$,
\[
             \log A_h=\frac{m(h-n/2)}{2d}
                        +\frac{3}{8d^2}\sum_{i=1}^m(i-h)^2
                        +O_m(d^{-3})
\]
for $h\in\{b,b-1\}$. If $n$ is even the coefficient of $1/d$
at $h=b$ is zero. Thus the last nonzero dimension in this case
has order $d^{m-2}$, while for odd $n$ it has order $d^{m-1}$.
At $b-1$ the coefficient of $1/d$ is strictly negative in both
cases. These signs check the asymptotic feasibility of the two
ranks. The rank proof is what supplies the answer for the stated
finite range.

\begin{example}[Cancellation in six variables]
At $d=6$ in six variables the final two tests at the critical count are
\[
 \begin{array}{c|rrr}
 T&N_T&32N_{T-6}&\dim(R/I)_T\\
 \hline
 9&2002&1792&210\\
 10&3003&4032&0
 \end{array}
\]
The quotient dimension at nine is a difference of entries whose
leading two asymptotic coefficients agree when $T=2d-3$ varies.
\end{example}

\subsection{A first-zero formula for unequal degrees}

The spanning criterion can also be read as a boundary in the space
of generating degrees. The following result treats lists in which
no individual degree need occur many times. It includes a correction
for the rounding of the first zero. For positive rational numbers
$\lambda_i$ with $\min_i\lambda_i=1$ take $d$ through multiples
of all denominators and $d_i=\lambda_i d$. Set $x_+=\max(0,x)$.

\begin{theorem}[A mixed-degree boundary]\label{assemble:mixed}
Let $m=n-1\ge2$ and suppose
\begin{equation}\label{assemble:ineq}
                    \sum_i (2-\lambda_i)_+^m>2^m .
\end{equation}
For all sufficiently large admissible $d$ the full series prediction
holds over every infinite field. There is a unique $1<\alpha<2$
satisfying
\[
                  \sum_i(1-\lambda_i/\alpha)_+^m=1 .
\]
The first zero $T_d$ satisfies $T_d=\alpha d+O(1)$. If $\alpha$
is distinct from every $\lambda_i$, there is a real root $s_d$
of the polynomial equation
\[
          \prod_{j=1}^m(s+j)
           =\sum_{\lambda_i<\alpha}\prod_{j=1}^m(s-\lambda_i d+j)
\]
with $T_d=\lceil s_d\rceil$ and
\begin{align}
 s_d&=\alpha d-\frac{m+1}{2}+\frac{u}{d}+O(d^{-2}),
                                              \label{assemble:exp}\\
 u&=\frac{m^2-1}{24}
 \frac{\alpha^{m-2}-\sum_{\lambda_i<\alpha}(\alpha-\lambda_i)^{m-2}}
      {\alpha^{m-1}-\sum_{\lambda_i<\alpha}(\alpha-\lambda_i)^{m-1}}>0.
                                                \notag
\end{align}
In particular, if $\alpha d-(m+1)/2$ is integral, the first zero
is one degree later for all sufficiently large such $d$.
\end{theorem}
\begin{proof}
The displayed sum defining $\alpha$ increases strictly from zero
for $\alpha>1$, because at least one $\lambda_i$ is one. Its value
at two exceeds one. At $T=2d-m$ the difference
$\sum_i N_{T-d_i}-N_T$ has leading term
\[
               \frac{d^m}{m!}
                    \left(\sum_i(2-\lambda_i)_+^m-2^m\right),
\]
so Corollary~\ref{par:many} applies. In particular the first zero
is the first integer $t$ at which $\sum_i N_{t-d_i}/N_t\ge1$.
Each summand is zero until $t=d_i$ and then increases, by the
factorization $\prod_j(1-d_i/(t+j))$.

On any compact subinterval of $(1,2)$ this sum at $t=\lfloor xd\rfloor$
differs from $\sum_i(1-\lambda_i/x)_+^m$ by $O(d^{-1})$ uniformly.
Indeed for active terms this follows by comparing the individual
factors, and a term changing activity has all its factors of size
$O(d^{-1})$ on the active side of the crossing. The limiting
function has derivative bounded below by a positive constant near
$\alpha$ because of the summand for $\lambda_i=1$. Bracketing
$\alpha$ by $\alpha\pm C/d$ with $C$ sufficiently large proves
the $O(1)$ estimate, also when an index changes activity there.

Now suppose the active set is constant in a neighborhood of
$\alpha$. For real $s$ in the corresponding interval the ratios
are continuous and strictly increasing, so the unique nearby root
has the stated ceiling. Put $\mu=(m+1)/2$ and
$V=m^{-1}\sum_j(j-\mu)^2=(m^2-1)/12$. For any fixed $x>0$ and
bounded $v$ we have
\[
 d^{-m}\prod_{j=1}^m(xd+j-\mu+v/d)
 =x^m+\frac{m}{d^2}\left(vx^{m-1}-\frac V2 x^{m-2}\right)
     +O(d^{-3}).
\]
Here the coefficient from two centered indices is
$\sum_{i<j}(i-\mu)(j-\mu)=-mV/2$. Apply the formula at $\alpha$
and at each $\alpha-\lambda_i$ in the active set. The constant
terms cancel. Equating coefficients of $d^{-2}$ gives $u$.
Both differences in its quotient are strictly negative, since
the numbers $(\alpha-\lambda_i)/\alpha$ in the active set belong
to $(0,1)$ and their $m$th powers sum to one. The derivative of
the normalized polynomial difference with respect to $s$ near
$\alpha d+O(1)$ is $d^{-1}$ times a nonzero constant plus
$O(d^{-2})$. The error $O(d^{-3})$ in its value therefore moves
the root by $O(d^{-2})$. This proves \eqref{assemble:exp} and
the integral rounding assertion.
\end{proof}

For $r>2^m$ equal degrees this takes the form
\[
  \alpha=\frac{1}{1-r^{-1/m}},\qquad
  u=\frac{m^2-1}{24}\left(\frac1\alpha+\frac1{\alpha-1}\right).
\]
For example, with $r=3^m$ we have $\alpha=3/2$. For all sufficiently
large $d$ the first zero is $\lfloor(3d-n)/2\rfloor+1$. The
half-integral cases follow because the positive correction is
eventually smaller than $1/2$. An unequal example consists of
$2^m$ degree-$d$ forms and a single form of degree $3d/2$ for
even $d$. The strict inequality \eqref{assemble:ineq} holds even
though the generators of least degree alone are exactly critical.
Here the full answer is valid in every characteristic. A new
generator can therefore move the computation into a range where
the sign deformation is unnecessary.

\begin{remark}
The strict inequality in \eqref{assemble:ineq} cannot be dropped
in its proof. For equal degrees and $r=2^m$ the same polynomial
expansion would give $\alpha=2$ and $u=(m^2-1)/16$. This predicts
the correct location on using the ceiling, but the degree
$2d-m$ need no longer give a zero. Theorem~\ref{main:critical}
provides the missing rank information for that boundary case.
\end{remark}

\section{Recovering generators by multiplication}\label{rec:sec}

The interval past twice the least degree has an application to an
inverse problem. Suppose we are given a single vector space $I_T$
of multiples, with no generators of the ideal specified. Which lower
pieces can be recovered from this information? There is a natural
candidate for each lower piece, namely the set of forms whose
products of the required degree belong to $I_T$. This prescription
can fail, even when the products are taken with \emph{all} forms of
the complementary degree. A nonzero socle element of the quotient
is one obstruction. We will recover the lower pieces using a bounded
list of products.

Throughout this section $R=k[x_1,\ldots,x_n]$ with $n\ge3$.
Let $I=(f_1,\ldots,f_r)$, with the $f_i$ homogeneous of positive
degrees $d_i$. No assumption of generality will be needed in the
first results. For a subspace $V\subset R_T$ and a subspace
$E\subset R_{T-t}$ write
\[
             (V:E)_t=\{a\in R_t:aE\subseteq V\}.
\]
For a finite list in the second argument we mean its linear span.
The inclusion $I_t\subseteq (I_T:E)_t$ always holds. Enlarging $E$
can only decrease the right hand side.

\subsection{Two successive Koszul maps}

Use the first terms of the Koszul complex on the given forms,
\[
 K_2=\bigoplus_{i<j}R(-d_i-d_j)
       \xrightarrow{\ \partial_2\ }
 K_1=\bigoplus_i R(-d_i)
       \xrightarrow{\ \partial_1\ } R.
\]
The basis vector in position $i$ goes to $f_i$, and that in position
$i,j$ goes to $f_i e_j-f_j e_i$. Consider the following condition
for an integer $L$:
\begin{equation}\label{rec:condition}
 \begin{gathered}
 (\ker\partial_1)_v=(\operatorname{im}\partial_2)_v,\qquad
 (\ker\partial_2)_v=0
                  \qquad (v\le L).
 \end{gathered}
\end{equation}
This says that the first relations are Koszul and their coefficients
in the indicated presentation are unique. We do not ask that $I$
have a Koszul resolution. For example we will use
\eqref{rec:condition} with more generators than variables. A Hilbert
function identity without control of $\partial_2$ would require
additional justification.

\begin{lemma}[Three multipliers]\label{rec:three}
Let $y_1,y_2,y_3$ be a homogeneous regular sequence of the same
positive degree $b$ in $R$. If \eqref{rec:condition} holds and
$t+3b\le L$, then
\[
                    (I_{t+b}:\{y_1,y_2,y_3\})_t=I_t .
\]
More precisely one only needs exactness at $K_1$ in degree $t+2b$
and injectivity of $\partial_2$ in degree $t+3b$.
\end{lemma}
\begin{proof}
Let $a\in R_t$ satisfy $y_i a\in I$ for $1\le i\le3$.
Choose $u_i\in(K_1)_{t+b}$ with $\partial_1 u_i=y_i a$.
For $i<j$ the element $y_i u_j-y_j u_i$ is killed by
$\partial_1$. Exactness gives
\[
          y_i u_j-y_j u_i=\partial_2 v_{ij},
                 \qquad v_{ij}\in(K_2)_{t+2b}.
\]
The alternating sum on the three pairs yields
\[
   \partial_2(y_1v_{23}-y_2v_{13}+y_3v_{12})=0 .
\]
Its argument has degree $t+3b$. Injectivity gives
\begin{equation}\label{rec:cocycle}
                  y_1v_{23}-y_2v_{13}+y_3v_{12}=0 .
\end{equation}

The cochain Koszul complex on $y_1,y_2,y_3$ with coefficients in
a free module is exact in cohomological degrees one and two. This
follows by self-duality of the Koszul complex on a regular sequence
\cite[Chapter~17]{GRcomm}. For clarity, equation
\eqref{rec:cocycle} also gives an elementary verification. Modulo
$(y_1,y_2)$, multiplication by $y_3$ is injective on the free
module modulo this ideal. Write
$v_{12}=y_1 w_2-y_2 w_1$. Subtraction leaves
\[
            y_1(v_{23}+y_3w_2)=y_2(v_{13}+y_3w_1).
\]
Reduce modulo $y_1$ and use the nonzerodivisor $y_2$ there.
Thus $v_{13}+y_3w_1=y_1w_3$. Substitution and cancellation of
$y_1$ give $v_{23}+y_3w_2=y_2w_3$. All $w_i$ can be taken
homogeneous of degree $t+b$ in $K_2$, by taking homogeneous parts.

Now $u'_i=u_i-\partial_2 w_i$ satisfies $y_i u'_j=y_j u'_i$.
The same divisibility argument with $y_1,y_2$ gives $u'_1=y_1u$
for $u\in(K_1)_t$, and then $u'_i=y_i u$ for all $i$. As
$\partial_1\partial_2=0$, we obtain
$y_1a=y_1\partial_1u$. Cancelling gives $a=\partial_1u\in I_t$.
The opposite inclusion holds for every choice of the multipliers.
\end{proof}

There are two complexes in this argument. The complex on the $f_i$
is used in only two degrees, and its length can be arbitrary.
The complex on the $y_i$ is used to solve two equations on the free
modules of the first complex. It is the second use that explains the
number three. In particular no depth assumption on $R/I$ is implicit.
At the last step cancellation takes place in $R$ itself.

\begin{corollary}[A socle bound]\label{rec:socle}
Under \eqref{rec:condition} the socle
$(0:_{R/I}(x_1,\ldots,x_n))$ is zero in degrees at most $L-3$.
Indeed any class in those degrees killed by three independent linear
forms is zero. If $I$ is proper and $R/I$ is Artinian, its last
nonzero degree is at least $L-2$.
\end{corollary}
\begin{proof}
Three independent linear forms extend to a coordinate system, so
the lemma applies with $b=1$. The highest nonzero component of a
graded Artinian quotient is contained in its socle.
\end{proof}

\begin{example}[Sharpness of the offset]
In three variables take the complete intersection
$(x_1^d,x_2^d,x_3^d)$. The Koszul complex is a resolution. The first
relation on its pair relations appears in degree $3d$. Hence one
can take $L=3d-1$. The socle monomial
$(x_1x_2x_3)^{d-1}$ has degree $3d-3=L-2$. This also shows why
injectivity in the last degree used in the proof cannot be dropped
without replacing it by another hypothesis. For two multipliers
there is a separate obstruction. In $k[x_1,x_2,x_3]$ take
$I=(x_1^d,x_2^d)$. Condition \eqref{rec:condition} holds for every
$L$, yet $x_1^{d-1}x_2^{d-1}$ is killed modulo $I$ by $x_1,x_2$.
\end{example}

\subsection{A finite list of monomial tests}

Write $E_b=\langle x_1^b,x_2^b,x_3^b\rangle$. These three
monomials are a regular sequence over every field. Products of
subspaces denote linear spans of products.

\begin{proposition}[Descent from a single degree]\label{rec:descent}
Suppose \eqref{rec:condition} holds, $0\le t<T$, and
$b_1,\ldots,b_q$ are positive integers with sum $T-t$.
Put $T_0=T$ and $T_j=T_{j-1}-b_j$. If
\begin{equation}\label{rec:steps}
                    T_{j-1}+2b_j\le L\quad(1\le j\le q),
\end{equation}
then
\[
      I_t=(I_T:E_{b_1}\cdots E_{b_q})_t=(I_T:R_{T-t})_t .
\]
In particular the final equality holds for every $t<T\le L-2$.
\end{proposition}
\begin{proof}
Multiplying a form of degree $T_j$ by the three monomials of degree
$b_j$ tests membership in $I_{T_j}$ by Lemma~\ref{rec:three}, since
$T_j+3b_j=T_{j-1}+2b_j$. Thus starting at $T_0$, successively taking
the colons gives exactly $I_{T_j}$ at every step. The identity
$((V:E):E')=(V:EE')$ in the appropriate degrees gives the first
equality. All the degree-$T-t$ tests include the selected ones and
are valid on $I_t$, proving the second equality. Choose all steps
equal to one for the last assertion.
\end{proof}

The unit steps give a bound of order $(T-t)^2$ on the number of
tests, since their products span the degree-$T-t$ forms in three
variables. A linear margin in $L-T$ changes this bound considerably.

\begin{theorem}[Bounded tests]\label{rec:bounded}
Fix $n\ge3$. There are integers $C_n,d_n$ such that the following
holds over every infinite field. Let $I$ be generated by $1\le r<2^{n-1}$
general forms with arbitrary positive prescribed degrees of minimum
$d\ge d_n$. For each $0\le t<2d$ there is a list $\mathcal M_{d,t}$
of at most $C_n$ monomials of degree $2d-t$, in the first three
variables only, with
\begin{equation}\label{rec:recover}
 I_t=\{a\in R_t: Ma\in I_{2d}\ \text{for every }M\in\mathcal M_{d,t}\}.
\end{equation}
The lists depend only on $n,d,t$. The equalities hold simultaneously
on a nonempty open set of tuples. One can replace the first three
variables by \emph{any} three linearly independent linear forms, for
the same tuples.
\end{theorem}
\begin{proof}
Use the margin of Theorem~\ref{grow:margin}, with $m=n-1$, and
decrease its positive constant if necessary to obtain a number
$0<\delta\le1$. We have \eqref{rec:condition} with
$L=2d+\lfloor\delta d\rfloor$. Assume $\delta d\ge4$ and put
$b=\lfloor\delta d/2\rfloor$, so $b\ge\delta d/4$. Write
$2d-t=qb+s$ with $0\le s<b$. Use $q$ steps of size $b$ followed
by one step of size $s$ if $s>0$. All steps satisfy
\eqref{rec:steps}. A monomial basis for $E_b^q$ is given by
\[
         x_1^{b i}x_2^{b j}x_3^{b k},
                       \qquad i+j+k=q,\quad i,j,k\ge0 .
\]
If $s>0$ multiply each of these monomials by each of $x_1^s,x_2^s,x_3^s$.
The resulting list has length at most
\[
                3\binom{\lfloor8/\delta\rfloor+2}{2}.
\]
This proves the result by Proposition~\ref{rec:descent}. The same
argument applies after any change of the three coordinates because
the regular sequence condition is then unchanged, and
\eqref{rec:condition} makes no reference to a coordinate system.
\end{proof}

\subsection{When the margin is small}

The descent also gives a test when $L-T$ is positive but much
smaller than $T-t$. To make this precise, let
$\gamma=\log 3/\log(3/2)$. If $L-T\ge2$ and $t<T$, the number
of tests in Proposition~\ref{rec:descent} may be bounded by
\begin{equation}\label{rec:adapt}
           3^{\left\lceil\log_{3/2}
                 \left((L-t-1)/(L-T-1)\right)\right\rceil}.
\end{equation}
At a current degree $v>t$ choose
$b=\min(v-t,\lfloor(L-v)/2\rfloor)$. Unless this step reaches $t$,
the current value of $L-v-1$ increases by at least half of itself.
It begins at $L-T-1>0$ and cannot reach $L-t-1$ before the final
step. This gives the claimed number of steps and each step
introduces three choices. In particular the bound is at most
$3((L-t-1)/(L-T-1))^\gamma$. With a very small margin, unit steps
and multiplication of repeated monomials can give a better bound.

There is a limitation on any test obtained by taking a fixed list
of products. Suppose $V\subset R_T$ has codimension $h>0$ and
$\dim(V:E)_t=b$ for a space $E$ spanned by $q$ tests. The single
linear map
\[
                R_t\longrightarrow (R_T/V)^q,\qquad
                  a\longmapsto (aM\bmod V)_M
\]
has rank $N_t-b$, so $qh\ge N_t-b$. In particular testing
$W\subset R_d$ from $V=W R_d$ for general $r$-planes in our range
requires
\[
              q\ \ge\
          \frac{N_d-r}{N_{2d}-rN_d+\binom r2}.
\]
The right side tends to $1/(2^{n-1}-r)$, which gives little
information about the optimal constant. Even at $r=2^{n-1}-1$
there is a distinction between a dimension count and a usable
set of test monomials. The argument proving
Theorem~\ref{rec:bounded} constructs such a set uniformly.

\subsection{A regular inverse on a Grassmannian}\label{rec:grass}

The kernel description also records how the inverse depends on
the input space. Write $U=R_d$, $V=R_{2d}$ and
$D=rN_d-\binom r2$. For an $r$-plane $W\subset U$ let
$\rho(W)=W U$. Its dimension is at most $D$ because the relations
$w\otimes w'-w'\otimes w$ span a subspace of dimension $\binom r2$
in the kernel of $W\otimes U\to V$. On the open set $\mathcal A$
where the dimension is $D$, multiplication thus gives a morphism
\[
               \rho:\mathcal A\longrightarrow\operatorname{Gr}(D,V).
\]
For a fixed list $\mathcal M\subset U$ define, at $B\in\operatorname{Gr}(D,V)$,
\[
          \Psi_B: U\longrightarrow (V/B)^{|\mathcal M|},
                  \qquad a\longmapsto(Ma\bmod B)_{M\in\mathcal M}.
\]
The inclusion $W\subseteq\ker\Psi_{\rho(W)}$ holds on $\mathcal A$.

\begin{proposition}\label{rec:immersion}
Let $\mathcal A^\circ\subset\mathcal A$ be the open subset where
$\dim\ker\Psi_{\rho(W)}=r$. Then $\rho$ on $\mathcal A^\circ$
is a locally closed immersion, with inverse $B\mapsto\ker\Psi_B$.
A geometric fiber of $\rho$ on the full domain $\mathcal A$
meeting $\mathcal A^\circ$ consists of one reduced point.
In the range of Theorem~\ref{rec:bounded} for equal degrees, the
list $\mathcal M_{d,d}$ makes $\mathcal A^\circ$ dense, after
increasing the degree threshold if necessary.
\end{proposition}
\begin{proof}
The rank-$N_d-r$ stratum of $\Psi_B$ is locally closed, with scheme
structure given by vanishing of the larger minors and invertibility
locally of a minor of that rank. On it the kernel is a vector
bundle $\mathcal K$ of rank $r$, by elimination using the
invertible minor. Require that $\mathcal K\otimes U\to V$ land in
the tautological bundle of $D$-planes. This is a closed condition
given by a map into its quotient. Require also that multiplication
onto the tautological bundle be surjective, an open condition.
Together these conditions define a locally closed subscheme
$\mathcal B$ of the Grassmannian.

On pulling back along $\rho$ to $\mathcal A^\circ$, the bundle
$\mathcal K$ is the original $r$-plane bundle. Indeed the latter
is included in the kernel and has the same rank in every fiber.
This gives a morphism into $\mathcal B$. Conversely the morphism
on $\mathcal B$ defined by the kernel takes values in $\mathcal A$
and its product bundle is exactly the given $D$-plane bundle.
Its image belongs to $\mathcal A^\circ$. These bundle identities
give inverse morphisms. The whole inverse image in $\mathcal A$
of a point in $\mathcal B$ belongs to $\mathcal A^\circ$, giving
the assertion about fibers. Finally Theorem~\ref{grow:first} gives
the required product rank for general $W$ and
Theorem~\ref{rec:bounded} gives the kernel dimension. Here we use
that independent ordered tuples project dominantly to the
Grassmannian, and the two conditions depend only on their span.
\end{proof}

The rank of $\Psi_B$ can increase in arbitrary ambient directions,
so one should not regard its kernel as a bundle on a whole open
neighborhood in $\operatorname{Gr}(D,V)$. The locally closed stratum
in the proof is important for differentiating the inverse. We give
the tangent version to make this explicit.

\begin{corollary}[Infinitesimal recovery]\label{rec:diff}
For $W\in\mathcal A^\circ$ and $B=W U$ the differential of $\rho$
is the injection
\[
      \operatorname{Hom}(W,U/W)\longrightarrow
                    \operatorname{Hom}(B,V/B)
\]
sending $\theta$ to the map on products $wu\mapsto
\widetilde\theta(w)u\bmod B$, where $\widetilde\theta$ is any lift.
\end{corollary}
\begin{proof}
The formula results by taking the product of $w+\epsilon
\widetilde\theta(w)$ with $u$ over $k[\epsilon]/(\epsilon^2)$.
Changing the lift changes the answer by an element of $B$.
The only relations in $W\otimes U$ are generated by the skew
tensors by the dimension defining $\mathcal A$. Their images
vanish modulo $B$ since each term still has a factor in $W$.
If the differential vanishes, $\widetilde\theta(w)$ lies in
$\ker\Psi_B=W$ for each $w$. Thus $\theta=0$.
\end{proof}

\section{Orthogonal identifiability and the Gram fiber}\label{sq:sec}

We now work over an algebraically closed field $k$ of characteristic
different from two unless otherwise stated. Keep $U=R_d$, $V=R_{2d}$
and denote the map of affine spaces by
\[
       \Phi:U^r\longrightarrow V,\qquad
                     (f_1,\ldots,f_r)\longmapsto \sum_i f_i^2 .
\]
Let $X_r$ be its reduced image closure and set $X_0=\{0\}$.
The $X_r$ are irreducible cones. The dimension $N=\dim U$ and
the number $D=rN-\binom r2$ are fixed throughout this section.
All tangent spaces to an affine space are identified by translation.
We give a criterion that can be applied independently of the
asymptotic argument.

\subsection{A criterion at a single space of forms}

\begin{theorem}\label{sq:criterion}
Let $1\le r\le N$. Suppose that some $r$-plane $W_0\subset U$
satisfies
\begin{equation}\label{sq:conditions}
         \dim W_0U=D,\qquad
          \{a\in U:aU\subseteq W_0 U\}=W_0 .
\end{equation}
Then $\dim X_r=D$. For general $F\in X_r$ a presentation $f$
exists, and any one such presentation is independent and satisfies
\begin{equation}\label{sq:inverse}
 W=\langle f_i\rangle,\qquad T_F X_r=W U,\qquad
                        W=(T_F X_r:U)_d .
\end{equation}
The map $M\mapsto Mf$ is an isomorphism from the group scheme
$\mathrm O_r$ onto the fiber $\Phi^{-1}(F)$. If the second condition
of \eqref{sq:conditions} holds with a fixed test list
$\mathcal M\subset U$ in place of the multiplier space $U$,
one can replace the final $U$ of \eqref{sq:inverse} by $\mathcal M$.
\end{theorem}

\begin{proof}
Both conditions hold on a dense open of the Grassmannian by
Proposition~\ref{rec:immersion}, applied if necessary with a basis
of $U$ as list. Call an ordered tuple good if it is independent
and its span belongs to this open. The good tuples form a dense
open set. They map to a constructible dense subset of $X_r$,
which contains a nonempty open subset by constructibility of
images. Intersect that subset with the smooth locus of the
irreducible variety $X_r$. Pick $F$ there and a good presentation
$f$ of $F$.

The differential of $\Phi$ at $f$ sends $(u_i)$ to $2\sum f_i u_i$.
Its image has dimension $D$ and lies in $T_F X_r$, so $\dim X_r\ge D$.
For the other inequality let $M$ act by left multiplication on
the column of forms $f$. The map from matrices to tuples is an
injective linear map since the $f_i$ are independent. The subgroup
$M^{\mathsf t}M=1$ maps into the fiber. It is smooth of dimension
$\binom r2$, since at the identity the differential of the defining
map to symmetric matrices sends $A$ to $A+A^{\mathsf t}$ and
is surjective, and translation gives the same at all points.
The fiber dimension theorem on the dense open just considered
gives $\dim X_r\le rN-\binom r2$. This proves equality, and the
inclusion of tangent spaces above is an equality. Recovery now
holds by the choice of the good tuple. This proof of the dimension
avoids inferring separability from dominance in positive characteristic.

It remains to control \emph{all} the presentations in the fiber.
We include the argument over rings to detect possible nilpotents.
Let $A$ be a commutative $k$-algebra and let $g$ be any point of
the fiber over $A$. If $P$ belongs to the ideal of $X_r$, the
polynomial $P\circ\Phi$ is zero in the coordinate ring of $U^r$.
For $u\in U$, replace $g_i$ by $g_i+\epsilon u$ over
$A[\epsilon]/(\epsilon^2)$. The coefficient of $\epsilon$ gives
\[
                         dP_F(2g_i u)=0.
\]
All the functionals $dP_F$ here are defined over $k$. Their common
kernel after extension to $A$ is $(T_F X_r)\otimes_k A$, since
every $k$-module is flat. Hence $g_i$ is in the kernel after
extension of the linear test for $W$. There is a unique matrix
$M$ over $A$ with $g=Mf$.

To determine $M$ consider the kernel of $W\otimes U\to V$. Its
dimension is $\binom r2$ and it contains the independent skew
tensors $f_i\otimes f_j-f_j\otimes f_i$. Thus the symmetric part
of $W\otimes W$ maps injectively, and this remains true over $A$.
We have
\[
         0=\sum_i g_i^2-\sum_i f_i^2
           =\sum_{j,k}(M^{\mathsf t}M-1)_{jk}\,f_j f_k .
\]
The matrix on the right is symmetric, so $M^{\mathsf t}M=1$.
Conversely every such matrix works. The description is functorial
in $A$ and the inverse is given by taking the coefficients in a
fixed basis of $W$. This gives the scheme isomorphism. In particular
every presentation over $k$ has the same span and is independent.
\end{proof}

This proves that the general length on $X_r$ is exactly $r$.
A shorter presentation could be padded with zeros and would violate
independence. We can say more about the locus of shorter border
length.

\begin{proposition}\label{sq:sing}
If $D<\dim V$ under the hypotheses of Theorem~\ref{sq:criterion},
then $X_{r-1}$ lies in the singular locus of $X_r$.
\end{proposition}
\begin{proof}
For any $F\in X_{r-1}$ and $h\in U$ the entire line $F+t h^2$
lies in $X_r$. Indeed this holds for actual presentations since
$t$ has a square root, and for each fixed $t$ the condition is
closed in $F$. Consequently $T_F X_r$ contains every $h^2$.
These vectors span $V$: products span by splitting monomials and
$2ab=(a+b)^2-a^2-b^2$. The claimed singularity follows.
\end{proof}

In particular the open in Theorem~\ref{sq:criterion} consists of
points of border length $r$ when $D<\dim V$. This argument uses
lines parametrized by the coefficient $t$ of a square. Varying the
last form as $t h$ in a presentation padded with a zero would
instead give zero derivative.

\subsection{Uniqueness in a determinantal section}

Identify $\operatorname{Sym}^2 U$ with the symmetric tensors in
$U\otimes U$ by symmetrizing with the factor $1/2$. Let $Y_r$ be
the closed subscheme of symmetric matrices defined by the
$(r+1)$-minors in any basis, and let
$\mu:\operatorname{Sym}^2 U\to V$ be multiplication. We only need
the rank-$r$ chart of $Y_r$, and give its elementary description
for comparison with the general theory of degeneracy loci
\cite{BV,Wey}.

\begin{lemma}\label{sq:chart}
At a symmetric tensor $Q$ of rank $r$ and image $W$ the scheme
$Y_r$ is smooth of dimension $D$, and its tangent space consists of
the symmetric tensors whose image in
$\operatorname{Sym}^2(U/W)$ is zero. This space is spanned by
$w\otimes u+u\otimes w$ for $w\in W,u\in U$.
\end{lemma}
\begin{proof}
Choose a complement of $W$ in $U$. At $Q$ the only nonzero block
is the first diagonal block of size $r$, which is invertible.
On the open where this block $A$ stays invertible the equations are
\[
       \begin{pmatrix} A&B\\ B^{\mathsf t}&C\end{pmatrix}
                    \in Y_r
           \quad\Longleftrightarrow\quad C=B^{\mathsf t}A^{-1}B .
\]
Indeed invertible row and column operations separate the block $A$
from the Schur complement. The entries of the latter multiplied by
$\det A$ are minors and their vanishing suffices for all the
minors in question. This is an identity of localized ideals.
The free parameters are $A$ symmetric and $B$ arbitrary, numbering
$r(r+1)/2+r(N-r)=D$. At $B=0$ the linearized condition is
$\dot C=0$, giving the description.
\end{proof}

\begin{theorem}[A reduced Gram fiber]\label{sq:gram}
Under \eqref{sq:conditions} the scheme $Y_r\cap\mu^{-1}(F)$ for a
general $F\in X_r$ is one reduced point of rank $r$. Its image
as a map $U^*\to U$ is the recovered $W$.
\end{theorem}
\begin{proof}
Over $k$ a symmetric tensor of rank $s\le r$ can be diagonalized
by congruence. Absorbing square roots and padding with zeros gives
a sum $\sum_i g_i\otimes g_i$. For a tensor over $F$,
Theorem~\ref{sq:criterion} forces $g=Mf$ for an orthogonal matrix.
It therefore gives the tensor $Q=\sum_i f_i\otimes f_i$ and this
tensor has rank $r$. The tangent space of $Y_r$ at $Q$ maps onto
$W U$ by Lemma~\ref{sq:chart}. Since both spaces have dimension
$D$, its intersection with $\ker\mu$ is zero. The local maximal
ideal of the fiber has zero cotangent space and hence is zero
by Nakayama's lemma. This proves the assertion since the scheme
is of finite type over an algebraically closed field and has no
other closed points.
\end{proof}

\begin{corollary}[Large degree]\label{sq:large}
For fixed $n\ge3$, sufficiently large $d$ and $1\le r<2^{n-1}$
the conclusions of Theorems~\ref{sq:criterion} and \ref{sq:gram}
hold, with the bounded list $\mathcal M_{d,d}$ of
Theorem~\ref{rec:bounded}. In particular $X_r$ has codimension
\[
                         N_{2d}-r N_d+\binom r2
\]
and its general point has length and border length $r$.
\end{corollary}
\begin{proof}
The two conditions hold simultaneously by
Proposition~\ref{rec:immersion}. The codimension has positive
leading coefficient $(2^{n-1}-r)/(n-1)!$ as a polynomial in $d$.
There are only finitely many such $r$ for a given $n$, so positivity
holds uniformly after increasing the degree threshold.
Apply Proposition~\ref{sq:sing}.
\end{proof}

\begin{corollary}[Filling in the critical case]\label{sq:fill}
Let $n\ge5$, $m=n-1$ and $d\ge d_*(m)$ in the characteristic range
of Theorem~\ref{main:critical}. Then $X_{2^m}=V$, and a general
element of $V$ is an actual sum of $2^m$ squares. For all sufficiently
large such degrees the generic length is exactly $2^m$.
\end{corollary}
\begin{proof}
The critical multiplication map is onto in degree $2d$. The
differential of the sum of squares is thus onto on a dense open
of the parameter space. This open meets the inverse image of the
smooth locus of the image closure. At such a point the tangent
dimension forces the closure to equal $V$, and constructibility
gives actual presentations on a dense open. For the last assertion
use Corollary~\ref{sq:large} for $r=2^m-1$.
\end{proof}

As noted earlier the generic complex filling count follows from
\cite{FOS}, and the complex upper bound for every point is given
in \cite{Brosch}. The corollary describes how the filling statement
over the indicated fields follows from the same multiplication maps
as the Hilbert series theorem. The use of these maps here is in
degree $2d$ only, so the conclusion is much less sensitive to
the location of the first zero.

\section{Contact, the Gauss map and descent}\label{sq:gauss}

\subsection{Contact in the parameter space}

The map $\nu:\mathbf P U\to\mathbf P V$ given by $[h]\mapsto[h^2]$
is a closed immersion. Indeed it is base point free and separates
points because proportional nonzero squares in a polynomial ring
over $k$ have proportional roots. Its projective differential
sends a representative $a$ to $2ha$ modulo $k h^2$ and is injective
by cancellation. These are the point and tangent separation
conditions for a linear system on projective space
\cite[Chapter~II]{GRhart}.

For a fixed subspace $B\subset V$, the condition that the affine
tangent space to the cone of squares at $h^2$ lie in $B$ is
$hU\subseteq B$. It implies $h^2\in B$ as well. Its scheme on
$\mathbf P U$ is cut out by the linear forms
\[
             h\longmapsto\lambda(hu),\qquad
                       \lambda\in B^\perp,\ u\in U .
\]
To see this intrinsically, the affine tangent spaces along the
nonzero squares are the images of
$\mathcal O_{\mathbf P U}(-1)\otimes U\to V\otimes\mathcal O_{\mathbf P U}$
by multiplication. This map has constant rank $N$ by cancellation.
The incidence with $B$ is the zero scheme of its composition with
$V\to V/B$. The equations above are precisely the entries of that
map in local coordinates.

\begin{corollary}\label{sq:contact}
Under \eqref{sq:conditions}, for general $F\in X_r$ the contact
scheme of $B=T_F X_r$ on the parameter space of squares is the
reduced linear space $\mathbf P W$. In the range of
Corollary~\ref{sq:large} it is cut out by taking just
$u\in\mathcal M_{d,d}$ and a basis of $B^\perp$.
\end{corollary}
\begin{proof}
This is the kernel formula of Theorem~\ref{sq:criterion} applied
to the displayed linear equations. A set of homogeneous linear
equations defines its kernel with reduced scheme structure.
\end{proof}

There may be many contact points even when the Gram tensor is
unique. They give all lines in an $r$-space, whereas the Gram
tensor specifies a nondegenerate symmetric tensor on that space.
Once $W$ is known the equation for this tensor is linear.

\subsection{All smooth points with a prescribed tangent space}

Let $X_r^{\mathrm{sm}}$ denote the smooth locus, and let
\[
       \gamma:X_r^{\mathrm{sm}}\longrightarrow\operatorname{Gr}(D,V),
                       \qquad F\longmapsto T_F X_r .
\]
This is a morphism: on a chart where a Jacobian minor has the
maximal rank, the tangent space is the kernel of a constant-rank
matrix. The tangent spaces at nonzero scalar multiples are equal.
We work on the affine cone to retain the linear form of the fibers.
For $W\in\mathcal A^\circ$ write $L_W=\mu(\operatorname{Sym}^2 W)$,
and take the list in Proposition~\ref{rec:immersion} to be any
basis of $U$, or the bounded list when available.

\begin{theorem}[The general Gauss fiber]\label{sq:fiber}
Assume \eqref{sq:conditions} and $D<\dim V$. For general
$W\in\mathcal A^\circ$ the scheme fiber is
\begin{equation}\label{sq:gaussformula}
                   \gamma^{-1}(W U)=L_W\cap X_r^{\mathrm{sm}} .
\end{equation}
It is a nonempty open subset of the affine space $L_W$ of dimension
$\binom{r+1}{2}$. The image closure of $\gamma$ is birational to
$\operatorname{Gr}(r,U)$ and the differential of $\gamma$ has
general rank $r(N-r)$. On projectivizing, the general fiber
dimension drops by one.
\end{theorem}

\begin{proof}
Each $L_W$ is contained in $X_r$ by diagonalization. Multiplication
is injective on $\operatorname{Sym}^2 W$ for $W\in\mathcal A$
by the skew-kernel argument. Thus the $L_W$ form a subbundle of
the constant bundle with fiber $V$ on $\mathcal A^\circ$.
The total space of this subbundle is irreducible. Its projection
to $V$ has dense image in $X_r$ since it contains the images of
the good tuples. The inverse image of $X_r^{\mathrm{sm}}$ is a
nonempty open, so its image in $\mathcal A^\circ$ contains a dense
open. This proves nonemptiness on the right for general $W$.

On $L_W$ the tensors of rank $r$ form a dense open. Each such
tensor admits an independent presentation with span $W$.
If its image is smooth in $X_r$, the differential of $\Phi$ shows
that its tangent space contains $W U$ and hence equals it by
dimension. Thus $\gamma$ is constant on a dense open of
$L_W\cap X_r^{\mathrm{sm}}$ and consequently on the whole of that
reduced open subscheme of $L_W$. This gives one scheme inclusion.

For the converse we must also handle a priori points of the closure
which might not be presented as actual sums. We give the details
of this passage. On $X_r^{\mathrm{sm}}$ all minors of size
$N-r+1$ of $\Psi_{\gamma(F)}$ vanish, since they vanish on a dense
open by Theorem~\ref{sq:criterion} and the smooth locus is reduced.
On the open where its rank is $N-r$ the kernel is consequently a
bundle $\mathcal W$ of rank $r$. Shrink this open by requiring
$\mathcal W$ to take values in $\mathcal A^\circ$. The resulting
open $\Omega$ contains the whole fiber over $W U$ for the $W$
in question: the rank test depends only on the tangent space and
recovers $W$ there.

On $\Omega$ we have two identities of bundle maps:
\[
       \gamma(F)=\rho(\mathcal W_F),\qquad
                          F\in L_{\mathcal W_F}.
\]
The first is equality of two maps to a separated Grassmannian, and
the second is vanishing of the section given by $F$ in a quotient
bundle. Both hold on the dense open of good presentations and
hence on $\Omega$. Restricting to the scheme fiber of $\gamma$,
the kernel bundle is the constant $W$ because it is defined by
the constant tangent plane there. The second identity now forces
the inclusion in $L_W$ even for nilpotent test rings. This proves
\eqref{sq:gaussformula}.

The image contains $\rho(W)$ for general $W$ and is contained in
the closure of $\rho(\mathcal A^\circ)$ by density and continuity.
Proposition~\ref{rec:immersion} gives the birational assertion.
The tangent space to a fiber is the kernel of the differential,
and the general fiber just proved is smooth. Hence the general
rank of the differential is
\[
                       D-\binom{r+1}{2}=r(N-r).
\]
The vertex is singular by Proposition~\ref{sq:sing}, and passing
to the projective cone quotient removes precisely the scalar
direction in every one of these fibers.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main:sq}]
Corollary~\ref{sq:large} gives the dimension, the scheme of
presentations and the Gram statement. Theorem~\ref{sq:fiber}
applies because the codimension is positive. Its assertion for
general $W$ applies at general $F$ since the general independent
tuple has general span and the parametrization is dominant.
\end{proof}

\subsection{What descends over the ground field?}

Let $k_0$ be an infinite field of characteristic different from
two, with algebraic closure $k$. Use the image closure over $k_0$.
The equations of the image closure commute with extension to $k$:
they form the kernel of a polynomial-ring homomorphism and field
extension is flat. We call a $k_0$-point geometrically general
here if its extension belongs to the open in
Theorem~\ref{sq:criterion} on which \eqref{sq:inverse} holds with
the asserted product rank and a presentation exists. This usage
concerns only the listed properties.

\begin{proposition}[Descent and the form on the recovered space]
\label{sq:descent}
Assume \eqref{sq:conditions} over $k$, and let $F$ be a
geometrically general $k_0$-point. There is a unique $k_0$-space
$W$ recovered by \eqref{sq:inverse}, and a unique Gram tensor $Q$
of rank at most $r$ defined over $k_0$. In a basis of $W$ let
$A$ be the invertible symmetric matrix of this tensor. Then
$F$ admits a presentation as $r$ squares over $k_0$ if and only
if $A$ is congruent over $k_0$ to the identity.
\end{proposition}
\begin{proof}
All equations defining $T_F X_r$ and the common kernel are linear
over $k_0$ and have the same ranks over $k$. Thus $W$ is defined
over $k_0$. On this space the linear system $\mu(Q)=F$ for
$Q\in\operatorname{Sym}^2 W$ is consistent and has a unique
solution after extending scalars. Row reduction gives the unique
solution already over $k_0$. Its rank is unchanged. This argument
does not require a perfect field. If $g$ is any presentation,
its components belong to $W$ after extension, hence already over
$k_0$. Their coefficient matrix $M$ satisfies $A=M^{\mathsf t}M$.
Conversely such a factorization gives the required forms, and
$M$ is automatically invertible. This is precisely the congruence
condition.
\end{proof}

For example, over $\mathbb R$ the test is positive definiteness on
the dual of $W$. If the inertia is $(p,q)$, the form admits a
signed presentation with $p$ positive and $q$ negative squares,
and every signed presentation with $r$ terms has this inertia.
Indeed after complexification a negative square becomes the
square of an imaginary multiple, so the same recovery theorem
forces all the real forms to belong to $W$. Sylvester's law of
inertia then applies. This argument says nothing about positive
semidefinite lifts of larger rank in the Gram spectrahedron.

\begin{example}[Two different obstructions]
Take a general independent tuple over $\mathbb R$ in the range of
Corollary~\ref{sq:large}, and put $F=-\sum_i f_i^2$. After
complexification this is the image of the tuple $(\sqrt{-1}f_i)$.
One can impose geometric generality because multiplication by
$\sqrt{-1}$ on the complex tuple space preserves density of the
real tuples in the Zariski topology. The Gram tensor descends and
is negative definite on its support, so orthogonal identifiability
over $\mathbb C$ does not imply existence of a real presentation
as $r$ positive squares. Over $\mathbb Q$ an obstruction can arise
already in rank one without a sign obstruction. For $F=2f^2$
with $0\ne f$ rational the matrix in the basis $f$ is $(2)$.
It is positive over $\mathbb R$ but is not a rational square.
\end{example}

\section{Finite degree consequences and limits of the method}\label{end}

\subsection{From one degree of relations to identifiable families}

The existence proof based on the thickness theorem gives a large
starting degree. One can also apply the geometric conclusions to
individual numerical families without using that constant. We
record the precise transfer since it illustrates which extra
degrees a finite calculation has to supply.

\begin{proposition}\label{end:criterion}
Let $n\ge3$, let $k$ be algebraically closed of characteristic
different from two, and let $r<N_d$. Suppose that for some
$D_0\ge2$ there is a tuple satisfying the hypotheses of
Theorem~\ref{grow:finite} in auxiliary degree $D_0$. Write
$d=qD_0+s$ with $0\le s<D_0$. If $q\ge 2s+3$, then
Theorems~\ref{sq:criterion}, \ref{sq:gram} and \ref{sq:fiber}
hold for the length $r$ and degree $d$.
\end{proposition}
\begin{proof}
The integer inequality is exactly
\[
                     2d+2<(2D_0+1)q .
\]
Theorem~\ref{grow:finite} gives \eqref{rec:condition} through
$2d+2$. At degree $2d$ this computes the dimension of $W U$,
where $W$ is the span of the general degree-$d$ forms and
$U=R_d$. Proposition~\ref{rec:descent} with all steps one gives
$(W U:U)_d=W$. This equality excludes $W U=R_{2d}$ because
$r<N_d$. The hypotheses of all three theorems are now satisfied.
\end{proof}

\begin{corollary}\label{end:six}
For $n\ge6$, $1\le r\le n+\lfloor n/6\rfloor$, general sums of
$r$ squares of forms of even degree $d\ge6$ or odd degree $d\ge11$
are orthogonally identifiable over every algebraically closed field
of characteristic different from two. The reduced Gram fiber and
Gauss fiber assertions hold as well.
\end{corollary}
\begin{proof}
Apply the first row of Corollary~\ref{grow:blocks}, equivalently
its initial test with $D_0=2$ in Proposition~\ref{end:criterion}.
The inequality $r<N_d$ follows already from $N_2=n(n+1)/2$.
For even $d$ one needs $q\ge3$ and for odd $d$ one needs $q\ge5$.
\end{proof}

In particular take seven sextics in six variables. Their parameter
space has dimension $7\cdot462=3234$ and the general orbit has
dimension $21$. In the space of degree-twelve forms, of dimension
$6188$, the cone $X_7$ has dimension $3213$. Its general tangent
plane determines a seven-dimensional vector space, and the fibers
of its tangent map have dimension $28$. Thus the tangent map
has image dimension $3185=7(462-7)$. These three numbers have
different meanings. The first subtraction of $21$ forgets an
orthogonal basis. The second subtraction of $28$ forgets the
symmetric tensor on the space of forms altogether.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},
 box/.style={draw=ink,rounded corners,align=center,inner sep=7pt}]
 \node[box] (f) at (0,0) {Ordered forms\\$f_1,\ldots,f_r$};
 \node[box] (q) at (8,0) {Gram tensor\\$Q=\sum_i f_i\otimes f_i$};
 \node[box] (w) at (0,-2.45) {Span\\$W=\operatorname{im}Q$};
 \node[box] (v) at (8,-2.45) {Sum\\$F=\mu(Q)$};
 \node[box] (t) at (4,-4.65) {Tangent plane\\$B=W R_d$};
 \draw[->,ink] (f) -- node[above] {orthogonal orbit} (q);
 \draw[->,ink] (f) -- (w);
 \draw[->,ink] (q) -- (v);
 \draw[->,ink] (v) -- node[right] {$\gamma$} (t);
 \draw[->,sea] (t) -- node[below left] {kernel test} (w);
 \draw[->,sea] (w) -- node[above,sloped] {linear solve with $F$} (q);
\end{tikzpicture}
\caption{Recovery on the general locus. The lower route uses the
tangent plane of the variety at the specified form. Computing that
plane from equations is a separate input to the construction.}
\label{fig:inverse}
\end{figure}

\subsection{Where the results stop}

Theorem~\ref{main:uniform} leaves a range of generator counts for
which the first zero can be well beyond the interval proved here.
For example take $n=5$, $r=7$. At $t=\lfloor xd\rfloor$ with
$2<x<3$ the untruncated coefficient divided by $d^4/24$ tends to
\[
                   x^4-7(x-1)^4+21(x-2)^4 .
\]
At $x=2$ this is nine. Throughout $2\le x\le 2+1/6$ the first
two terms alone have positive sum, since
$(13/7)^4>7$ and $x/(x-1)$ is decreasing. Thus the interval with
$\delta_n=1/(3D)$, $D\ge2$, need not see the first zero. In such
a case continuing the resolution could require new information
even though the tangent and Gram questions in degree $2d$ are
settled. Likewise, an assertion about the Hilbert series of a
general ideal does not prescribe the Hilbert series of an ideal
of pure powers.

There are two distinct limitations on extensions in characteristic
$p$. First, the proof at the critical count uses ordinary
differentiation with factorial pairings. Once $p$ is within the
range of orders in the calculation, identifying a dual multiplication
map with these jets is no longer justified by the displayed change
of basis. Second, even if the Hilbert function is known in
characteristic two, the square map then has zero differential
and its image lies in the subspace spanned by monomials with all
exponents even. The product-space and recovery arguments make
sense there, but the statements about sums of squares use a
different hypothesis for this reason.

The distinction also clarifies the role of the three degrees
$2d-b$, $2d$ and $2d+2$ in the paper. At the critical count it
is the pair of tests beginning at $2d-b$ that determines the
entire series. Below the count a calculation at $2d$ determines
the tangent dimension, and an extension through $2d+2$ suffices
for the inverse construction. The longer interval supplies a
bounded number of tests, with a bound independent of $d$. Each
step asks for a different amount of information from the ideal.

\begingroup\raggedright

\endgroup
\end{document}